\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,geometry,microtype,xcolor,hyperref}
\definecolor{blueink}{RGB}{22,58,98}
\definecolor{teal}{RGB}{13,109,102}
\definecolor{umber}{RGB}{162,82,13}
\hypersetup{pdftitle={Offline dynamic storage allocation: an EPTAS and bounds for small requests}}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\LL}{\mathcal L}

\title{\vspace{-20pt}Offline dynamic storage allocation\\[3pt]\large An EPTAS, bounds for small requests and faster searches}
\author{Klaus Jansen \and Tobias M\"omke}
\hypersetup{pdfauthor={Klaus Jansen and Tobias Mömke}}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Each request needs a contiguous block of addresses that stays fixed
throughout its lifetime. We give a deterministic efficient polynomial-time
approximation scheme for offline dynamic storage allocation with arbitrary
lifetimes and rational heights. For $d=\lceil1/\varepsilon\rceil$ and input
length $\LL$, it achieves ratio $1+\varepsilon$ in
$2^{2^{O(d\log(2d))}}\LL\log^{O(1)}(2+\LL)$ bit operations on a random
access machine. The algorithm reuses the same address grids at every
depth of a partition of time.

Before the search we reduce the problem to integer peak
$2^{O(d\log(2d))}$ and $O(d^2\log(2d))$ distinct heights.
A further reduction gives polynomially many queues in $d$, each
ordered by both endpoints. Address cuts give singly exponential time
for bounded address depth among intermediate requests. For unrestricted
instances we show that a power saving in the cost of joining equal
pairs in one queue would suffice. This saving remains open.

Independently, if the tallest request has height $xL$ at peak load
$L$, we construct a packing of height
$L(1+O((x\log^4(2/x))^{3/11}))$ in polynomial time.
\end{abstract}

\section{Introduction}

A request $i$ has a nonempty half-open lifetime $I_i$ and a height
$h_i>0$. We choose a bottom $y_i\ge0$ for its address interval.
Feasibility requires
\[
 I_i\cap I_j\ne\varnothing\ \Longrightarrow\ 
 [y_i,y_i+h_i)\cap [y_j,y_j+h_j)=\varnothing\qquad(i\ne j).
\]
All $n$ requests must be placed. The minimum possible value of
$\max_i(y_i+h_i)$ is denoted by $\OPT$. The load at time $t$ is
$L(t)=\sum_{i:t\in I_i}h_i$, with peak $L=\max_t L(t)$.
The empty instance has optimum zero. For $n\ge1$, disjointness and
stacking give $L\le\OPT\le nL$. The input data and accuracy parameter
are rational. We count bit operations. Write $\LL$ for the original
binary input length, including the accuracy if it is given as input.
Unless specified otherwise logarithms are to base two.

An efficient polynomial-time approximation scheme (EPTAS) has
running time $g(1/\varepsilon)\LL^c$, where $c$ is independent
of $\varepsilon$. The algorithm must produce a feasible placement
of every request. In particular it must choose a single bottom
$y_i$ even if the free space changes during $I_i$.

Put $d=\lceil1/\varepsilon\rceil$ throughout. For the unrestricted
problem, Jansen~\cite{jds} gave a quasipolynomial-time approximation
scheme. Our dated drafts and the deposit record of Raman~\cite{raman}
support independent, concurrent development of the two approximation schemes. The present analysis
incorporates a later refinement using Raman's marking rule.
Our goal is to bound the dependence on accuracy explicitly and to isolate the
part of the search responsible for the second exponential.
Section~\ref{related} compares the three algorithms.

\begin{theorem}[Unrestricted storage allocation]\label{main}
For every rational $0<\varepsilon\le1$ there is a deterministic
algorithm that constructs a feasible packing of height at most
$(1+\varepsilon)\OPT$ in
\[
                 2^{2^{O(d\log(2d))}}\LL^{O(1)}
\]
bit operations. Both constants in the $O$ notation are absolute.
Integral heights permit integral bottoms.
\end{theorem}

A second result identifies the part of the computation responsible
for the second exponential. We call the peak of an instance with
integral heights its integer peak.

\begin{theorem}[Reduction before the search]\label{integer}
Given a nonempty instance and $0<\varepsilon\le1$, we can construct
one instance of at most $n$ requests with positive integer heights,
integer peak $K$ and $k'$ distinct heights satisfying
\[
        \log(2K)=O(d\log(2d)),\qquad k'=O(d^2\log(2d)).
\]
From any packing within a factor $\alpha$ of the new optimum we
can reconstruct one within a factor $\alpha(1+\varepsilon)$ of the
original optimum. Construction takes polynomial time in $d$ and
$\LL$. Recovery is also polynomial in the encoding length of the
supplied packing.
\end{theorem}

In particular the number of bits in a single active address is small.
The difficulty in a time sweep is the number of active addresses.
It may still be exponential in $d\log(2d)$.

\begin{theorem}[Dependence on input length]\label{near}
The guarantee of Theorem~\ref{main} can also be obtained in
\[
             2^{2^{O(d\log(2d))}}\,\LL\log^{O(1)}(2+\LL)
\]
bit operations on a random access machine, charging also for
the bit lengths of addresses. The output may use one common
power of two as the unit in which all bottoms are given.
\end{theorem}

\begin{theorem}[Lists in arrival and departure order]\label{queue}
Call a list a \emph{queue} if all its requests have the same height
and both the start times and the end times are nondecreasing in
the listed order. Under the assumptions of Theorem~\ref{integer}
we can instead construct an integer instance partitioned into
$d^{O(1)}$ queues. It has at most $O(n^2)$ requests, integer peak
at most $2^{O(d\log(2d))}$, and $O(d^2\log(2d))$ distinct heights.
The approximation transfer and the polynomial bit bounds of
Theorem~\ref{integer} still hold.
\end{theorem}

A queue may have many simultaneous requests. Its active requests
always form a consecutive sublist, but their assigned addresses
need not be consecutive. Theorem~\ref{queue} thus gives a reduction
to a more specific search problem. It does not bound the number
of address permutations in that problem.

\paragraph{A second search using the queues.}
Suppose the queue instance is normalized to peak one and has
$Q$ queues. Choose $0<a\le1/100$ and an integer $M\ge1$.
We group consecutive requests of height at most $a^2/(64QM)$,
leaving at most $128QM/a^2$ objects active at once. The
grouping is independent of every address choice. Its guarantee
compares with any placement of the larger requests in height
$H\ge1$ that leaves rectangles of width at least $1/M$ in
which the small requests can be assigned fractionally, with
overflow of peak $Z$. Each portion must fit for the entire
lifetime. Theorem~\ref{batchmain} gives height at most
$(1+5a)(H+Z)$ in time $2^{O(P\log(2P))}\LL^{O(1)}$ for
$P=QM/a^2$. Theorem~\ref{contact} gives a sufficient test
on the input.

A sufficient geometric condition looks at just two slots.
Orient overlapping requests from the lower address to the
higher one. Count changes between small requests and the
next range of heights, ignoring taller requests.
Theorem~\ref{twoslots} only needs a bound on paths in one
row whose requests all meet at least one of two specified
slots. Corollary~\ref{threegroups} shows that three consecutive
groups at a time in each row suffice. We may choose different
groups at different times. Lemma~\ref{twofronts} gives an
optimal packing for which insisting on the given individual
addresses can raise the comparison cost from close to one to
nearly $3/2$. The open part is whether polynomial $M$ always
suffices at the desired accuracy when we may change addresses.

\paragraph{A search using cuts of the address line.}
There is another way to use the available space. In a given
packing, count at each address the distinct address intervals
using it for requests of intermediate heights. The largest
count is called the address depth of these requests.
Theorem~\ref{projthm} gives time $2^{(2qd)^{O(q)}}\LL^{O(1)}$
for ratio $1+\varepsilon$ if this depth in some optimum is
at most $q$ for heights in $(h_0 L,\eta L]$, with
$1/\eta,1/h_0\le (2qd)^{O(q)}$ specified in Section~\ref{sec:proj}.
It suffices that $q$ slots meet all requests in this range.
There is no restriction on the other heights.
Corollary~\ref{projpivots} also permits the test to restart
at time cuts of small load, excluding large requests from
the load at a cut.
The proof cuts at the endpoints of selected address intervals.
When a cut reaches another interval we may also have to use
its endpoints. We count the pieces by how much the remaining
depth decreases in them. The algorithm only needs to solve
one instance of rounded requests and boxes.

\paragraph{Joining two requests with the same lifetime.}
The last search compares two integer instances of the
same peak. One is obtained from the other by a sequence
of operations on one queue at a time. Each operation joins
pairs of equal height and lifetime. Lemma~\ref{pairlower}
gives a computable lower bound even when the previous tests
fail. If the two values are far apart, Corollary~\ref{paircert}
exhibits one costly joining operation. Theorem~\ref{pairthm}
shows how a power saving for the cost of this operation
would give singly exponential time on unrestricted instances.
Theorem~\ref{joinupper} proves a logarithmic saving for
arbitrary groups with a common lifetime within each group.
For integer heights Theorem~\ref{altjoin} uses an alternating
selection of rows, balanced by the sign division theorem
of Hobby and Rice~\cite{hr}. Theorem~\ref{gridpairs} gives
a lower bound of $\sqrt K/6$ for one queue of shortest
pairs at infinitely many peaks $K$, with heights one,
two and three. Theorem~\ref{oddcycles} shows how changing
both outside heights to two permits an additive error of
three. Theorem~\ref{shortlower} gives a lower bound of
order $K^{1/3}$ with all designated lifetimes of length
one and largest height $\lceil\log K\rceil$. Corollary~\ref{powerlimit} rules out a saving of
more than a square root in the general joining estimate.

For a separate result let $h=\max_i h_i$ and put $x=h/L$.

\begin{theorem}[Small requests]\label{sharpsmall}
For any nonempty instance one can construct a packing of height
\[
             L\big(1+O((x\log^4(2/x))^{3/11})\big)
\]
in time polynomial in the binary input length, with an absolute
constant in the $O$ notation.
\end{theorem}
The proof first reduces the cost of grouping equal-height
requests by reusing partly occupied boxes. It then rounds the
heights so that most of the resulting denominators have two
factors in a prescribed range. This allows requests from many
height classes to be combined after the first grouping step.
Theorem~\ref{outside} gives the same error bound if $h$ is
the largest height among requests avoiding a chosen slot.
The requests at that slot can have arbitrary heights.

\subsection{Related work}\label{related}

\paragraph{Interval coloring and contiguous addresses.}
Represent each request by a vertex and join two vertices whose
lifetimes intersect. If all heights are one, each address row is
a color. Processing requests by increasing start time and assigning
an available row uses exactly $L$ rows. Indeed, if no row is free,
all occupied rows and the new request are simultaneous.
For integral heights one might replace request $i$ by $h_i$ copies
with the same lifetime. Ordinary coloring can then distribute these
copies over separated rows. Storage allocation requires consecutive
rows for each request. This is the additional constraint.

\paragraph{Exact complexity.}
Garey and Johnson~\cite[problem SR2]{gj} attribute to Stockmeyer
the strong NP-completeness of deciding whether a given height
suffices, even for heights in $\{1,2\}$. Allowing real bottoms
does not change this decision problem. For integral $h_i$,
$y_i+h_i\le y_j$ implies
$\lfloor y_i\rfloor+h_i\le\lfloor y_j\rfloor$.
Thus the optimum on these instances is integral and at most
$2n$. A fully polynomial-time approximation scheme (FPTAS) with
$\varepsilon=1/(4n)$ would give a packing within $1/2$ of the
optimum in polynomial time. Flooring its bottoms would give an
optimum packing. Hence an FPTAS would imply $\mathrm P=\mathrm{NP}$.
This argument leaves open a singly exponential dependence on $d$.

\paragraph{Approximation ratios.}

Kierstead~\cite{kierstead} used an online interval coloring algorithm
as a subroutine in a polynomial-time $6$-approximation for offline
storage allocation. Gergov~\cite{gergov96} obtained a $5$-approximation
in $O(n\log n)$ time and subsequently a polynomial-time
$3$-approximation~\cite{gergov}. These ratios refer to the height
of a placement of the entire input. For integral heights bounded
by two or three, Li, Leong and Quek~\cite{llq} obtained ratios
$4/3$ and $1.7$, respectively.

\paragraph{Peak load and the optimum.}
Buchsbaum, Karloff,
Kenyon, Reingold and Thorup~\cite{bk} gave a polynomial-time
$(2+\varepsilon)$-approximation. They also showed how to approach
the peak load when the maximum request height is small relative
to that load. More precisely, for $x=\max_i h_i/L$, their
upper bound is $L(1+O(x^{1/7}))$. For each fixed $\xi>0$
and sufficiently large integer maximum height $h$, they also
construct instances for infinitely many load bounds $U$ with
$L\le U$ and $\OPT\ge U+c_\xi U(h/U)^{1/2+\xi}$ for some
$c_\xi>0$. We distinguish the bound $U$ from the actual peak $L$.

Jansen~\cite{jds} reduced the relative error above the peak to
$O(x^{1/4}\sqrt{\log(2/x)})$ in polynomial time.
Theorem~\ref{sharpsmall} further improves this asymptotic estimate.
Indeed, dividing the new error term by the earlier one gives
\[
 \frac{(x\log^4(2/x))^{3/11}}{x^{1/4}\sqrt{\log(2/x)}}
 =x^{1/44}\log^{13/22}(2/x)\longrightarrow0
 \qquad(x\downarrow0).
\]
Theorem~\ref{outside} allows arbitrary heights at a common slot.
For heights in $\{1,2,3\}$, Theorem~\ref{gridpairs} gives
$\OPT-L\ge\sqrt L/6$ for infinitely many peaks, while
Corollary~\ref{threeheights} constructs a packing of height
$L+O(\sqrt{L\log(2L)})$. These statements measure the cost of
contiguity even when the optimum itself exceeds the peak.

\paragraph{Approximation schemes for unrestricted lifetimes.}
The two recent preprints below both allow arbitrary positive
rational heights. They compare the height of a feasible packing
with $\OPT$, which can be strictly larger than $L$.

Jansen's deterministic quasipolynomial-time approximation scheme
(QPTAS)~\cite{jds} has bit running time, with $k=1/\varepsilon$,
\[
 \LL^{O(1)}(n+2)^{f(k)(1+\log\log(n+3))},
 \qquad f(k)\le 2^{O(k)}k^{3k}\log^{7k}(2k).
\]
The algorithm chooses address grids separately in logarithmically
many rows. A dynamic program on time intervals uses weighted
medians and compressed load profiles to record fractional assignments
of small requests. Even for fixed accuracy, the exponent in this
bound grows with $n$.

Raman's deterministic EPTAS~\cite{raman} gives a running time
$g(1/\varepsilon)\LL^{O(1)}$. It bounds the number of memory
tracks in terms of accuracy alone. The comparison temporarily
splits long requests and releases space for descendants of a time
interval. Our first EPTAS used a different time decomposition.
In the faster proof presented here, Section~\ref{twice} uses
Raman's marking rule and the idea of releasing space from long
requests. The distinction matters for the history of the result.

Here the same $O(d)$ grid widths serve every stage of the time
partition. Sections~\ref{gridchoice}--\ref{own} control the loss
when a later choice is coarser. Theorem~\ref{integer} isolates
the cost of the search by reducing the integer peak to
$K\le 2^{O(d\log(2d))}$. Tracking at most $K$ active objects
then costs $2^{O(K\log(2K))}$ per event up to polynomial factors.
This gives the explicit doubly exponential dependence in
Theorem~\ref{main}. Theorem~\ref{near} also reduces the dependence
on input length to nearly linear on a random access machine.

\paragraph{Selecting requests on a path.}
A related problem on a path assigns each request a profit and
prescribes a capacity at each edge. One selects a maximum-profit
subset that admits fixed, contiguous address intervals below
these capacities. Bar-Yehuda, Beder and Rawitz~\cite{bbr}
gave a polynomial-time $(9+\varepsilon)$-approximation for this
problem. Their treatment of small demands uses strips in which
the sum of demands on each edge can be controlled.
M\"omke and Wiese~\cite{mw15} obtained a $(2+\varepsilon)$-approximation
for arbitrary capacities. They subsequently gave a polynomial-time
$(63/32+\varepsilon)$-approximation for uniform capacities and a
quasipolynomial-time $(1.997+\varepsilon)$-approximation for
quasipolynomially bounded nonuniform capacities~\cite{mw}.

With capacities increased by a factor $1+\eta$, M\"omke and
Wiese~\cite{mw} obtained a QPTAS for arbitrary capacities.
Jansen~\cite{jsap} gives a polynomial-time scheme for fixed
$\varepsilon,\eta>0$ with this augmentation and a polynomial-time
$(5/3+\varepsilon)$-approximation for uniform capacities without
augmentation. The profit guarantee in the augmented scheme is
measured against the optimum at the original capacities.

Why does this distinction matter here? Suppose all $n$ requests
fit and each has profit one. A guarantee of $n/(1+\varepsilon)$
permits the omission of a request as soon as
$\varepsilon\ge1/(n-1)$ for $n\ge2$. Recovering every request by
this guarantee alone would require accuracy depending on $n$.
In our sweep each request receives a placement, including each
request sent to overflow.

\subsection{Development of the approximation and running time}
\label{history}

On 26 December 2026 we first improved the approximation ratio
and then obtained a scheme for arbitrary accuracy. The first
draft recording our unrestricted EPTAS was saved at 20:04 CET
(19:04 UTC). Raman's initial deposit~\cite{raman} is dated the
same day. The first reference to that preprint in our research
record is on 28 December. The public version history gives no time of day, so we cannot
order the two events within 26 December.

Table~\ref{tab:history} distinguishes improvements in the ratio
from improvements in the running time. The times identify saved
drafts in Central European Time, rounded down to the minute.
The earlier rows report bounds from the development of the
algorithm. The proofs in this paper establish the final row
directly, without relying on those earlier analyses.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll l@{}}
\hline
December & Method & Ratio & $g$ in $2^{2^{O(g)}}\LL^{O(1)}$\\
\hline
26, 12:32 & Two rounds of marking & $1.7771$ & constant\\
26, 13:31 & Nested time scales & $7/4+\varepsilon$ & $d\log(2d)$\\
26, 20:04 & First unrestricted scheme & $1+\varepsilon$ & $d^2\log^3(2d)$\\
28, 06:53 & One time scale per stage & $1+\varepsilon$ & $d^2\log(2d)$\\
28, 12:49 & Grids shared across stages & $1+\varepsilon$ & $d\log(2d)$\\
\hline
\end{tabular}
\caption{Development in December 2026, with $d=\lceil1/\varepsilon\rceil$.
The fixed ratio in the first row uses a fixed internal accuracy.
Theorem~\ref{near} also gives nearly linear dependence on input
length for the last row.}
\label{tab:history}
\end{table}

\paragraph{From fixed ratios to an approximation scheme.}
The first two searches kept the same type of dynamic program.
The second improved the comparison with an optimum by allowing
a row to inherit a coarser choice near a mark. Further intermediate
targets on 26 December included $5/3+\varepsilon$, $3/2+\varepsilon$
and $13/9+\varepsilon$. The decisive step was to make the excess
above one tend to zero with the number of stages. For example,
the late evening analysis with $p$ stages and an integer accuracy
parameter $\nu\ge p$ gave the expression
\[
 1+\frac1{p+1}+\frac3{128\nu}+\frac{13p^3}{1000\nu^6}.
\]
Taking $p=\nu$ bounds the last term by $1/(p(p+1))$ since
$13(p+1)\le1000p^2$. The total excess is then at most
$131/(128p)$. Thus $p=\lceil131/(128\varepsilon)\rceil$
suffices. This reduced the stage count from the initial
$\lceil16/\varepsilon\rceil$ while retaining the same asymptotic
running time. Section~\ref{oldsearch} explains the cost of the
two preceding searches.

\paragraph{Where the time savings came from.}
For $p,\nu$ of order $d$, the evening construction used
$O(\log(2d))$ time scales per stage and $O(d\log(2d))$ grid
levels per scale. The resulting $O(d^2\log^2(2d))$ levels cost
$O(d^2\log^3(2d))$ bits for a finest-grid address, since each
refinement contributed $O(\log(2d))$ bits. On 28 December one
scale per stage and $O(d)$ levels per stage reduced the address
length to $O(d^2\log(2d))$. Finally, reusing the same $O(d)$
levels at every stage reduced this to $O(d\log(2d))$. The
present proof permits many more stages because their number
no longer multiplies the number of grid levels.

\subsection{Why the grids can be reused}

Imagine that a packing is already available. We stretch it slightly
and refer to the stretched address intervals as envelopes. A large
request can round both ends inside its envelope. Many very small
requests can use a common grid cell if their peak load fits.
For a given grid there is a band of intermediate heights for
which neither argument works. A single time slot contains little
height in an average band. The issue is keeping a choice valid
throughout each lifetime, simultaneously at all slots.

\paragraph{First idea.}
At a node of a tree of time intervals, only a small load of requests
can span many of its units of time. We offer these long requests
fixed places of their own height. If one covers a child, we give
the child a new request of that height with exactly the child's
lifetime. Its placement will replace the place now occupied by the
long request. Such replacements may have different positions in
different children. The long request itself never moves.

\paragraph{Second idea.}
For each row of addresses the argument chooses new grids at
suitable time intervals. Where an earlier placement must be
protected we keep the old grid. Elsewhere we can use a coarser
grid again, subject to a lower bound on its index. We also
protect certain short gaps between earlier envelopes and move
their contents together. This gives a precise relation between
the index needed to transfer a request and the index of the
space it releases.

\paragraph{Third idea.}
With four choices the weights of the grids from coarse to fine
are $4,3,2,1$. If only the last two remain eligible, an old draw
survives with probability $3/10$. Conditional on a new draw the
probability of the third grid is now $2/3$. The product is $2/10$.
In general the total weight of the last $l$ choices is
$l(l+1)/2$. The quadratic dependence makes the loss summable
over successively shorter lists. A simultaneous estimate is needed
because a later time interval can depend on choices already fixed.

\paragraph{Reading guide and dependencies.}
The paper addresses two questions. How much information must a search
retain about individual addresses? When can we instead pack a whole
collection using just its load and maximum height?
\begin{itemize}
\item \textbf{The unrestricted scheme.}
Start with Section~\ref{alg} for the algorithm. Sections~\ref{twice}
and~\ref{gridchoice} organize time and choose grids.
Sections~\ref{sec:gapqueue} and~\ref{own} bound the space lost.
Sections~\ref{searchproof} and~\ref{round} then prove that the sweep
succeeds, and Section~\ref{time} counts its operations. Only the
elementary box construction and its threshold in Appendix~\ref{sec:box}
are needed for this route.
\item \textbf{Reductions.}
Section~\ref{intproof} uses the sweep proof for the integer reduction
and the nearly linear implementation. Section~\ref{qproof} uses the
integer reduction. Its common-slot lemma can be read independently.
\item \textbf{Faster searches.}
Taking Theorem~\ref{queue} as given, read Section~\ref{batches} before
Section~\ref{sec:sep} for the two-slot criterion. The address cuts in
Section~\ref{sec:proj} use the grouping construction of
Sections~\ref{boxalgo} and~\ref{stableproof} and bypass the two-slot
argument. For joining, start with the queue guarantee and
Section~\ref{sec:pair}. The lower-bound examples there and the
limitations in Section~\ref{limitations} can be studied separately.
\item \textbf{Small requests.}
For Theorem~\ref{sharpsmall}, go directly to Appendix~\ref{sec:box}.
Its sharper estimate is independent of the search.
\end{itemize}
The grid parameters persist through Section~\ref{intproof}.
Later sections specify their own scales. In particular, $a$ in
Sections~\ref{batches} and~\ref{sec:sep} is a freely chosen accuracy,
and $R$ in Section~\ref{sec:sep} is the width of a row in a queue packing.

\section{The algorithm}\label{alg}

The algorithm tries successively larger height bounds. In each
trial it constructs nested address grids and replaces the
smallest requests by boxes. A sweep then decides which
objects receive explicit addresses and which use shared
cells or a separate part of the strip called overflow. Once a
trial succeeds, the algorithm packs each cell and the overflow
strip separately and expands the boxes. All choices can be
made deterministic using the input order, the order in which
boxes are opened, and the order of the grids.

\subsection{Heights and grids}
Sort the distinct time endpoints. At a tie process departures before
arrivals. Use the at most $2n$ elementary slots between consecutive
endpoints, including empty slots. Write $I_i$ also for the
consecutive set of slots of a request and use inclusive slot ranges.
Compute $L$ by a sweep. Return the empty packing on the empty
instance. For the other instances put
\[
  D=1024d,\quad \theta=1/D,\quad p=D^6,\quad S=10^6p^6,
  \qquad a=1/S,\quad f=2/p.
\]
We use $D$ candidate grids, at most $p$ stages of time partition
and the much smaller error allowance $a$ for local rounding.
For use inside a cell set
\[
 P=\lceil32/a\rceil,\qquad \rho=a/(2\cdot10^{13}P^7).
\]
By the appendix, requests with load at most $C$ and heights at most
$\rho C$ can be packed in height $(1+a)C$ in polynomial time.
If needed, add $\lceil1/\rho\rceil$ equal simultaneous requests
of total height $C$ outside the original horizon and remove them
after packing.

Try $H=L(1+\theta)^i$ in increasing order for $i=0,1,\ldots$ through
the first trial reaching $nL$. In a trial use
\[
                  T_0=(1+4a)(1+\theta)H .
\]
Divide all heights by $T_0$. Thus the main strip has height one.
All subsequent widths in this trial are fractions of that height.
Use $m=S^{400}$ address rows of width $R=1/m$. Set
\[
   \beta=S^{-15},\quad\kappa=S^6,\quad
   w_1=R/(2S^6),\qquad
   w_{j+1}=w_j/(2S^{49})\quad(1\le j\le D+1).
\]
The level $j$ grid consists of cells of width $w_j$, starting at
zero. Each cell is a union of cells of the next level. Define
\[
 c_j=2Sw_j\quad(1\le j\le D+2),\qquad
 M_*=1+\sum_{j=1}^{D+2}1/w_j .
\]
The candidate indices are $2,\ldots,D+1$. The neighboring grids
are used for tests and rounding. We have $c_1=a^5R$ and
$\beta\le\rho/4$.

\paragraph{Rounding heights.}
Compute
\[
    \tau=\frac{a^2w_{D+2}}{10^5M_*},\qquad
    B=\tau^{18},\qquad h_0=\tau^{40}.
\]
Leave heights at most $h_0$ unchanged. Round every larger height
up to the first value $h_0(1+\theta)^i$, $i\ge0$, at least as
large. In the rest of the comparison and algorithm we use $h_i$
for these normalized, possibly rounded, heights. Their peak is
at most $(1+\theta)L/T_0\le 1$. The number $k$ of different
heights above $h_0$ is bounded by
\begin{equation}\label{classes}
                  k+1\le D^5=p/D.
\end{equation}
Indeed, $1/w_{D+2}\le S^{500D}$, $M_*\le S^{501D}$ and
$\log(1/h_0)\le 50000D\log S$. Since
$\log(1+\theta)\ge1/(2D)$, we get
$k+1\le 3+100000D^2\log S\le D^5$, using
$\log S\le38\log D$ and $D\ge1024$.
In particular $(k+1)f\le 2/D$.

\paragraph{The scales at a glance.}
Read the scales from left to right, starting with the normalized strip.
Each step decreases the scale by a factor of at least two.
\[
 1>\theta>f>a>\beta>R>w_1>\cdots>w_{D+2}>\tau>B>h_0 .
\]
\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l p{.69\linewidth}@{}}
\hline
Parameters & Role in the construction\\ \hline
$D,\theta$ & Number of candidate grids and relative step for trials and rounding.\\
$p,f$ & Maximum number of time stages and width allowance for long requests in a unit.\\
$S,a$ & Common base for powers and local rounding allowance.\\
$P,\rho$ & Accuracy parameter for boxes inside a cell and maximum relative request height for that algorithm.\\
$m,R$ & Number and width of address rows.\\
$w_j,c_j$ & Cell width and minimum height for rounding both ends cheaply.\\
$\beta,\kappa$ & Shared cells accept heights up to $\beta w_j$. Gaps considered for transfer have width at most $\kappa c_j$.\\
$M_*,\tau$ & Count of all cells plus overflow and the accuracy used when grouping requests.\\
$B,h_0$ & Nominal box height and maximum height of a member.\\ \hline
\end{tabular}
\end{center}
For example, rounding the bottom and the height upwards costs
less than $2w_j$. If $h_i\ge c_j$, this is at most $ah_i$.
For $h_i\le\beta w_j$ the small-request algorithm can instead
pack many requests in the same cell. The open interval
$(\beta w_j,c_j)$ between these two cases will be called a
forbidden band. Since $c_{j+1}=S^{-48}w_j\le\beta w_j$,
one height can belong to at most one such band.

\subsection{Grouping the smallest requests before the sweep}\label{boxalgo}

We describe a construction that does not need to know where a
request will go. In Section~\ref{stableproof} we show that it even
works when destinations become unavailable for prescribed sets
of slots. The key is to handle the earliest starts and latest
ends of each family separately.

Use the normalized heights, whose peak is at
most one. Put
\[
  \tau=\frac{a^2w_{D+2}}{10^5 M_*},\qquad B=\tau^{18},
                       \qquad h_0=\tau^{40}.
\]
We have $0<\tau\le1/1000$.
Keep every request of normalized height above $h_0$ individually.
Call the others tiny for the rest of the general scheme.
Collect the tiny requests into boxes, each with a specified
lifetime and nominal height $B$. Each member's lifetime will
lie in its box lifetime. We will give each box an internal
packing of height at most $(1+\tau)B$. Restore the units of
height by multiplying by $T_0$ at the end of the construction.

\paragraph{Step 1. Find cohorts with a common slot.}
Work recursively on ranges of consecutive slots, starting with
the whole horizon. A range $U$ is entered with the tiny requests
still unassigned there. Their lifetimes are contained in $U$.
Stop if the list is empty. Some earlier requests may already
be assigned to auxiliary boxes on the path down to $U$.
Call these earlier requests the old requests for this call.

Between successive slots within $U$ accumulate the heights
of arriving and departing old requests, starting at zero.
Mark the later slot whenever the integer part of this running
sum divided by $\tau$ increases. Also mark one slot of a
remaining request, for example the first slot of the first
such request in input order. Assign each remaining request
meeting a mark to the first mark it meets. The requests
assigned to one mark form a cohort. They are simultaneous.

\paragraph{Step 2. Make ordinary boxes.}
For each cohort take an initial segment in order of increasing
first slot until its height reaches $\tau^3$, or take everything
if necessary. On what is left take an initial segment in order
of decreasing last slot in the same way. Call the requests
taken in these two operations residual. Use input order to
break all ties.

Sort the rest by first slot and make consecutive lists, ending
a list as soon as its height reaches $\tau^6$. Allow a shorter
last list. Independently make such lists by last slot. Group
two requests together precisely when they have the same pair
of list indices. For each nonempty group use the shortest
range containing all its lifetimes, called its hull. Fill
boxes in input order with members of this group, closing a
box when its height reaches $B$. Keep the last box even if
partially filled. These are ordinary boxes. Use the group
hull for every one of them. Stacking the members inside a box
uses at most $B+h_0\le (1+\tau)B$.

\paragraph{Step 3. Use auxiliary boxes for residual requests.}
These boxes differ from ordinary boxes in two ways. They can
receive requests from several calls, and they use the entire
range of the call in which they are opened as their lifetime.
For each inherited auxiliary box find the maximum old load
in it on $U$. Subtract this maximum from $B$ to obtain its
available capacity for the current call.

Go through all residual requests of this call in input order.
Use any auxiliary box whose available capacity suffices,
subtracting the entire height from that capacity. If necessary
open one new auxiliary box of capacity $B$ and use it.
During this step no capacity is returned when a request
ends. In each recursive call recompute the available capacities
from the actual assigned lifetimes in its range.

\paragraph{Step 4. Recurse and complete the boxes.}
Recurse independently in each maximal range of unmarked slots.
Every unassigned request belongs to exactly one such range.
Every call with requests removes at least one of them.
Disjoint children can reuse the same capacity. The rule in
Step~3 therefore implies load at most $B$ at every slot in
each auxiliary box. Use the appendix with accuracy $\tau$ to
pack each of them in height $(1+\tau)B$. Indeed
\[
 \frac{h_0}{B}=\tau^{22}\le
     \frac{\tau}{2\cdot10^{13}\lceil32/\tau\rceil^7},
\]
since $\lceil32/\tau\rceil\le33/\tau$ and $\tau\le1/1000$.
Every new box receives at least one request. Thus there are
at most $n$ boxes.

\subsection{The time sweep and reconstruction}

An object is an individual request or a box. Write $h_i$ for
its normalized rounded height, using the nominal value $B$
for a box. At a slot its entire height is counted if the slot
belongs to the lifetime of the object.

\paragraph{Possible placements.}
A large request has $h_i\ge c_1$. It must be explicit, with its bottom
on the $w_1$-grid and reserved height $w_1\lceil h_i/w_1\rceil$.
All other requests are called flexible. Each of them may go to
overflow. Here are the other options.
\begin{itemize}
\item If $h_i\ge c_{D+2}$, the request may be explicit in one row,
with bottom on the finest grid and reserved height
$w_{D+2}\lceil h_i/w_{D+2}\rceil$.
\item A request may be assigned integrally to a level $k$ cell
when $h_i\le\beta w_k$.
\end{itemize}
For a box the only options are a shared cell or overflow,
since $B<c_{D+2}$. More precisely
$\tau^{18}\le a^{15}w_{D+2}=\beta w_{D+2}$.
The budget of
a cell of width $W$ is $(1+a)W$. Give overflow budget $b=1/(8d)$. All simultaneous explicit reservations must
lie in $[0,1)$ and be pairwise disjoint. A cell cannot be used
during an explicit reservation intersecting it in positive width.
Different cells intersecting in positive width cannot be used
simultaneously. The same cell can serve several requests.

\paragraph{Sweep.}
Sort the start and end events of the objects, processing
departures first at a tie. Start with the empty state.
A state records one placement choice for each active object.
At an arrival try every choice compatible with the state.
Test all intersections and all load budgets, summing nominal
heights for boxes. At a departure erase the corresponding
choice. Merge equal states and retain a predecessor for
each reachable state.

Accept a trial if a state survives all events. By induction
a state is reachable exactly when its choices extend to the
processed objects. At a departure no later object can meet
the departing object. At an arrival all possible conflicts
with earlier objects involve exactly the active objects.
Thus the state contains everything required for the induction.

\paragraph{Output.}
Stop at the first successful trial and follow the predecessors.
Apply the small-request algorithm of the appendix to the
nominal objects in each cell and to overflow with the stated
budgets. Allow another factor $1+\tau$ in these local
packings to expand the boxes. Dilate the main grid by
$(1+a)(1+2a)$. Keep explicit requests at their dilated bottoms
and place the separate overflow strip above the grid. Insert
the internal packings of all boxes. Section~\ref{round}
verifies the resulting height.

\section{A tree of time intervals}\label{twice}

Fix a trial $H\ge\OPT$. Take a packing of the original requests
of height at most $H$. Multiply its bottoms by
$(1+4a)(1+\theta)/T_0$ and use width $(1+4a)h_l$ for
each rounded request $l$. The resulting address intervals $E_l$,
called envelopes, are disjoint at every slot and lie in $[0,1)$.
Indeed the enlargement of each original height is at most the
factor used for the bottoms. Write $|A|$ for the width of an
address set. Only the existence proof uses this packing.

We need a bound on the number of stages even if many requests
enter and leave in a short time. For the improved running time
we use the marking construction of Raman~\cite{raman}, with
envelope widths as weights. Section~\ref{history} explains when
this construction entered the argument.
Put
\[
  \alpha=1/p,\qquad f=2\alpha,\qquad
  \xi=a^{120},\qquad J=S^8,\qquad b_i=p-i,\qquad H_1=p-1 .
\]
Stage $i$ has a single time scale $b_i$. Thus large scale
numbers correspond to stages near the root. The root has
depth zero, consists of all slots and starts with all flexible
requests. Large requests are treated separately throughout.

\paragraph{One application.}
At a node $U$ of depth $i-1$, consider only the requests passed
to it. They have their whole lifetime inside $U$. Mark its first
slot. After marking $s$, mark the first later slot $t$ in $U$
at which the width of requests covering both $s$ and $t$ is
less than $\alpha$. If no such slot exists, end with an
empty sentinel just after $U$. The sentinel is never counted
as a mark of a request. Number the actual marks consecutively.
A \emph{unit} consists of a mark and all following slots up to,
but excluding, the next mark or sentinel. A slot has integer
coordinate equal to the number of its unit. This is the copy
of scale $b_i$ at $U$. The slots of a unit strictly after its
mark form its \emph{gap}.

Call the requests containing at least three marks $X_{i-1}$.
These are the long requests at $U$. In each gap start a sum
at zero and at every change of slot add the widths of all
entering and departing requests of $X_{i-1}$. Cut when the
integer quotient of this sum by $a$ increases. A cut lies
between the two slots causing the increase. The resulting nonempty parts of gaps are the children (Figure~\ref{fig:units}). For a child $V$ put
\[
         C_i(V)=\bigcup_{l\in X_{i-1}:\ V\subseteq I_l} E_l .
\]
We suppress the node when it is understood. We keep all children
through depth $p-1$, even with empty request sets, so that the
next scale is defined on the entire child.

Of the remaining requests, give rank $b_i$ to every request
meeting a mark or crossing a cut in a gap. A request crosses
a cut if present at both adjacent slots. Pass every other
request to the unique child containing its lifetime.

\begin{figure}[htbp]
\centering
\begingroup\setlength{\unitlength}{1pt}\small
\begin{picture}(408,92)
\put(54,73){\makebox(168,14){unit 1}}
\put(222,73){\makebox(144,14){unit 2}}
\put(54,53){\color{blueink!25}\rule{24pt}{18pt}}
\put(222,53){\color{blueink!25}\rule{24pt}{18pt}}
\multiput(54,53)(24,0){13}{\framebox(24,18){}}
\put(54,53){\makebox(24,18){$s$}}
\put(222,53){\makebox(24,18){$t$}}
\put(78,36){\makebox(120,15){gap}}
\put(246,36){\makebox(120,15){gap}}
\put(78,13){\color{teal}\framebox(72,20){$V_1$}}
\put(150,13){\color{teal}\framebox(72,20){$V_2$}}
\put(246,13){\color{teal}\framebox(120,20){$V_3$}}
\put(150,33){\color{umber}\linethickness{1.4pt}\line(0,1){38}}
\put(366,62){\vector(1,0){11}}\put(381,59){time}
\end{picture}
\endgroup
\caption{Two units at one node. Each shaded mark starts its unit.
A cut between slots splits the first gap into two children.
The second gap passes to a single child. Marks stay at the parent.}\label{fig:units}
\end{figure}

\begin{lemma}[Properties of the marks]\label{marks}
At each application the following statements hold.
\begin{enumerate}
\item The envelopes of $X_{i-1}$ meeting a given unit have total
width at most $f$. In a child the total width of requests
of $X_{i-1}$ meeting but not covering the child is at most $a$.
\item A unit contains at most $1+2/a$ children. A request of
rank $b_i$ spans at most three units of this copy. The total
entering and leaving width of this rank inside any unit is at
most $1000(1+2/a)$.
\item After stage $p$ no request remains to be passed on.
A ranked request meeting a descendant node contains at least
one of its two endpoint slots. The sets $C_i$ on one path
are disjoint.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. Bound the long requests.}
Consider the unit starting at mark $s$ and ending before $t$.
A long request meeting it contains the preceding mark and $s$,
or $t$ and its successor. Missing pairs are ignored. Indeed
an interval avoiding both pairs could contain at most the two
marks $s,t$. Each pair has common width less than $\alpha$
by the marking rule. This proves the first width bound.
Each request meeting but not covering a child contributes
an internal endpoint to its sum of changes. Inside a part that
sum increases by at most $a$, proving the second bound.

\emph{Step 2. Bound the shorter requests.}
There are at most $2f\le 2$ changes by width in a gap,
since every long request contributes at most twice. This
proves the bound on children. A request meeting four units
would contain at least three marks. To bound the variation
of one rank in a unit, charge each request entering from outside
or continuing outside to an endpoint slot. A request wholly
inside contains the mark or crosses one of the gap cuts.
Each of these at most $3+2/a$ sets has total width at most one,
and each request changes activity at most twice. This implies
the stated bound.

\emph{Step 3. Bound the depth.}
At every slot in a gap the requests persisting from its left mark
have width at least $\alpha$. They have all been removed
before passing requests to a child. At a fixed slot these removed
requests at different stages are distinct and simultaneous.
After $p$ such removals the full width $p\alpha=1$ has
been accounted for. Thus no positive request can still be
passed on. A ranked request meeting a child extends outside
it by the rule defining ranks. It also extends outside every
descendant it meets, proving the endpoint claim. The sets $C_i$
arise from distinct requests simultaneously present throughout
the deepest node on the path, proving disjointness.
\end{proof}

\subsection{Replacing long requests by ranked requests}
\label{subsec:virtualranks}

A long request may be present in many successive units.
Choosing a placement separately in each of these units
would in general move the request while it is active.
We will use local choices of this kind to provide space for
\emph{other} long requests, each of which keeps a fixed
placement throughout its own lifetime.

Keep all large requests and all flexible requests that
received a rank in the marking construction. We call the
latter the \emph{real ranked requests}. Remove all long
requests, including those of $X_0$. For a node $U$ at depth
$i$, a long request $l\in X_i$ at that node and a child $V$
of $U$ with $V\subseteq I_l$, introduce one \emph{virtual
ranked request} $l[V]$. It has lifetime $V$, height $h_l$,
envelope $E_l$ and rank $b_{i+1}$. A long request meeting
only part of $V$ gives no virtual request in $V$. At depth
$p-1$ there are no children and hence no virtual requests to
introduce. This new family is used only in the comparison.
The algorithm does not have to find the marks.

\begin{lemma}[Properties of the virtual requests]\label{lem:virtualranks}
At every slot the envelopes in the comparison family are
pairwise disjoint. The requests of rank $b_{i+1}$ in a copy
at $U$ have their lifetimes inside $U$, span at most three
units of the copy and each contain an endpoint slot of
every descendant node they meet. Their total entering and
leaving width inside any one unit is at most
$1004(1+2/a)$. In each child $V$ the union of the virtual
envelopes introduced for $V$ is exactly $C_{i+1}(V)$.
\end{lemma}
\begin{proof}
At any slot each removed request has at most one active
virtual copy, since different children are disjoint. This
copy occurs only during the original lifetime, with the
original envelope. This proves disjointness. Each virtual
request is contained in a single unit and covers each
descendant node it meets. In one child all virtual requests
introduced for that child come from long requests meeting
its unit. Their total width is at most $f$ by
Lemma~\ref{marks}. There are at most $1+2/a$ children in a
unit and each contributes at most twice its total width to
the changes there. Adding $2f(1+2/a)$ to the bound of
Lemma~\ref{marks} for the real rank gives the stated bound.
The identity with $C_{i+1}(V)$ follows from its definition.
\end{proof}

In what follows, a ranked request always means either a real
or a virtual ranked request. In particular, when we include
earlier ranked envelopes at a descendant node, the fixed sets
$C_j$ of its ancestors are already included. We will restore
all the long requests in Lemma~\ref{lem:seats}.

\section{Choosing the address grids}\label{gridchoice}

We next choose a partition into cells for every slot of time.
The choices in this section and the next two sections are used
only to prove that the finite search succeeds.

\subsection{Periods and inheritance}
Discard a ranked request if its envelope straddles a row boundary.
Throughout the comparison, discarding means assignment to overflow.
At one slot at most one active envelope straddles each boundary.
The loss in height is at most $mc_1\le a$. Each other envelope
has a home row.

For every copy of a scale $r$, independently in each row, and for
each integer $b'$ choose a boundary uniformly among the $J$ integers
starting at $2Jb'$. Here $J=S^8$ is the period parameter.
Successive boundaries determine half-open periods on the coordinate
of this scale. Intersect each period with the copy. Thus each period
consists of at most $3J$ whole units. At each period use an independent
uniform variable in $[0,1)$ for the grid draw. The draws are independent
of the boundaries. Only finitely many variables affect the construction.

For $0\le r<H_1$ and $1\le j\le D+2$ define $\mathcal B_{rj}(t)$
to be the union of all level $j$ cells touching, in positive
width, any envelope of a request of rank strictly above $r$
active at slot $t$. Include real and virtual ranked requests even
if discarded. Large requests are excluded. In one copy, group
earlier ranked requests by an endpoint of the copy they meet,
using Lemma~\ref{lem:virtualranks}. If they cover both, give
priority to the first. The union of expanded cells for the first
group can only decrease and the union for the last can only
increase. Hence total variation on any one grid is at most two.
For a consecutive range $V$ put
\[
 \mathcal V_r(V)=\sum_{j=1}^{D+2}\sum_{t,t+1\in V}
       |\mathcal B_{rj}(t)\mathbin\triangle \mathcal B_{rj}(t+1)|.
\]
We have $\mathcal V_r(V)\le2(D+2)\le4D$.

At the outer scale take $\mathcal B_{H_1,j}(t)=\varnothing$ and $\mathcal V_{H_1}(V)=0$.
In the copy of $r$ write $N_r(t)$ for the slots within coordinate
distance $4J$ of $t$. In a period of a row we \emph{continue} if
there is a slot $x$ of the period with $\mathcal V_r(N_r(x))>\xi$.
Otherwise we \emph{stop}. The outermost scale $H_1$ always stops.
The source starting at rank $r$ in a row at a slot is the first
stopping scale $s\ge r$. Thinking from the root downwards, one
uses a new draw at a stop and inherits the old choices at a
continuation. All stopping decisions are made before drawing
any grid indices.

Discard a rank $r$ request if it crosses a boundary of its home
row at any scale $s\ge r$. Such a request meets at most three units
of its own scale and only one on any earlier scale, by the construction
of the time tree. For a surviving request the periods on all these
scales, hence also its source, are fixed over its lifetime.

\paragraph{Where can a row continue?}
For $0\le r<H_1$, say that continuation is possible at $t$ on scale $r$ if
$\mathcal V_r$ on the neighborhood of radius $8J$ centered there
exceeds $\xi$. This deterministic condition is necessary for
continuation since periods have length at most $3J$. In
a stopping period the test with radius $4J$ gives at most
$\xi$ at each of its slots.

\begin{lemma}[Number of units that can continue]\label{possible}
For $0\le r<H_1$, in a unit of scale $r+1$, at most $S^{180}$ distinct units of
scale $r$ can contain a slot of the given unit with possible
continuation. For $0\le r\le s$, in a unit of scale $s$, the slots with possible
continuation at all scales $r,\ldots,s-1$ lie in at most
$S^{180(s-r)}$ units of scale $r$, counting copies separately.
\end{lemma}
\begin{proof}
Work within the interval of the given unit, separately for
each of at most $2(1+2/a)$ copies at a transition.
The first and last $8J+2$ units in coordinate distance $r$
from the ends account for at most $16J+8$ unit indices per copy.
For the remaining slots the witnessing neighborhoods are
contained in the interval. Pick one witness per unit index
and group indices by their residue modulo $20J$. Within each
residue the neighborhoods are disjoint. Their variations sum to
at most the variation of the copy, which is at most $4D$.
Each witness contributes more than $\xi$, so there are at most
$4D/\xi$ witnesses per residue. Including the end units gives
\[
 2(1+2/a)(16J+8+20J\cdot4D/\xi)
 \le 624S^{130}\le S^{180},
\]
using $J=S^8$, $\xi=S^{-120}$, $D\le S$ and $1/a=S$.
For the second assertion, start with the one unit of scale $s$.
Each downward step retains at most $S^{180}$ units per current
unit by the first assertion. A slot satisfying all the continuation
conditions survives every step. After $s-r$ steps the product is
$(S^{180})^{s-r}$. When $s=r$ there is just the original unit.
\end{proof}

\subsection{Where the coarse cells can change}

The next partition allows us to test the effect of a previous
draw even when the time interval on which it is used has
arbitrarily many descendants.

\begin{lemma}[Partition at grid changes]\label{split}
In each depth $i$ node $U$, $1\le i<p$, put $r=b_{i+1}$.
Before any samples, we can split $U$ into at most $S^{200}$
consecutive intervals. Every slot at which continuation is possible
on scale $r$ lies in an interval of the first kind, consisting of
one unit. Throughout any interval $I$ of the second kind every row
stops on scale $r$. Extending $I$ by $4J$ units on either side
within this copy gives $I^+$ with $\mathcal V_r(I^+)\le3\xi$.
\end{lemma}
\begin{proof}
Mark each unit with possible continuation, using it as one
interval of the first kind. There are at most $S^{180}$ marked
units by Lemma~\ref{possible} since $U$ lies within one unit of
scale $r+1$. In each remaining run of units, start an interval
of the second kind. Accumulate the changes in the definition
of $\mathcal V_r$ from left to right. Split before a slot whenever the
integer part of this sum divided by $\xi$ increases. We use
at most $2S^{180}+1+4D/\xi\le S^{200}$ intervals in total.
Each interval $I$ of the second kind has $\mathcal V_r(I)\le\xi$.
The $4J$ neighborhoods at its two ends each have variation
at most $\xi$ since all rows stop there. Together these ranges
cover all changes in $I^+$.
\end{proof}

\paragraph{A simultaneous fixing observation.}
We give details to avoid a dependence of the row count on $n$.
One event will collect tests in one coordinate unit.
Group independent random variables so each event involves at
most $K$ groups and each group affects at most $K$ events.
If each event has probability at most $z$ with $zK^K<1$,
all events can be avoided. Fix groups successively. Divide each
event probability conditional on earlier fixings by $zK^b$,
where $b$ counts its fixed groups. Initially the ratios are
at most one. At each step the sum over affected events is
at most $K$ before fixing. By averaging, some fixing does
not increase that sum with the old denominators. Each affected
event now has probability at most $zK^{b+1}$. Others are
unchanged. At the end all failure probabilities are strictly
below one and hence vanish.

We will use tests on sums of $m$ independent contributions,
each with a range of length at most $R$, including conditional
expectations with the remaining randomness integrated out.
A deviation of $\xi$ in either direction has probability
at most $2\exp(-2\xi^2m)$. Indeed after scaling a summand
to $X\in[0,1]$, the second derivative of
$\ln\mathbb E\exp(y(X-\mathbb EX))$ is a variance under
tilted probabilities and is at most $1/4$. The function
and first derivative vanish at zero. Multiply the resulting
bounds $\exp(y^2/8)$ over rows and use Markov's inequality at
$y=4\xi$ and $y=-4\xi$.

In all uses below at most $A_*=S^{2000S}$ tests are combined
into a single event. The number of groups per event and the
number of events per group are both at most $K=S^{10}$.
The exponent in $K^K$ bounds the number of groups
on which one event depends. The base bounds the number
of events affected by one group. The union bound gives
$z=2A_*\exp(-2\xi^2m)$, and
\[
 \ln(zK^K)=\ln 2+2000S\ln S+10S^{10}\ln S-2S^{160}<0.
\]
Here $\xi=S^{-120}$ and $m=S^{400}$. All these choices are for
existence only.

\subsection{Simultaneous estimates}\label{sampling}

First fix the boundaries scale by scale. For a unit test the
width of the rows having a boundary within coordinate distance
$40$. At most $82$ integers can cause the event in a row and
each has probability at most $1/J$. Thus the fixing observation
ensures width at most $82/J+\xi$ in every unit. In detail,
for integer coordinate $z$ the three boundary groups indexed by
$\lfloor z/(2J)\rfloor$ and its two neighbors suffice. Each
group consists of all rows in the same copy at that index.
Each affects at most $6J+100$ units. These bounds are below
$S^{10}$. At any slot a discarded request crossing a period
boundary sees such a boundary within distance $40$ because
its span is at most three units. The sum of the charges over
all scales is at most $p(82/J+\xi)\le a$, by disjointness
in the affected rows.

Next fix the variables for grid draws in decreasing order of
scale. With the boundaries fixed, each test at a unit on the
current scale uses only one draw per row there. Group the draws
by the boundary starting their period, using its index $b'$.
At most three groups per unit and at most $6J+100$ units per
group suffice as before. Two families of tests will be imposed
\emph{together} when fixing that scale, one in
Lemma~\ref{lem:gaptests} and one in Lemma~\ref{lem:jointband}.
Each will use at most $S^{1000S}$ tests per unit. Their sum
is within the allowance $A_*$. When we test an expectation
we always condition on all the choices already fixed.

\section{Reusing a reserve when grids can become coarser}
\label{sec:gapqueue}

We now explain how to handle short gaps when all time scales use
the same $D$ candidate grid indices. The issue is that a transfer
in a gap at level $j$ releases space in a level $j$ cell but
can need a cell at level $j-1$ or coarser. Moving a later request
to an arbitrary released gap could therefore violate the size
condition for a shared cell. We keep track of the first grid
index still eligible at an address. This index can only increase
along a path in the time tree, even if the sampled grid itself
gets coarser.

Throughout this section, a ranked request can be real or virtual.
All references to its lifetime, height and envelope apply equally
to the two kinds of requests. Use the candidate indices
$2,\ldots,D+1$, with neighboring levels $1$ and $D+2$ used in
the tests. Set
\[
  \mathcal I=\{2,\ldots,D+1\},\qquad
  \ell(u)=D+2-u\quad(2\le u\le D+2),\qquad e=a^4.
\]
Use the weights
\[
 t_j=\ell(j),\qquad W(u)=\sum_{j=u}^{D+1}t_j
                    =\frac{\ell(u)(\ell(u)+1)}2 .
\]
We use $D+2\le S$, $p\le S$ and the ratios of consecutive
widths specified in Section~\ref{alg}.

\subsection{Which gaps to use}

For a stopping period $P$ of scale $r$ in one row, write
$A_j$ for the union in that row of the cells in $\mathcal B_{rj}(x)$ over
$x\in P$. As before, $\mathcal B_{rj}(x)$ expands the envelopes of
earlier ranked requests active at $x$ to whole level $j$ cells.
Here and below earlier means of rank strictly greater than $r$.
The row at the outermost scale has no earlier envelopes.

For $j\in\mathcal I$ let a gap at $j$ mean a maximal interval of
the row outside $A_{j+1}$. Write
\[
      l_j=\beta w_j/4,\qquad v_j=\kappa c_j .
\]
Select a gap $G$ at $j$ if all three conditions hold (Figure~\ref{fig:neighbors}).
\begin{enumerate}
\item Its width is in $[l_j,v_j]$.
\item The two level $j+1$ cells immediately adjacent to the
gap exist in the row and belong to $\mathcal B_{r,j+1}(x)$ for every
$x\in P$. We call these its neighbors.
\item The gap and its two neighbors lie in the same level
$j-1$ cell.
\end{enumerate}
\begin{figure}[htbp]
\centering
\begingroup\setlength{\unitlength}{1pt}\small
\begin{picture}(408,72)
\put(24,49){\makebox(360,16){one level $j-1$ cell}}
\put(24,27){\color{blueink!14}\rule{360pt}{20pt}}
\put(144,27){\color{white}\rule{120pt}{20pt}}
\multiput(124,27)(140,0){2}{\color{teal!55}\rule{20pt}{20pt}}
\multiput(24,27)(20,0){18}{\framebox(20,20){}}
\put(144,27){\makebox(100,20){$G$}}
\put(134,11){\vector(0,1){15}}\put(274,11){\vector(0,1){15}}
\put(140,5){\makebox(128,12){permanent neighbors}}
\end{picture}
\endgroup
\caption{A selected gap, drawn schematically. Each small rectangle
is a level $j+1$ cell. Shading indicates $A_{j+1}$. The two
neighbors must be present at every slot of the period, whereas
the other shaded cells need only be present at some slot.}\label{fig:neighbors}
\end{figure}

Define $M_j$ to be $A_j$ together with all level $j$ cells
meeting selected gaps at $j$ in positive width. All these sets
are determined before sampling any grid indices. The tests use
\[
 \frac{v_j}{w_{j-1}}=S^{-42},\qquad
 \frac{v_j}{w_{j+1}}=4S^{56},\qquad
 \frac{2w_{j+1}}{l_j}=4S^{-34},\qquad
 v_j+2w_{j+1}\le\beta w_{j-1}.
\]
In particular $v_{j+1}<l_j$.

\begin{lemma}[The index after a gap]\label{lem:gapmask}
The sets $M_j$ are nested, with
$A_j\subseteq M_j\subseteq A_{j-1}$. At any point of a selected
gap at $j$, the largest candidate index whose $M$ set contains
the point is exactly $j$.
\end{lemma}
\begin{proof}
A selected gap and its neighboring cells lie in one level $j-1$
cell touching an earlier envelope. This proves both inclusions,
hence $M_{j+1}\subseteq A_j\subseteq M_j$ whenever both indices
are candidates. A gap $G$ at $j$ is a union of level $j+1$
cells and misses $A_{j+1}$. It also misses $A_{j+2}$, so it
lies inside one gap at $j+1$. That larger gap cannot be selected,
since its width is at least $l_j>v_{j+1}$. Thus no cell of
$M_{j+1}$ touches the interior of $G$. For the last candidate
index the second assertion is immediate.
\end{proof}

\paragraph{The current threshold.}
Before any choices, every point is available and has threshold
$2$. At each stop replace the threshold $u$ at a point $y$ by
\[
  v=\max\big(\{u\}\cup\{j+1:j\in\mathcal I,\ y\in M_j\}\big).
\]
At a continuation set $v=u$. We define the thresholds
irrespective of whether the point is still available.
An available point of threshold $u$ has a current index $j_{\rm old}$
drawn at its most recent stop. It takes the value $j$ with
probability $t_j/W(u)$ for $u\le j\le D+1$. Use the same
uniform random number $Z\in[0,1)$ for all available points of
one row at one stop. Choose the unique $j$ satisfying
\[
            W(j+1)\le ZW(u)<W(j).
\]
At a new stop freeze the point at
its old level $j_{\rm old}$ if $j_{\rm old}<v$. Otherwise it stays available and
receives a new draw with threshold $v$. A continuation changes
neither availability nor the index. The first, outermost stop
simply samples at threshold $2$. A point at threshold $D+2$
cannot be available. All frozen cells keep their levels in
every subsequent refinement on this path.

Here and below availability means eligibility for a new grid
choice. A frozen cell can still receive requests.

\paragraph{Consistency of the cells.}
For each $j\in\mathcal I$, the set of points of threshold
strictly above $j$ is a union of level $j$ cells, since it is
a union of the earlier sets $M_j$. In a level $j-1$ cell all
points of threshold at most $j$ have precisely the same history
of thresholds. Indeed all earlier thresholds are at most $j$
there, and all relevant membership tests at indices below $j$
are constant throughout the cell. The common draws therefore
give those points identical histories of indices and availability.
In particular an available point of index $j$ has its entire
level $j$ cell available with the same index. The next freezing
test at this level is constant on that cell, and every new
draw again gives whole cells. A new level $j$ cell cannot
overlap a previously frozen finer cell. Such a finer cell has
threshold strictly above $j$ on the whole level $j$ cell.
It cannot overlap a previously frozen coarser cell either,
since that cell would contain the available point. This proves
consistency by induction.

\paragraph{Which parts of a gap are frozen now?}
Consider a node $U$ at depth $1\le i<p$ and the step to
$r=b_{i+1}$. Just before this step the old thresholds,
availability and indices are constant in time throughout $U$,
since the node lies in one unit of each earlier scale. Denote
the old threshold at $y$ by $u(y)$.
In each row stopping at $r$, for each selected gap $G$ at $j$
put
\[
              G^*=\{y\in G:u(y)\le j\}.
\]
Call $G$ used if $G^*$ has positive width and its points
are available with old index $j$. By consistency and condition
3 the points in $G^*$ have a common old threshold $u$ and
common histories. They all freeze at $j$ in this step since
their new threshold is $j+1$ by Lemma~\ref{lem:gapmask}.
We give $G$ the two labels $(u,j+1)$. Its useful part is
$G^*$. Distinct useful parts are disjoint at a slot, even over
all stages. At a single stage this follows from their common
old indices on an intersection and disjointness of the gaps
at one level. At later stages only points still available
can enter useful parts.

\begin{lemma}[Width outside the useful parts]\label{lem:useful}
At every slot of $U$, summed over all used gaps in this step,
\[
                     \sum_G |G\setminus G^*|\le e .
\]
\end{lemma}
\begin{proof}
Fix a slot $x$. A point of $G\setminus G^*$ for a gap at $j$
was already covered by $M_j$ at some earlier stop. Fix the
earlier scale $h>r$ and the candidate $j$. In each row with
this earlier stop put primes on the corresponding sets
$A'_j,M'_j$.

\emph{Step 1. Exclude changes of the earlier envelopes.}
Consider level $j+1$ cells whose membership in $\mathcal B_{h,j+1}$
varies in the radius $4J$ neighborhood of $x$ on scale $h$.
If any row stops at $h$ at this slot, the stopping test gives
total width at most $\xi$ for these cells in the entire strip.
All the relevant earlier periods lie inside this same
neighborhood. Enlarge the changing cells by $4v_j$ on both
sides. Their total enlarged width is at most
$(1+32S^{56})\xi$. For a point $y$ outside this exclusion, the
earlier $A'_{j+1}$ within distance $3v_j$ agrees with the earlier
$\mathcal B_{h,j+1}(x)$. All envelopes used by this latter set occur
among the envelopes defining $\mathcal B_{r,j+1}(x)$. In particular
if $y\in G$ then $G$ misses $A'_{j+1}$, since $|G|\le v_j$.

\emph{Step 2. Compare the earlier gap.}
Thus $G$ is contained in an earlier gap $G'$ at the same $j$,
of length at least $l_j$. That gap cannot have been selected.
Otherwise $G\subseteq M'_j$ would contradict the positive
width of $G^*$. Suppose first that $|G'|\le v_j$.
Both neighboring cells of $G'$, if present, are within distance
$3v_j$ of $y$ and have stable membership, by Step~1. Because
they belong to $A'_{j+1}$ they are present in every slot of
the earlier period. Hence $G'$ can fail selection only near
a level $j-1$ boundary, including the boundary of the row.
The point $y$ is then within $2v_j$ of such a boundary.
This costs at most $8v_j/w_{j-1}$ in total.

If $|G'|>v_j$ and $y\in M'_j$, the level $j$ cell containing
$y$ must meet $A'_{j+1}$. Indeed otherwise this entire cell
would lie in $G'$ and could not meet any selected earlier
gap. Thus $y$ is within $w_j$ of an end of $G'$. In the
different rows the earlier gaps of this size are disjoint,
so their end portions cost at most $2w_j/v_j$ altogether.

\emph{Step 3. Sum the exclusions.}
At fixed $j$, gaps in the current step are disjoint. We may
therefore sum the three bounds first over the earlier scales
and then over $j$. Using $p,D\le S$ gives
\[
 pD\big((1+32S^{56})\xi+8S^{-42}+2w_j/v_j\big)
           \le S^{-4}=e,
\]
where $2w_j/v_j=S^{-7}$ is independent of $j$.
\end{proof}

\subsection{The conditional tests for a change of threshold}

The next estimates are needed simultaneously. They compare
the points kept for a further draw with the points lost to
the new gaps. The two populations are controlled by examining
the same random variable.

In $U$ let $A(u)$ be the set of points available just before the
step to $r$, with old threshold $u\in\mathcal I$. Its width is
constant throughout $U$. For $u\le v\le D+2$ let $E_{uv}(x)$
be the portion of $A(u)$ whose new threshold at slot $x$ is $v$.
Define
\[
 P_{uv}(x)=\frac{t_u|E_{uv}(x)|}{W(u)}.
\]
Write $F_{uv}(x)$ for the width in $E_{uv}(x)$ staying available,
and $N_{uv}(x)$ for the width of points therein having old
index $v-1$ if $v>u$, with $N_{uu}=0$. For $u<q\le v$ with
$q\le D+1$, also write $F_{uvq}(x)$ for the width of points
in $E_{uv}(x)$ having old index at least $q$. This last quantity
counts the points that would survive a change from $u$ to $q$,
including those that freeze at this step because their old
index is below $v$. All three quantities are measured before
any new draw. By construction
\begin{equation}\label{eq:thresholdsum}
  \sum_{v\ge u}P_{uv}(x)=t_u|A(u)|/W(u).
\end{equation}
All these quantities are constant on each child $V$ of $U$
because a child lies in one unit of $r$ in every row.

\begin{lemma}[Tests for the reserve]\label{lem:gaptests}
The grid sampling can enforce the following estimates at all
nodes and slots, for all $2\le u\le D+1$ and $u\le v\le D+2$.
\begin{align}
  N_{uv}(x)&\le P_{uv}(x)+e,\label{eq:queueN}\\
  \frac{F_{uvq}(x)}{W(q)}
       &\le \frac{|E_{uv}(x)|}{W(u)}+\frac{e}{D+1}
                   && (u<q\le\min\{v,D+1\}),\label{eq:queueFvirtual}\\
  \frac{F_{uv}(x)}{W(v)}
        &\le \frac{|E_{uv}(x)|}{W(u)}+\frac{e}{D+1}
                   && (v\le D+1),\label{eq:queueFstrong}\\
  \frac{t_v F_{uv}(x)}{W(v)}
        &\le P_{uv}(x)+e && (v\le D+1).
        \label{eq:queueF}
\end{align}
Also $F_{u,D+2}(x)=0$.
\end{lemma}
\begin{proof}
\emph{Step 1. Condition on the right choices.}
Fix all boundary choices first, and then the grid choices in
decreasing order of scale. Split each test into rows according
to the source $s>r$ of the old index, that is, the most recent
stop among the scales above $r$. In the rows for one $s$, the
set $E_{uv}(x)$ is already determined just before sampling the
raw indices of $s$. Indeed the earlier mask decisions depend
only on the boundaries. Availability at the entrance to the
draw at $s$ depends on the indices fixed at higher scales.
All intervening scales continue. The change to threshold $v$
uses masks independent of the raw indices.

For $v>u$, a point in the test set has probability
$t_{v-1}/W(u)\le t_u/W(u)$ of having index $v-1$.
For $u<q\le v$ with $q\le D+1$, the probability of index
at least $q$ is $W(q)/W(u)$. This proves the claimed expectation
bound for \eqref{eq:queueFvirtual}. In particular $q=v$
gives the probability of survival if $u<v\le D+1$.
For $v=u$ survival is certain and the first test is trivial.
Thus the conditional expectations in the first two tests
are bounded by their respective right sides without the error
terms, restricted to these rows. Contributions of different rows
are independent, and each lies between zero and the row width.

\emph{Step 2. Bound the number of tests.}
For a unit on scale $s$, the number of nodes contributing for
the pair $r,s$ is at most
$(1+2/a)S^{180(s-r-1)}$. This is the count of units where
continuation is possible on all intervening scales from
Lemma~\ref{possible}, multiplied by the number of children
in such a unit. In each node use one representative slot
of each interval of Lemma~\ref{split}. On an interval of
the first kind the choices and masks at $r$ are constant,
since the interval is contained in one unit. On an interval
$I$ of the second kind every row stops. We claim the change
of the threshold assignment on $I$ is confined to a set
of width at most $a^{30}$.

Indeed on $I^+$ the total width of cells changing their
membership in any $\mathcal B_{r,j+1}$, summed over $j$, is at most
$3\xi$ by Lemma~\ref{split}. Enlarge each such cell by
$4v_j$ on both sides. To decide membership of a point in
$M_j$ one only needs the level $j+1$ cells within $3v_j$.
First inspect its level $j$ cell. If that cell misses
$A_{j+1}$, it lies inside a single gap. Testing the length
of the gap can stop once $v_j$ is exceeded. For shorter
gaps inspect the two neighbors and the level $j-1$
boundaries as well. This proves the claimed locality.
Since the periods of all slots of $I$ lie in $I^+$,
outside the enlarged union the test gives the same answer
in all those periods. The union has width at most
$3(1+32S^{56})\xi\le a^{30}$. The old values remain fixed
on $U$. This proves the claim and the same change bound for
each of the two left sides on the given rows and for their
conditional expectations.

\emph{Step 3. Fix the variables.}
There are at most $2(D+2)^3$ tests per representative and
scale pair. The count from Step~2 and the bound of
Lemma~\ref{split} yield fewer than $S^{1000S}$ tests per
unit of $s$ for these additional estimates. They concern
only the raw indices in that unit, with the same bounded
dependencies as in Section~\ref{sampling}. Apply the
simultaneous fixing argument there, also to these tests,
with tolerance $\xi$ at each representative. Each side
of a comparison can change by at most $a^{30}$ away from
a representative. Adding over at most $p$ choices of $s$
gives $p(\xi+2a^{30})\le e/(D+1)$. This proves
\eqref{eq:queueN} and \eqref{eq:queueFvirtual}.
For $u<v\le D+1$ take $q=v$ in \eqref{eq:queueFvirtual}
to obtain \eqref{eq:queueFstrong}, which also holds for $u=v$.
Multiplying the latter by $t_v\le t_u\le D$ yields
\eqref{eq:queueF}. A threshold $D+2$ has no available
points by the freezing rule.
\end{proof}

\subsection{Transferring the contents of used gaps}

Fix the step to scale $r$ in a node $U$. For every used gap
of labels $(u,v)$ put $j=v-1$. Consider a request of rank at
most $r$ active at a slot of the period and meeting the gap
in positive address width. Its envelope lies inside the gap
and its two neighbors. Indeed each neighbor contains part of
an earlier envelope active at that slot. Disjointness prevents
the request from passing through either neighbor. In particular
\begin{equation}\label{eq:queuewidth}
        h_l\le v_j+2w_{j+1}\le\beta w_{j-1}\le\beta w_{u-1}.
\end{equation}
Thus a transfer from this gap may use any cell of index
at most $u-1$.

After the row and period boundary tests, examine the requests
of rank at most $r$ that have no earlier assignment. Whenever
such a request meets a used gap $G$ in positive address width
at some slot, give it a \emph{gap transfer} at $U$. Test the
intersection with $G$ even when it misses $G^*$. A survivor
of rank $r$ stays inside one period of its home row on this
scale. This also holds for a virtual request of rank $r$,
which lasts for one child. A request of lower rank is contained
in one child. Consequently the same gap with its two labels
is available throughout the lifetime. If several used gaps
qualify, choose one of them. A transfer made at this step takes
priority over all later transfer and home placement rules.

Let $d_{uv}(x)$ denote the aggregate height of gap transfers
of these labels active at slot $x$ and charged at $U$.
For a child $V$ write $m_{uv}=\max_{x\in V}d_{uv}(x)$.
For $u=v$ put both quantities equal to zero. Define
$R_{uv}(V)$ as the union of useful parts of the used gaps
of these labels in the child. These sets are constant on the
child since the child lies in one unit.

\begin{lemma}[Demand and release]\label{lem:queuerelease}
At every slot and in every child, respectively,
\begin{align}
      d_{uv}(x)&\le P_{uv}(x)+3e,\label{eq:queuedemand}\\
      \sum_{u,v}(m_{uv}-|R_{uv}(V)|)_+&\le a .
         \label{eq:queuerelease}
\end{align}
Here $(z)_+=\max\{z,0\}$. The sets $R_{uv}(V)$ with $u<v$
are disjoint, lie in fixed cells of level $v-1$ and are
disjoint from all earlier released useful parts. They avoid
the envelopes of simultaneous ranked requests placed at home
and all simultaneous large reservations.
\end{lemma}
\begin{proof}
At a slot the charges to one used gap have disjoint envelopes,
extending in total by at most $2w_{j+1}\le4S^{-34}|G|$
beyond the gap. A charge inside its useful part contributes
to the width $N_{uv}(x)$. For the other portions use
Lemma~\ref{lem:useful}. Summing the overhang for a fixed pair
of labels costs at most $4S^{-34}\le e$. Inequality
\eqref{eq:queueN} proves \eqref{eq:queuedemand}.

For each pair take a slot in $V$ attaining its maximum.
The useful parts charged at this slot belong to $R_{uv}(V)$.
The same bounds on the omitted width and the overhang give
\[
 m_{uv}\le |R_{uv}(V)|+2e .
\]
The sum of the errors is at most $2D(D+1)e\le a$,
since $D+2\le S$ and $e=S^{-4}$. This proves
\eqref{eq:queuerelease}.

Every useful part freezes at level $j=v-1$, disjoint from
earlier frozen cells. A rounded large reservation touching
the gap would cover its whole level $j-1$ cell and hence
a simultaneous earlier envelope in a neighboring cell.
The earlier ranked requests avoid the gap by the definition
of $A_{j+1}$. Every request of rank at most $r$ meeting a
used gap is transferred or discarded. This proves all the
disjointness assertions.
\end{proof}

\subsection{The reserve indexed by the first eligible level}

The quantities $A(u)$ are measured just before a step. Thus
a point in $A(u)$ does not yet know which new threshold $v$
it will encounter. The important feature of
\eqref{eq:thresholdsum} is that one reserve for $u$ can cover
all those possibilities.

\begin{lemma}[Cost of gap transfers]\label{lem:gapqueue}
All gap transfers can be assigned to cells and an auxiliary
overflow interval of length at most
\[
                        2/(D+1)+3pa .
\]
At most $D$ groups per node are needed, each with a common
vector of fractions satisfying the cell size condition.
\end{lemma}
\begin{proof}
\emph{Step 1. State the invariant.}
At the entrance to $U$, for each $u\in\mathcal I$ keep a
nonnegative density $H_u$ of total mass
\[
                    Z_u=t_u|A(u)|/W(u)+4(D+1)e .
\]
The densities use only the auxiliary interval and parts of
earlier released sets in cells of index at most $u-1$ that
remain fixed on $U$. Pointwise, the sum of the densities
and all active earlier gap transfers is at most one,
including in the auxiliary interval.

Initially all points are available with threshold $2$.
Thus at depth one we use disjoint parts of the auxiliary
interval of total length
$t_2/W(2)+4D(D+1)e\le 2/(D+1)+a$.

\emph{Step 2. Serve the requests and keep the unused parts.}
Give each gap transfer of height $h$ and old threshold $u$
the density $h H_u/Z_u$. Its integral over a cell gives the
amount sent to that cell. Its integral over the auxiliary interval
gives the amount sent to overflow. This uses the same proportions
throughout its lifetime, independently of the other label.
The cell size condition follows from \eqref{eq:queuewidth}.
At a slot the total charge to $u$ is at most $Z_u$ by
\eqref{eq:thresholdsum} and \eqref{eq:queuedemand}.

Fix a child $V$ and abbreviate $P_{uv}(x)$ there by $P_{uv}$.
Keep the fraction
\[
                      1-\frac{\sum_v m_{uv}}{Z_u}
\]
of $H_u$ for further use in this child. The fraction is
nonnegative by \eqref{eq:queuedemand} and the constancy
of $P_{uv}$ on $V$. At every slot of the child the actual
charges use at most the complementary fraction.

\emph{Step 3. Allocate the retained mass and the new releases.}
For each pair put
\[
                  b_{uv}=\min\{m_{uv},P_{uv}\}.
\]
The retained mass of $H_u$ is at least
$\sum_v(P_{uv}-b_{uv})$. Indeed, by
\eqref{eq:queuedemand} the sum of $m_{uv}-b_{uv}$ over $v$
is at most $3(D+1)e$. This fits into the additive term in
$Z_u$. Distribute the amounts $P_{uv}-b_{uv}$ to the
child labels $v\ge u$, dropping the last label $D+2$ which
has no survivors. This is feasible because an earlier cell of
index at most $u-1$ also has index at most $v-1$.

For $u<v$ add up to $b_{uv}$ from the set $R_{uv}(V)$ at
density one. These addresses are in cells of index $v-1$
and are available by Lemma~\ref{lem:queuerelease}. The total
shortfall in these additions is at most $a$ by
\eqref{eq:queuerelease}. Supply that much extra auxiliary
space if needed. We have now supplied $\sum_{u\le v}P_{uv}$
for each child label $v\le D+1$.

\emph{Step 4. Check the new invariant.}
By \eqref{eq:queueF}, the width of points newly available
at threshold $v$, multiplied by $t_v/W(v)$, is at most
$\sum_{u\le v}P_{uv}+De$. These are exactly the available
points for the next step, including the ones that continued
without drawing. Add the required errors and the new
$4(D+1)e$ allowances, using extra auxiliary length at most
$D(5D+4)e\le a$ in total, discarding any surplus. This proves
the invariant.

A separate piece of auxiliary space per depth suffices, as
nodes at the same depth have disjoint slot ranges. Its total
length is bounded by
\[
             \frac{2}{D+1}+a+2pa\le\frac{2}{D+1}+3pa .
\]
This bound also bounds the simultaneous overflow from these
transfers.
\end{proof}

\subsection{Band losses caused by an earlier frozen cell}
\label{subsec:imposedgap}

The test for membership in a used gap is made on $G^*$, which
can be shorter than $G$. We must check that an envelope charged
in the band of a frozen cell cannot escape the transfer rule
merely because it touches the cell only at the end of the gap.

\begin{lemma}[Imposed band at one step]\label{lem:imposedgap}
Fix a slot $x$ and a step to scale $r$. Consider simultaneous
requests of rank at most $r$ disjoint from the envelopes defining
$\mathcal B_{r,j+1}(x)$, in the band
$\beta w_j<h_l<c_j$ of a level $j$ cell frozen at this step
that touches their envelopes. Summed over the candidate levels,
those not meeting a used gap at their level have total height
at most $a^2$.
\end{lemma}
\begin{proof}
Fix $j$ and work in rows with a stop at $r$. As in
Lemma~\ref{lem:useful}, exclude level $j+1$ cells changing on
the radius $4J$ neighborhood on scale $r$ or on any earlier
stopping scale of the row. Enlarge each excluded cell by
$10v_j$ in both directions. Exclude also strips within
$6v_j$ of a level $j-1$ boundary. If an envelope is within
$4v_j$ of one of the original exclusions or boundaries,
its entire length is accounted for by these enlargements,
since it is shorter than $2c_j$. In all remaining cases,
within distance $3v_j$ of the envelope the current $A_{j+1}$
equals the current $\mathcal B_{r,j+1}(x)$, and each earlier
$A'_{j+1}$ is contained in it.

The envelope, apart from at most $w_{j+1}$ at either end,
lies in one current gap $G$ at $j$. Indeed every full
level $j+1$ cell in the envelope misses $\mathcal B_{r,j+1}(x)$.
The covered width in $G$ is at least
$\beta w_j-2w_{j+1}\ge l_j$.
Let $C$ be a level $j$ cell meeting the envelope and frozen
at this step. If $|G|>v_j$, the cell $C$ cannot lie within
$G$ since it must meet $A_{j+1}$ or a selected gap. The
envelope is within $w_j+2c_j$ of an end of this long gap.
For each fixed $j$, the total width accounted for in this way
is at most $12c_j/v_j$ by counting long gaps over the rows.

Suppose $|G|\le v_j$. Our exclusions imply that $G$ is selected.
If $C$ meets $G$ then $G$ is used. Even when $C$ misses $G$,
the cell meets one of its neighboring cells because the
envelope extends at most $w_{j+1}$ beyond $G$ at each end.
All of $C$ and $G$ lie inside the same level $j-1$ cell.

Assume $G$ is not used. By consistency of the old histories,
the availability and old index $j$ on $C$ imply that
$u(y)>j$ at every point of $G$. Choose a point of $G$
in the envelope. At some earlier stop its position was
included in $M'_j$. As above $G$ is contained in an earlier
gap $G'$ at $j$. If $G'$ was selected, its union with its
two neighbors covers $G$ and the two neighbors of $G$.
This last assertion uses the common level $j+1$ grid.
But then $C$ meets $G'$ or one of its neighbors, so
$C\subseteq M'_j$, contrary to its old index $j$.
Thus $G'$ was not selected. Its width is at least $l_j$,
and our exclusions prevent a failure of stability or of
containment in a level $j-1$ cell if $|G'|\le v_j$. It must
therefore be long. As in Lemma~\ref{lem:useful} the point of
$M'_j$ in the envelope is within $w_j$ of an end of $G'$.
The whole envelope is within $w_j+2c_j$ of that end.
This costs at most $12c_j/v_j$ per earlier scale and level.

Adding the bounds for all earlier scales and levels, including
the one under consideration, gives at most
\[
  pD\big((1+80S^{56})\xi+24S^{-42}+12S^{-6}\big)
       \le a^2
\]
by $p,D\le S$ and $a=S^{-1}$. These width estimates bound
the aggregate heights since active envelopes are disjoint.
\end{proof}

\section{The losses on the sampled grids}\label{own}

We finish the comparison for the family of real and virtual
ranked requests. The following property is useful because
the grid used at an address may become coarser.

\begin{lemma}[Stability during a lifetime]\label{constant}
For every ranked request surviving the row and period boundary
tests, all cells meeting its envelope just after processing its
rank stay unchanged there throughout its lifetime, even after
the remaining ranks have been processed.
\end{lemma}
\begin{proof}
All periods down to and including the request's rank are fixed
throughout its lifetime in the home row. Therefore the masks,
the draws and the resulting partition up to that point are fixed.
Any later continuation leaves the cells unchanged. At the first
later stop, a cell of level $j$ touching the envelope is contained
in $\mathcal B_{rj}(x)$ at the slot $x$ under consideration, where $r$ is
the scale of that stop. Hence it is in $M_j$ and freezes if it
has not already done so. This holds separately at every slot,
regardless of the time of the first later stop.
\end{proof}

\subsection{How much width can reach a high threshold?}
Here a threshold is high if few indices remain. Fix a slot $x$
and follow its successive scales. For $2\le q\le D+1$ count an
address once, at the first increase from a threshold $u<q$ to
a threshold $v\ge q$, provided it was available just before
the increase and had index at least $q$. Include even an address
that freezes in this very step. For $q=2$ count all addresses
at initialization. Denote the counted set by $Y_q(x)$.

\begin{lemma}[Tail of the threshold distribution]\label{tail}
The tests in Lemma~\ref{lem:gaptests} imply
\[
           |Y_q(x)|\le 2W(q)/W(2)
                =\frac{2\ell(q)(\ell(q)+1)}{D(D+1)} .
\]
\end{lemma}
\begin{proof}
For $q>2$ keep the following sum during the successive steps.
Include the width already counted divided by $W(q)$, and for
each $u<q$ include the currently available width at threshold
$u$ divided by $W(u)$. Initially the sum is $1/W(2)$.
Consider an old part $E_{uv}(x)$ with $u<q$. Its contribution
before the step is $|E_{uv}(x)|/W(u)$. If $v<q$ its contribution
after the step is $F_{uv}(x)/W(v)$. If $v\ge q$ the newly
counted contribution is $F_{uvq}(x)/W(q)$. The increase in
either case is at most $e/(D+1)$ by \eqref{eq:queueFstrong}
and \eqref{eq:queueFvirtual}. Different parts account for
disjoint addresses because thresholds never decrease and a
frozen point never becomes available again. Over at most $p$
steps the increase is at most $p(D+1)e\le 1/W(2)$, using
$e=S^{-4}$ and $S=10^6p^6$. Dropping any uncounted part proves
the bound. For $q=2$ it holds by definition.
\end{proof}

At a given step every available point of threshold at least $q$
has been counted in $Y_q(x)$. The same holds for any point already
frozen at an index at least $q$. Indeed such a point crossed
threshold $q$ before or at the freezing step, and had an index
at least $q$ at that crossing.

\subsection{The band at the request's own draw}
For an envelope take the smallest index of any cell touching it
just after processing its rank. This is the coarsest grid that
has to be respected. At the source $s$ of that rank an address
either was frozen before the new draw, including in the test
immediately preceding the draw, or was available for that draw.
There are only continuations from $s$ down to the rank in question.

\begin{lemma}[Total height in the bands of the new draws]\label{lem:jointband}
The choices in Lemma~\ref{lem:gaptests} can simultaneously ensure
the following. At each slot the active surviving ranked requests
whose coarsest index $j$ is attained on an available point of
their own draw and whose height belongs to $(\beta w_j,c_j)$
have total height at most $32/D+a$.
\end{lemma}
\begin{proof}
\emph{Step 1. Find a test independent of the current draw.}
When a row uses source $s$ for rank $r$, inspect the envelope
just before that draw. Ignore an envelope without available
points. Let $u$ be the minimum threshold among its available
points. Ignore the envelope also if any frozen point in it
has index less than $u$. In that case the coarsest level cannot
be attained on an available point. The remaining envelopes,
with their values $u$, are determined by the boundaries and the
choices already fixed on scales above $s$.

For a fixed uniform number $Z$ the sampled index is nondecreasing
in its threshold. Indeed the rule compares $ZW(u)$ with the
decreasing tail weights $W(j)$, and increasing $u$ decreases
$ZW(u)$. The smallest sampled index in the available part is
therefore the draw for $u$. Count the height if it lies in
the band of that draw, even if a frozen cell ultimately wins.
This can only overestimate the desired charge. Since the bands
are disjoint, the conditional probability of a charge is at most
\[
                 t_u/W(u)=2/(\ell(u)+1).
\]

\emph{Step 2. Make the estimate simultaneous.}
Here survivors are all requests passing the row and period
boundary tests, including any subsequently transferred through
a gap. For a pair $r\le s$ and a slot test the sum over the rows with
that source, including only surviving requests of rank $r$ in
the test of Step~1. Each row contributes at most $R$ by
disjointness. Within one unit of $s$ at most $S^{180(s-r)}$
units of $r$ can matter by Lemma~\ref{possible}. Within such
a unit the periods down to $r$, all relevant masks, and the
lists of rows with this source are constant. The sum of entering
and leaving widths of this rank is at most $1004(1+2/a)$ by
Lemma~\ref{lem:virtualranks}. Split at increases of the integer
part of this cumulative change divided by $\xi$. At the first
slot of each piece require deviation at most $\xi$ from the
conditional expectation. Within a piece both the tested height
and its conditional expectation vary by at most $\xi$.
The number of tests per unit of $s$, summed over $r$, is at most
\[
         p S^{180p}\big(1+1004(1+2/a)/\xi\big)<S^{1000S}.
\]
Thus Section~\ref{sampling} applies together with the reserve tests.
The total allowance for deviations at a slot is at most
$3p^2\xi\le a$.

\emph{Step 3. Sum the conditional upper bounds.}
Fix the slot after all choices have been made. Every envelope
tested in Step~1 is tested for its unique rank and source.
All these envelopes are disjoint at this slot. For each of them
\emph{every} address in the envelope belongs to $Y_u(x)$.
This holds for the available points by minimality of $u$,
and for the frozen points by the second exclusion in Step~1.
This last observation is needed even if only a small fraction
of an envelope attains the minimum threshold.

For $M=D,D/2,D/4,\ldots$ with $M\ge1$ collect the envelopes
with $M/2<\ell(u)\le M$. Set $q=D+2-\lfloor M\rfloor$.
The envelopes in this class lie in $Y_q(x)$ by the preceding
observation, since $q\le u$. Indeed, an address counted at $u$ survived any
strictly earlier crossing of $q$. If the two crossings coincide,
its index was at least $u$ at that step. Their total height is at most
$4M^2/D^2$ by Lemma~\ref{tail}. Each conditional probability in
Step~1 is at most $4/M$. The total of the conditional upper
bounds is consequently at most
\[
              \sum_M \frac{16M}{D^2}\le\frac{32}{D}.
\]
Adding the deviations from Step~2 proves the lemma.
\end{proof}

\subsection{Assigning the remaining requests}

Round a large request's bottom up from its envelope bottom to
grid 1 and round its height up to a multiple of $w_1$.
For a surviving ranked request without a gap transfer take
its coarsest index $j$ as above. Apply the following rules.
\begin{enumerate}
\item For $h_l\ge c_j$ round both bottom and height upwards
on grid $j$ as for a large request. In either case the extra
width is less than $2w_j\le ah_l$ on the grid used. The result
fits in the envelope and covers whole cells wherever it meets
them, by nesting and the choice of coarsest index.
\item For $h_l\le\beta w_j$ assign the request to the cell
containing its entire envelope if one exists. If it does not,
send the request to overflow.
\item For $\beta w_j<h_l<c_j$ send the request to overflow.
\end{enumerate}
All choices are fixed over a lifetime by Lemma~\ref{constant}.
Explicit reservations avoid simultaneous home envelopes of other
requests. They also avoid released portions supporting active transfers by
Lemma~\ref{lem:queuerelease}. Since any explicit reservation
meeting a cell of the partition covers that cell, no such
cell can receive simultaneous load from another request.
The home loads and the densities on the released portions together
use at most the width of each cell, by disjointness and the reserve
invariant.

\begin{lemma}[Comparison for the ranked family]\label{witness}
For $H\ge\OPT$ the comparison family has an assignment with cell
loads at most their widths and overflow load at most $36/D$.
Only the gap transfers can be fractional. On each path they
form at most $pD$ groups with a common distribution within each
group, as in Lemma~\ref{lem:gapqueue}.
\end{lemma}
\begin{proof}
Row and period boundaries cost at most $2a$. In a failed cell
assignment in rule 2 the envelope crosses an end of some
coarsest cell. At a fixed slot each cell end is crossed by
at most one envelope. Charging at most $\beta$ times the width
of a cell at each of its two ends gives at most $2\beta$.

In rule 3, if the coarsest level is attained on an available
point at the source, apply Lemma~\ref{lem:jointband}. Otherwise
take a step at which a coarsest cell touching the envelope
froze. That step is at or before the processing of this rank.
The request has no gap transfer and it is disjoint from all
earlier active envelopes defining the mask. Thus
Lemma~\ref{lem:imposedgap} bounds its contribution together with
all others charged to this step by $a^2$. There are at most $p$
such steps at a slot. Adding the auxiliary interval of
Lemma~\ref{lem:gapqueue} gives total overflow at most
\[
  2a+2\beta+32/D+a+pa^2+2/(D+1)+3pa\le36/D .
\]
Each of at most $p$ nodes contributes at most $D$ groups.
\end{proof}

\section{Why the finite search works}\label{searchproof}
\subsection{Rounding transfers for the comparison}\label{commonround}
\begin{lemma}[Common proportions]\label{group}
Let $N(t)$ be the number of active intervals at slot $t$ in a
family of equal-height requests. Suppose every request uses
the same nonnegative fractions $x_1,\ldots,x_q$ summing to one.
There is an assignment of each request to a single destination
$j$ with $x_j>0$ for its entire lifetime such that the number
$N_j(t)$ assigned there and active at $t$ satisfies
\[
              |N_j(t)-x_j N(t)|\le8
              \qquad\text{for all }j,t .
\]
\end{lemma}
\begin{proof}
\emph{Step 1. Round a split into two parts.}
First split between two choices with prescribed proportion $z$.
Round $z$ down to a dyadic fraction of denominator at least the
number of requests. This changes every count by at most one.
To halve the denominator, assign signs to the intervals with
odd first numerator so that the signed count has absolute
value at most one at each slot. Such signs are obtained by
the alternating matching construction in Section~\ref{round}.
Add the sign to the first numerator and subtract it from the
other. Both were odd and positive. Divide by two and repeat.
At denominator $2^k$ the change in either count at a slot
has absolute value at most $2^{-k}$ by the signing rule.
Starting at denominator $2^b$, the total additional error is
at most $\sum_{k=1}^b2^{-k}=1-2^{-b}<1$.
For either choice the error is at most two.

\emph{Step 2. Keep the error bounded along the tree.}
Build a binary tree of the destinations with positive fractions.
At a node normalize to total weight one. If a single
destination has weight above $2/3$, split it off. If one
has weight in $[1/3,2/3]$, split that one off. Otherwise
accumulate weights until first reaching $1/3$, giving two
groups of weight at most $2/3$. Thus every nonsingleton
child has relative weight at most $2/3$. Starting with all
intervals at the root, use the two-choice construction within
each node. An error $E$ at a node gives error at most
$2+(2/3)E$ at a nonsingleton child and at most $2+E$ at
a leaf. Indeed, if a parent has actual count $N$ and target $N^*$,
a child of relative weight $w$ has target $wN^*$. Its actual
count $N'$ satisfies
\[
 |N'-wN^*|\le |N'-wN|+w|N-N^*|\le2+wE.
\]
The root has error zero. Since $2+(2/3)6=6$, induction gives
error at most six at every internal node. At a leaf $w\le1$
gives $2+6=8$.
\end{proof}

Apply Lemma~\ref{group} to each gap group, with the auxiliary
interval regarded as overflow. For its old threshold $u$ put
$j=u-1$. By \eqref{eq:queuewidth} all these requests have
height at most $\beta w_j$ and any cell in their common
distribution has width at least $w_j$. Round their heights
temporarily up to values $\beta w_j(1+a/16)^{-l}$ for integers
$l\ge0$. This costs a factor at most $1+a/16$. For each value
separately apply Lemma~\ref{group}. The total additive error at a
slot and an eligible destination from one group is at most
\[
       8\sum_{l\ge0}\beta w_j(1+a/16)^{-l}
          \le136\beta w_j/a\le aw_j/(1000pD).
\]
Restore the true comparison heights. There are at most $pD$
groups at the slot. The resulting cell loads are at most
$(1+a/8)$ times their widths and the overflow load is at most
$(1+a/16)36/D+a/1000\le37/D$. Every chosen destination had
positive fraction for the whole lifetime. No new geometric
conflict is possible. Shorten explicit flexible reservations
to the heights required on the finest grid without changing
their bottoms. This preserves all disjointness conditions.

\subsection{Restoring the long requests}\label{subsec:seats}

We can now use the placements of the virtual requests. Recall
that the long requests themselves were removed from the
comparison family. A virtual request $l[V]$ will provide space
in $V$ for later long requests. The request $l$ itself must
already have its place before we enter $V$.

\begin{lemma}[Restoring long requests]\label{lem:seats}
Suppose the comparison family has an integral placement
satisfying the geometric and height conditions of the sweep.
Suppose also that there are at most $k$ distinct heights above
$h_0$, and $h_0<c_{D+2}$ and $h_0\le \beta w_{D+2}$.
Then all long requests can be restored in place of the
virtual requests, with no increase of the load in any cell
and an increase of overflow load of at most
\[
                          (k+1)f+(p-1)a
\]
at every slot. No new geometric conflict arises. Each
request of height above $h_0$ has a single placement.
A tiny request may be divided among cells and overflow
in fixed proportions throughout its lifetime.
\end{lemma}

\begin{proof}
\emph{Step 1. Prepare space for each node.}
For each distinct flexible height $h>h_0$ keep
\[
                           n_h=\lfloor f/h\rfloor
\]
reservations, each for one request of height $h$ at a time.
We call such a reservation a \emph{seat}. A seat either
uses an extra amount $h$ of overflow or uses the placement
of one virtual request of that height. In the latter case
it is available only within the virtual lifetime. Even when
two seats use the same cell, we distinguish them by the
virtual requests supplying their capacity.

Keep a separate reserve of total height $f$ for the tiny
requests. This reserve can be divided. Its sources are extra
overflow and the placements of tiny virtual requests. A
tiny virtual request cannot be explicit since $h_0<c_{D+2}$.
Every cell it uses is eligible for every tiny request since
$h_0\le\beta w_{D+2}$.

At the root supply all seats and the tiny reserve from extra
overflow, using total height at most
$\sum_{h>h_0} n_h h+f\le(k+1)f$, where the sum runs over
the distinct flexible heights. We will maintain the same
numbers of seats and the same total tiny reserve on entry
to every node $U$. All their sources will be available
throughout $U$ after accounting for assignments at ancestors.

\emph{Step 2. Seat the long requests above $h_0$.}
At a node $U$ of depth $i$, assign the requests of $X_i$
of height above $h_0$ to its seats, separately for each
height $h$. At each slot the number active of that height is
at most $n_h$. Indeed, the total envelope width of all long
requests meeting the unit of this slot is at most $f$, and
each envelope has width at least the request height.
Process the requests in order of first slot, breaking ties
arbitrarily. At each start a seat of the required height is
free, since at most $n_h-1$ earlier requests of this height
are still present. Use it throughout the lifetime.

Fix a child $V$ of $U$. For each seat at $U$, give $V$ one
seat of the same height by the following rule.
\begin{enumerate}
\item If no request assigned to the seat at $U$ meets $V$,
pass that seat to $V$.
\item If a request $l$ assigned to it covers $V$, keep the
seat for $l$ and give $V$ the placement of $l[V]$ as a new
seat.
\item Otherwise some request assigned to the seat meets
$V$ but none covers it. Give $V$ a new seat in extra overflow
for the duration of $V$.
\end{enumerate}
In the third case charge the new seat to one of the long
requests assigned to the old seat that meets $V$. Different
seats charge different requests. Thus the new overflow used
for seats is bounded by the total height of requests in
$X_i$ above $h_0$ meeting but not covering $V$.
In the first case the inherited seats are free throughout
$V$. In the second case the replacements come from distinct
virtual requests introduced for $V$ for the first time.
Hence no two seats in the new list use the same source.

\emph{Step 3. Assign the tiny long requests.}
Represent the tiny reserve at $U$ by amounts $z_s$ from
sources $s$, with $\sum_s z_s=f$. A source identifies a
particular virtual request or a particular addition of extra
overflow. For a tiny request $l\in X_i$ use the amount
$h_l z_s/f$ from source $s$ for its entire lifetime.
Write $d(x)$ for the total height of tiny requests of
$X_i$ active at slot $x$. We have $d(x)\le f$ by
Lemma~\ref{marks}, so no source is overused.

For the child $V$, put
\[
 m_V=\max_{x\in V}d(x),\qquad
 q_V=\sum_{\substack{l\in X_i,\ h_l\le h_0\\ V\subseteq I_l}} h_l .
\]
The requests counted in $q_V$ are active throughout $V$.
The remaining requests active at a maximizing slot meet
but do not cover $V$. Consequently $0\le m_V-q_V$ and the
difference is at most the total height of tiny requests of
$X_i$ meeting but not covering $V$.

Pass $(1-m_V/f)z_s$ from each source to $V$. This amount
is free throughout $V$, since the assignments just made
use at most $(m_V/f)z_s$ there. Add the placements of the
tiny virtual requests introduced for $V$, of total height
$q_V$, and a fresh amount $m_V-q_V$ of extra overflow.
The resulting reserve has total height
\[
                     f-m_V+q_V+(m_V-q_V)=f .
\]
All these amounts are available throughout $V$. This
completes the induction for the seats and the tiny reserve.

\emph{Step 4. Check the cost and the geometry.}
The two extra overflow charges for $V$ in Steps~2 and~3
concern disjoint sets of long requests meeting but not
covering $V$. Their total height is at most their total
envelope width, which is at most $a$ by Lemma~\ref{marks}.
Children have disjoint slot ranges. At each slot there are
at most $p-1$ transitions to children, proving the bound
on extra overflow.

Remove all virtual requests and use the assignments just
constructed. A virtual seat serves at most one request at
a time and always one of its own height. For a tiny virtual
request the amount used at a slot by all its replacements
is at most its height, since each step passed on only
capacity free throughout the child. Thus every explicit
placement used by a replacement was already occupied at
that slot, and the total load taken from each cell or from
the original overflow placement is at most the previous
load there. This also proves geometric compatibility.
All assignments of an actual long request use the same
placement or the same proportions for its entire lifetime.
\end{proof}

\subsection{Grouping with restrictions on availability}\label{stableproof}

An ordinary box may last longer than any one of its members.
A place suitable for a member may therefore be unsuitable for
the box. We need an estimate uniform over the possible places
and the times when they are available.

Use the normalized units of Section~\ref{boxalgo}. A destination
is specified by an arbitrary set of allowed slots. One
destination, called overflow, is allowed everywhere.
A fractional assignment divides a request's height among the
destinations, using fixed nonnegative amounts summing to
its height. Each destination used must be allowed throughout
the lifetime. The load at a destination is the sum of the
assigned amounts of all active requests.

\begin{lemma}[Grouping independently of the destinations]\label{compress}
Suppose the peak is at most one, the heights are at most
$h_0=\tau^{40}$ and $0<\tau\le1/1000$. The construction in
Section~\ref{boxalgo} uses neither the allowed sets nor the
assignment. The nominal peak of its boxes is at most $1+6\tau$.
For any $M\ge1$ destinations as above and any fractional
assignment of the requests, the boxes have a fractional
assignment with the same restrictions in which at every slot
the load at each destination increases by at most $10M\tau$.
\end{lemma}

\begin{proof}
\emph{Step 1. Count the marks and the residual requests.}
Every old request meeting $U$ contains its first or last
slot. Indeed, it meets a mark in a strict ancestor and this
mark lies outside $U$. An old request changing within $U$
has exactly one internal change. The sum of the changes is
at most two by the peak bounds at the two ends of $U$.
There are therefore at most $1+2/\tau\le 3/\tau$ marks.
Each cohort contributes at most $2(\tau^3+h_0)$ residual
height. The total residual height of a call is at most
\[
        R_0=(3/\tau)\,2(\tau^3+h_0)\le 7\tau^2.
\]
At a child of $U$ the total height of requests already old
at $U$ that meet but do not cover the child is at most $\tau$.
Each contributes a change between consecutive unmarked slots
of that child. The integer part in Step~1 of the construction
does not increase there. Adding the new residual requests
shows that on entry to any call the old requests meeting
but not covering its range have total height at most
$\tau+R_0$. This also holds at the root.

\emph{Step 2. Compare the auxiliary boxes with persistent requests.}
On entry to $U$ let $C$ be the height of old requests covering
$U$, and let $k$ count the inherited auxiliary boxes together
with those opened in this call. If the call opens a box, then
just before the last opening every previous box has available
capacity below $h_0$. The sum of the maxima subtracted in
Step~3 of the construction is at most $C+\tau+R_0$.
This holds even if the maximizing slots differ, since each
old request is counted in just one box. At most $R_0$ further
height was assigned by the current call. Consequently
\[
          kB\le C+\tau+2R_0+kh_0+B\le C+3\tau .
\]
For the last inequality first move $kh_0$ to the left.
Since $C\le1$, $h_0/B=\tau^{22}$ and $R_0\le7\tau^2$,
we obtain $kB\le2$. Thus $kh_0\le2\tau^{22}$, which gives
the stated bound by substitution.

Assign each newly opened box as follows. Use unused portions
of old requests covering $U$, taking their destination amounts
in the same proportions as for those requests. Put any
uncovered part of the box in overflow. Keep this assignment
for the whole box lifetime. A portion of an old request used
at an ancestor still covers $U$ and cannot be used again.
Different children may reuse portions that were unused
by their parent.

To see the cost, suppose the previously uncovered amount in
inherited boxes is $x$. If all the new boxes can be supplied
from unused portions, the uncovered amount stays $x$.
Otherwise all $C$ units have been used and the uncovered
amount becomes $kB-C\le3\tau$. Starting with zero proves that
this amount is always at most $3\tau$. At every slot the used
portions come from distinct portions of simultaneous residual
requests, with the original allowed destinations.
Thus the auxiliary boxes add at most $3\tau$ to the residual
load at overflow and nothing at other destinations. They
also increase total load over that of the residual requests
by at most $3\tau$.

\emph{Step 3. Count the ordinary boxes extending past an endpoint.}
At any slot $t$ at which a cohort has an active hull, its
original load is at least $\tau^3$. Before the common mark
all requests first taken by increasing start have already
started, and all contain the mark. After the mark all those
taken by decreasing end are still present. Both lists reached
the required amount, since some requests remained. The same
lower bound holds at the mark. Cohorts are disjoint families,
so at most $\tau^{-3}$ such cohorts contribute at $t$.

A cohort has at most $1+\tau^{-6}\le 2\tau^{-6}$ start
lists and as many end lists. For a group of total height $z$,
the sum of its nominal box heights is at most $z+B$.
At any slot the aggregate of these additive terms over
active hulls is at most
\[
                \tau^{-3}(2\tau^{-6})^2B=4\tau^3 .
\]
Within one cohort, before the common mark only a start list
containing both started and unstarted requests can contribute
inactive members of active hulls. There is at most one such
list. After the common mark the same reasoning applies to
the end lists. Thus at any slot the total height of
inactive members of active hulls is at most
\[
                      \tau^{-3}(\tau^6+h_0)\le2\tau^3 .
\]
The nominal ordinary load exceeds the load of the ordinary
members by at most $6\tau^3$. Together with Step~2 this proves
the nominal peak bound.

\emph{Step 4. Respect availability for the entire hull.}
For a group of total height $z$ sum the destination amounts of
its members. If the nominal boxes have total height less than
$z$, trim the amounts to this total. This trims only the comparison loads.
Every member stays in its box, since the actual height of an ordinary
box is at most $B+h_0\le(1+\tau)B$ and reconstruction provides this
dilation. If the nominal boxes have more capacity than $z$, put
the difference in overflow. Move to overflow the amount of
every destination unavailable anywhere in the group hull.
The resulting vector can be divided among the boxes in
proportion to their heights, since they have the same hull.

Fix a slot $t$ and one destination. Look at the last forbidden
slot at or before $t$ and the first forbidden slot at or
after $t$, ignoring a missing slot. Any active hull incurring
a move for this destination must contain one of those two
slots. Every member contributing to the moved amount is
inactive at that forbidden slot by its original assignment.
By Step~3 the move therefore costs at most $4\tau^3$ for the
destination. Figure~\ref{fig:hull} illustrates the choice of test slots.
The same two test slots work for every group and
every call of the recursion. This is the reason no factor for
the number of time slots enters the estimate.

Even without these moves, inactive members and last boxes
can increase load by at most $6\tau^3$ per destination.
Combining the moves, the last boxes and Step~2 gives the
bound $3\tau+6\tau^3+4M\tau^3\le10M\tau$, as claimed.
\end{proof}

\begin{figure}[tb]
\centering
\begingroup\setlength{\unitlength}{1pt}
\small
\begin{picture}(420,126)
\put(0,104){\makebox(94,13)[l]{destination $z$}}
\multiput(104,103)(27,0){11}{\framebox(27,15){}}
\put(158,103){\color{umber!25}\rule{27pt}{15pt}}
\put(347,103){\color{umber!25}\rule{27pt}{15pt}}
\put(158,103){\framebox(27,15){$\times$}}
\put(347,103){\framebox(27,15){$\times$}}
\put(266,103){\color{teal!25}\rule{27pt}{15pt}}
\put(266,103){\framebox(27,15){$t$}}
\multiput(171.5,23)(0,5){16}{\color{umber}\line(0,1){2}}
\multiput(360.5,23)(0,5){16}{\color{umber}\line(0,1){2}}
\multiput(279.5,23)(0,5){16}{\color{teal}\line(0,1){2}}
\put(0,76){\makebox(94,14)[l]{group hull}}
\put(131,76){\color{blueink!12}\rule{189pt}{14pt}}
\put(131,76){\framebox(189,14){}}
\put(0,53){\makebox(94,14)[l]{member $A$}}
\put(131,53){\color{blueink!15}\rule{108pt}{14pt}}
\put(131,53){\framebox(108,14){uses another place}}
\put(0,30){\makebox(94,14)[l]{member $B$}}
\put(212,30){\color{teal!18}\rule{108pt}{14pt}}
\put(212,30){\framebox(108,14){uses $z$}}
\put(104,19){\vector(1,0){302}}
\put(147,3){\makebox(49,12){last before}}
\put(337,3){\makebox(47,12){first after}}
\put(389,3){\makebox(25,12){time}}
\end{picture}
\endgroup
\caption{An ordinary group shown with two members. Crosses mark
slots when destination $z$ is unavailable. At the slot $t$ the group
hull includes the last forbidden slot before $t$. The amount that
$B$ assigned to $z$ has to move. We can charge it at that earlier
slot because $B$ is inactive there, while its group hull is active.
For a hull extending across the next forbidden slot we can use
the same argument on the right.}
\label{fig:hull}
\end{figure}

\section{Completing the sweep proof}\label{round}

\paragraph{Rounding the boxes.}
Apply Lemma~\ref{compress} to the original tiny requests with
their assignments after Lemma~\ref{lem:seats}. These assignments
may be fractional. Their support still satisfies all geometric
restrictions and each fraction is constant throughout the lifetime.
Take one destination for each grid cell on each level, and
one for overflow. There are $M_*$ destinations.
Declare a cell available at exactly the slots at which it had
a positive assignment in that comparison. Thus any new assignment
allowed by these sets respects every geometric constraint, even
if the assignments elsewhere have changed. The load increase
per destination is at most
\[
           10M_*\tau\le aw_{D+2}/100.
\]
Every box fits the cell size condition, since
$B\le\beta w_{D+2}$ by $B=\tau^{18}$, $w_{D+2}\le 1$ and
$\beta=a^{15}$.

To choose one destination per box, first round its fractions
at ordinary destinations down to multiples of $2^{-z}$, where
$z$ is the least integer with $2^z\ge nM_*$. Put the residual
in overflow. At most $n$ boxes were made, so the added load
is at most $B$. We now halve the denominator repeatedly.

\paragraph{Halving the denominator.}
For each box, pair its odd numerators
arbitrarily. While $z\ge1$ this is possible because their sum
together with all even numerators equals $2^z$. For each unordered
pair of destinations give the corresponding intervals signs $+1$
and $-1$ with signed sum of absolute value at most one on every
slot. Fix an order on destinations and add the sign to the first
numerator and subtract it from the second. Both old numerators
were positive and odd, so both new ones are nonnegative and even.
No disallowed assignment is introduced. Halve the numerators
and denominator and repeat.

Here is a direct proof of the signing rule. For one pair, list all
arrival and departure events of its intervals in time order, putting
departures first at a tie. Pair successive events in positions
$1,2$ and $3,4$ and so on. In addition pair the two events of
each interval. The two perfect matchings form even cycles, allowing
parallel edges. Give the events alternating signs on each cycle.
Use the arrival sign as the interval sign. Each prefix of the list
has sum zero or $\pm1$ because all consecutive pairs cancel.
The prefix sum at a slot is precisely the signed sum of active
intervals because the two events of a completed interval cancel.

\paragraph{Error.}
At a destination each partner contributes a change in count at
most $2^{-k}$ in a step with denominator $2^k$, by the signing
rule. The load error including the initial rounding is at most
\[
       B\left(1+M_*\sum_{k=1}^z 2^{-k}\right)
                 \le(1+M_*)B\le aw_{D+2}/100 .
\]
This completes the comparison. Together with the bounds of
Section~\ref{commonround}, the cell load at width $W$ is at
most $(1+a/8)W+aw_{D+2}/50\le(1+a)W$. Overflow load, including the cost of restoring the long requests,
is at most
\[
  37/D+(k+1)f+(p-1)a+aw_{D+2}/50
                  \le 40/D\le b .
\]
This uses \eqref{classes}, Lemma~\ref{lem:seats} and
$b=1/(8d)=128/D$. The allowed sets preserve all geometric
conditions. We have proved the existence of an accepting sweep
whenever $H\ge\OPT$.

\paragraph{Reconstruction and height.}
At an accepted trial an object in a cell of width $W$ has height
at most $\beta W\le\rho W$. Each object in overflow has height
below $c_1\le\rho b$, by $m=S^{400}$. Apply the appendix with
accuracy $a$ separately to the nominal objects of each cell and
to overflow. Dilate each local packing by $1+\tau$ so that every
box can be expanded. Since $(1+\tau)(1+a)\le1+2a$, dilation of the
main strip by $(1+a)(1+2a)$ provides sufficient room in every cell.
Keep each explicit rectangle at its dilated bottom. Two different
cells intersecting in address have no simultaneous occupants,
and each member of a box uses only a subset of its lifetime.
Overflow needs height at most $(1+2a)b$. Multiply by $T_0$ to restore the units of
height, trimming requests back to the original heights. Since
the first accepted trial has $H\le(1+\theta)\OPT$, the ratio is
at most
\[
  (1+4a)(1+\theta)^2(1+2a)(1+a+b)
                 \le 1+150/D\le 1+\varepsilon .
\]
For the middle inequality use $a\le D^{-2}$, $\theta=1/D$,
$b=128/D$ and $D\ge1024$. For integral heights replace every
bottom by its floor. If $y_i+h_i\le y_j$, taking floors preserves
the inequality since $\lfloor y_i+h_i\rfloor=\lfloor y_i\rfloor+h_i$.

\section{Running time}\label{time}

The algorithm does not construct the time tree, the comparison
packing or the random choices. The number of trials is at most
$2+2D\log n$. All parameters of a trial can be represented with
polynomially many bits in $d$ and $\LL$. For example, the
powers for the rounded heights have polynomial exponents by
\eqref{classes}, and the denominators of the grid widths have
$O(D\log S)=O(d\log(2d))$ bits. Sums of input rationals can use
a product of their denominators. Grid positions are represented
by integer indices. In particular
\[
       \log M_*+\log(1/h_0)=O(d\log(2d)).
\]

There are at most $n$ nonempty calls for the boxes, since each
removes at least one request. Their lists and loads can be
computed by polynomially many operations on the input lists
per call. By Lemma~\ref{compress} and its pointwise proof,
the nominal peak including the ungrouped requests is at most
$1+6\tau$. Each active object has height at least $h_0$, so at
most $2/h_0$ objects are simultaneously active. There are at most
$3M_*$ choices per object, counting explicit bottoms, cells and
overflow. The set of active identities is known at each event.
Hence the number of states per event is bounded by
\[
      (3M_*)^{2/h_0}=2^{2^{O(d\log(2d))}}.
\]
Even a quadratic scan of the states to merge them is within
the claimed time. At each event we use only a polynomial number
of tests per state and choice, with polynomial bit complexity.
Reconstruction, including the calls of the appendix at accuracies
$a$ and $\tau$, takes polynomial time in $1/\tau,d,\LL$.
This proves Theorem~\ref{main}.

\subsection{Running times of the two earlier searches}\label{oldsearch}

For comparison with Table~\ref{tab:history}, we give the parameter
calculation behind the earlier bounds. We use $\delta$ for the
internal accuracy in this subsection. The two-round search gave
$16/9+\delta$ with its untuned parameters. The nested search gave
$7/4+\delta$. Both used the following upper bound on bit operations,
where $S_0=\lceil1024/\delta\rceil$:
\[
  2^{S_0^{O(S_0)}}\LL^{O(1)}
  =2^{2^{O(\delta^{-1}\log(2/\delta))}}\LL^{O(1)}.
\]

\paragraph{Counting grid positions.}
In units of the trial strip, the first grid had polynomially
many positions in $S_0$. The two-round construction used three
families of $S_0$ levels each. The nested construction used two.
Every ordinary subdivision had a factor polynomial in $S_0$.
There was one exceptional subdivision before the final family.
To see its cost, let $w$ be the cell width immediately before
that subdivision, $M$ the number of destinations so far including
overflow and $\beta_0$ the relative threshold for sharing a cell.
Here $1/\beta_0$ was polynomial in $S_0$. The earlier rules used
\[
 u=\min\{\beta_0 w,w/(10^4 S_0^2M)\},\qquad
 B_1=\lceil 2S_0w/u\rceil .
\]
Since $M\le S_0^{O(S_0)}$, also
$B_1\le 1+2S_0\max\{1/\beta_0,10^4S_0^2M\}
\le S_0^{O(S_0)}$. This factor occurs only once.
Consequently the total number of destinations and the reciprocal
of the final threshold, obtained by the same minimum on the last
grid, are both at most $P=S_0^{O(S_0)}$.

\paragraph{Why the input exponent stays fixed.}
Put $N=n+2$ and let $k=O(1+\log\log N)$ count the entries
per direction in a compressed list of load profiles.
In the earlier state count, each of $P^{O(1)}$ destinations
needed at most $O(k)$ profiles per direction. A monotone profile
changed at most $P^{O(1)}k^2$ times, the bound on its number of
values. A change was indexed in a known list of
$P^{O(1)}(1+\log N)^2$ possible positions. Its position and
value therefore took $O(\log(2P)+k)$ bits. Including the
explicit placements gave a description of at most
$P^{O(1)}k^4$ bits per state or transition. The local rational
linear programs had size polynomial in $P$ and $\LL$.
For an absolute constant $C$, $k^4\le C\sqrt{\log N}$.
Writing $A=P^{O(1)}$ for the coefficient in the enumeration
exponent, we obtain
\[
 Ak^4\le CA\sqrt{\log N}
 \le \tfrac12 C^2A^2+\tfrac12\log N .
\]
Exponentiating leaves only a polynomial factor in the input
length, since $N=O(\LL)$ for nonempty instances. This gives
the stated bound. The present sweep avoids these profiles.

\paragraph{Comparing at a common target.}
The fixed $1.7771$ guarantee used a separate choice of parameters.
Its three saving estimates were $p_0\eta$, $s(1-\lambda)$ and
$s(1-v)+q(v-z)$, with
\[
 (\eta,p_0,\lambda)=(0.38585,0.57771,0.47214),\quad
 s=1-p_0,\quad q=1-2s,\quad v=4\eta-2\lambda,\quad z=2(v-\lambda).
\]
Their minimum is $0.2229094035$. Rounding the saving down to
$0.222909$ and taking $\delta=10^{-6}$ gives
$2-0.222909+\delta=1.777092$. This fixes $S_0=1\,024\,000\,000$,
so the resulting time is polynomial in $\LL$ with a very large
parameter bound. Substitution in $16/9+\delta$ alone could
never give $1.7771$, since $16/9>1.7771$.

The nested algorithm already reaches
$7/4+1/40=1.775$ with $S_0=40\,960$. This compares the required
grid parameters. The hidden constants preclude a comparison of
actual execution times. For the current scheme, even the fixed
choice $\varepsilon=3/4$ gives ratio $7/4$ with $d=2$ and the
nearly linear input dependence of Theorem~\ref{near}. An open question for the earlier searches is whether one can
replace the explicit list of grid positions by a description of
length polynomial in $1/\delta$, while retaining the same ratios.

\section{The integer reduction}\label{intproof}

\begin{proof}[Proof of Theorem~\ref{integer}]
\emph{Step 1. Construct one family of boxes.}
Normalize the original peak to one. Compute the parameters of
the scheme at accuracy $\varepsilon/8$. The dimensionless constants
$h_0,B,\tau$ are independent of the trial. Group the original
requests of height at most $h_0$ exactly as in Section~\ref{boxalgo},
using this peak normalization. Use their boxes of nominal height
$B$ and keep all other requests at their original normalized heights.
There are at most $n$ objects of heights in $[h_0,1]$.
As above their nominal peak is at most $1+6\tau$.

\emph{Step 2. Bound the nominal optimum.}
Let $\OPT_0$ denote the optimum for these objects. Consider the
successful comparison at the first trial with $H\ge\OPT$, solely
for the analysis. There $T_0\ge1$. Every request grouped in
Step~1 has normalized trial height at most $h_0/T_0\le h_0$
and is assigned only to cells or overflow after the restoration
of long requests. Some additional requests may also be tiny
in the trial. If such a request still has a fractional assignment,
we first round these additional requests as explained below.
We leave the requests grouped in Step~1 fractional until the
application of Lemma~\ref{compress}.

\emph{Step 3. Round the additional requests.}
Group the additional requests by temporary height
$h_0(1+a/16)^{-l}$, $l\ge0$, rounding up. At each such height
use the denominator halving from Section~\ref{round} for the
individual requests. The additive error at a destination is
at most
\[
       (1+M_*)\sum_{l\ge0} h_0(1+a/16)^{-l}
          \le 17(1+M_*)h_0/a\le aw_{D+2}/100 .
\]
The temporary increase by the factor $1+a/16$ costs at most
that factor on the previous cell or overflow loads. Restore
the heights. The remaining fractional requests are just those
to be grouped. Apply Lemma~\ref{compress} to these in peak
units and divide its load estimate by $T_0$. The box height
in trial units is $B/T_0$ so the estimates of Section~\ref{round}
continue to apply. In a cell of width $W$ the total bound is
\[
       (1+a/16)(1+a/8)W+3aW/100\le(1+a)W .
\]
Overflow stays below $b$, since $(1+a/16)40/D+3a/100\le128/D$.
Reconstruct as before, leaving the boxes at nominal height and
trimming the individual heights. Thus
$\OPT_0\le(1+\varepsilon/8)\OPT$.

\emph{Step 4. Round the nominal heights.}
Put $z=\varepsilon/16$ and $\lambda=zh_0$.
Round each nominal height $x$ up to the first number
$x'=h_0(1+z)^j$ with integer $j\ge0$ at least $x$.
Use integer height $v=\lceil x'/\lambda\rceil$. Then
\[
             x\le\lambda v\le(1+z)x+zh_0\le(1+2z)x.
\]
The integer peak satisfies $\lambda K\le(1+2z)(1+6\tau)\le2$.
Since $\log(1/h_0)=O(d\log(2d))$ also at accuracy $\varepsilon/8$,
we obtain the claimed bound on $K$. There are at most
$2+\log(1/h_0)/\log(1+z)=O(d^2\log(2d))$ height classes.

\emph{Step 5. Recover the solution and check the running time.}
If $\OPT_{\rm int}$ is the integer optimum, dilation gives
$\lambda\OPT_{\rm int}\le(1+2z)\OPT_0$. Given a packing within
factor $\alpha$ of that optimum, multiply its addresses by
$\lambda(1+\tau)$, insert the internal packings and restore
the individual heights. Undo the normalization. The ratio is at most
\[
     \alpha(1+\tau)(1+2z)(1+\varepsilon/8)
                     \le\alpha(1+\varepsilon)
\]
since $\tau\le z$. The reduction computes the parameters,
the box memberships and the integer heights. It lists no cells.
These operations take polynomial time in $d,\LL$ by the bounds
above. For an auxiliary box in recovery, stack all members
if their total height is at most $B$. Otherwise $nh_0>B$,
so $\tau^{-22}=B/h_0<n$. Hence the dependence on $1/\tau$ of the
appendix is polynomial in $n$ whenever we need it in recovery.
\end{proof}

\subsection{Nearly linear dependence on the input length}\label{neartime}

We now implement the reduction and its inverse efficiently.
The degree of the polynomial in $1/\tau$ used below can be
large. It enters only the singly exponential part of the cost.

\begin{proof}[Proof of Theorem~\ref{near}]
Use a binary random access machine and charge for the bits
in the arguments and results of each elementary operation,
including address calculations. We write $\widetilde O$ to
suppress fixed powers of $\log(2+\LL)$. We may take the
accuracy used in the proof to be a negative power of two
within a factor two below the given one. In particular we
can determine it by comparing the bit lengths and leading
values of two integers. Continue to write $\varepsilon$
for this accuracy. The replacement affects only constants
in the parameter bounds.

\emph{Step 1. Reduce precision before summing heights.}
Sort rational endpoints as follows. In order of increasing
encoding length insert them into a balanced binary search
tree. An endpoint of bit length $l$ is compared only with
endpoints of length at most $l$. A comparison by cross
multiplication takes $\widetilde O(l)$ bit operations by fast
integer multiplication~\cite{harvey}. There are $O(\log(2n))$
comparisons per insertion, and sorting records by length
needs only lengths and pointers. Thus all endpoint ranks
cost $\widetilde O(\LL)$ bit operations.

Let $h_{\max}$ be the largest height. From the numerator and
denominator bit lengths and a comparison with a power of two
for each height, find an integer $v$ with
$2^v\le h_{\max}<2^{v+1}$. Put
\[
          u=\lceil\log(8n/\varepsilon)\rceil,\qquad
          \Delta=2^{v-u}.
\]
Replace height $h_i$ by $\lceil h_i/\Delta\rceil$ in units
of $\Delta$. The new positive integers are at most $2^{u+1}$.
This operation needs no repeated expansion of the common
unit. Use binary search for each integer with $O(u+1)$
comparisons. For a height written as a quotient compare its
numerator with a small integer times its denominator shifted
by a signed power of two. Compare shifted bit lengths first.
Only at equal lengths does one need to inspect the digits,
then in length bounded by the height encoding length plus
$O(u+1)$. The total cost is $\widetilde O(\LL)$ times a
polynomial in $d$.

The increase of the optimum in the old units is at most
$n\Delta\le\varepsilon\OPT/8$. To see this, order the requests
by bottom in an optimum, breaking ties arbitrarily. Raise
the bottom of the $j$th request by $(j-1)\Delta$. Two
simultaneous requests whose order is fixed by their bottoms
gain at least $\Delta$ in separation, enough for the height
increase. Conversely a packing of the increased heights
allows the original ones.

\emph{Step 2. Implement the grouping.}
Apply Theorem~\ref{integer} at accuracy $\varepsilon/4$
to the new instance. Its peak has $O(\log(2nd))$ bits,
since each height has that many bits. The normalized input
heights have a common denominator equal to this peak.
The construction uses sums of these heights, together with
the fixed parameters of the reduction. They all have bit
length polynomial in $\log(2n)$ and $d$.

In Step~1 of Section~\ref{boxalgo}, choose the extra mark
to be the median first slot of the remaining requests.
Each recursive child has at most half the requests, since
its first slots all lie on one side of the median.
There are $O(\log(2n))$ depths. The proof of
Lemma~\ref{compress} permits this choice.

At one depth process all current ranges in time order.
Sort the endpoints of residual requests from earlier depths
and sweep them once. In each range this gives the changes
needed for the marks. It also gives the maximum old load
in every inherited auxiliary box. In detail, initialize
the maxima with the loads on entry to the range, and update
a maximum only when the corresponding load changes, processing
ties together. At any range the inherited list has at most
$2/B$ boxes by Step~2 of Lemma~\ref{compress}, applied at
the last opening. Copying these lists for the ranges and
scanning the available capacities for a new residual request
therefore cost $O(n(1+1/B))$ operations at one depth.
The remaining requests and marks are sorted lists of length
$O(n)$ in total at this depth. Each mark occurs in a slot,
and different ranges at the same depth are disjoint.
The cohort and ordinary box operations need only a fixed
number of sorts and scans. This proves an overall bound
$\widetilde O(\LL)\operatorname{poly}(d,1/\tau)$ for this step.

\emph{Step 3. Solve the reduced instance exactly.}
Its integer peak is $K$. There are at most $K$ active
objects. Coloring their lifetimes at arrivals gives $K$
rows of height $K$, so the optimum is at most $K^2$.
Integral bottoms suffice by the floor argument of
Theorem~\ref{main}. Try integer heights from $K$ to $K^2$,
using the sweep of Section~\ref{alg} with individual integer
bottoms as the only choices. Each event then uses at most
$(1+K^2)^K$ states, with at most $K^2+1$ choices per state.
Testing overlaps and recording predecessors give a bound
$2^{O(K\log(2K))}\widetilde O(\LL)$. This includes the cost
of addressing the tables, since an index requires only
$O(K\log(2K)+\log(2n))$ bits.

\emph{Step 4. Recover the internal packings.}
For clarity we give details on the implementation of the
appendix. Stack ordinary boxes directly. In each auxiliary
box use its own sorted list of endpoints. No scan of the
other boxes' slots is needed. Apply the construction in the proof of Theorem~\ref{thm:box},
which uses separate height classes in its last band,
at accuracy $\tau$, using dummy requests as in Section~\ref{alg}. Their number
per box is polynomial in $1/\tau$. The original members have
integer heights before normalization, with ratio of largest
to smallest at most $2^{u+1}$. The dummy heights and normalized
heights use only polynomially many bits in $d$ and
$\log(2n)$. Thus the number of dyadic bands in the appendix
is polynomial in $d$ and $\log(2n)$. In each pass there are
at most as many nonempty boxes as incoming objects.

In Lemma~\ref{lem:unit} take the extra mark to be the median
first slot as above. For a call with parameters $b,s$, chosen
as in the appendix, the bound $R_0$ in that lemma is
polynomial in $b,s$. A call opens at most $R_0+b$ rows.
Hence the list of inherited rows has length at most
$O((R_0+b)\log(2N))$, where $N$ is the number of incoming
objects in that invocation of the lemma. As in Step~2
sweep the old row events once per depth. This gives both the
marks and the rows available throughout each range.
Use two sorted lists for the alternating strips of
Lemma~\ref{lem:unit}, removing selected members from both
lists. The work on each cohort consists of sorting and
scanning its requests. Coloring and the final recovery
of offsets use sorted events and the lists of members.
Consequently the total number of operations for all boxes
is bounded by $\widetilde O(\LL)\operatorname{poly}(d,1/\tau)$.
Here $b,s$ and the number of height types in each band are
polynomial in $1/\tau,d,\log(2n)$. The integer powers,
rational offsets and their sums along an expansion path
have polynomial bit length in $d,\log(2n)$. Indeed each
pass contributes one offset in units determined by the
band and type, and at most one pass per band lies on the path.
Before restoring the original heights, take floors of the
bottoms in units of $\Delta$. The increased heights are integral
in these units, so this preserves disjointness by the argument
of Theorem~\ref{main}. Output these integers, recording
$v-u$ just once.

Restoring the original heights preserves feasibility. The
ratio is at most $(1+\varepsilon/8)(1+\varepsilon/4)
\le1+\varepsilon$. Since
$\log(1/\tau)$ and $\log(2K)$ are $O(d\log(2d))$,
the cost of Step~3 dominates the parameter dependence.
This proves the theorem.
\end{proof}

\section{Reducing to polynomially many queues}\label{qproof}

The aim in this section is to keep both endpoint orders without
a separate label for each lifetime. We may enlarge a lifetime
provided another request, which we call its supplier, already
occupies an address interval for the whole enlarged lifetime.
Each supplier may be used only once. This comparison permits
arbitrary placements of the other requests.

\subsection{An ordered cover of a family of intervals}

\begin{lemma}[A common slot]\label{cover}
Let $N\ge1$ equal-height requests contain a common slot, let
$0<\delta<1$ and let $m=\lceil\log_2(2N)\rceil$.
We can omit at most $\delta N$ requests and choose enlarged
lifetimes $J_i$ for the others and distinct original suppliers
$\sigma(i)$ such that
\[
           I_i\subseteq J_i\subseteq I_{\sigma(i)} .
\]
The enlarged requests can be partitioned into at most
$6(m+1)^3/\delta$ queues. All endpoints come from the input.
The construction is deterministic and polynomial in $N$ and the
encoding length of the data and of $\delta$.
\end{lemma}

\begin{proof}
\emph{Step 1. Represent the possible matches.}
Order the starts by increasing time and independently order the
ends by increasing time, breaking ties arbitrarily. A request
is a point $(x_i,y_i)$ of two ranks in $[1,N]^2$. The roles of
the coordinates differ. An earlier start gives a smaller $x$,
whereas a later end gives a larger $y$. For two points $i,j$
with $x_i\le x_j$ and $y_i\ge y_j$ any rank point in
\[
                  [x_i,x_j]\times[y_j,y_i]
\]
specifies a lifetime containing $I_j$ and contained in $I_i$.
For a nonintegral coordinate use its floor and look up the
original endpoint of that rank. The floor remains between the
integer bounds. In particular any set of chosen points ordered
nondecreasingly in both coordinates gives one queue.

\emph{Step 2. Split rectangles of ranks.}
Use the square of integer ranks from $1$ to $2^m$ on each axis,
padding with empty ranks. The current rectangles have two
dyadic integer ranges as sides. A dyadic range is obtained from
the initial one by repeatedly taking a lower or upper half.
The rectangles partition the square. A shape specifies the two
side lengths, so there are at most $(m+1)^2$ shapes. For a fixed
shape call two rectangles in the same row if they have the
same range of end ranks, and in the same column if they have
the same range of start ranks.

Within a shape, order rectangles by the two lower endpoints of
their ranges in the coordinatewise partial order. A chain may
stay in a row or column. Its weight is its total number of input
points. Put $\lambda=\delta N/(m+1)^2$. While there is a shape
having a chain of weight greater than $\lambda$, choose such
a chain, ignoring empty and retired rectangles. We record at most
two ordered sets of points and refine the partition.

If both side lengths are at least two, use the rule in Figure~\ref{fig:rankcuts}.
\begin{itemize}
\item In the first rectangle of each row of this chain record
the full vertical segment at the middle of its start range.
Split that range into two equal halves.
\item In each other rectangle record the full horizontal segment
at the middle of its end range and split that range into two
equal halves.
\end{itemize}
\begin{figure}[htbp]
\centering
\begingroup\setlength{\unitlength}{1pt}\small
\begin{picture}(408,118)
\put(76,11){\vector(1,0){208}}\put(76,11){\vector(0,1){100}}
\put(287,7){start rank}\put(22,96){end rank}
\multiput(84,17)(46,0){4}{\framebox(46,44){}}
\multiput(84,61)(46,0){4}{\framebox(46,44){}}
\multiput(84,17)(46,0){2}{\color{blueink!10}\rule{46pt}{44pt}}
\multiput(130,61)(46,0){3}{\color{blueink!10}\rule{46pt}{44pt}}
\put(107,17){\color{teal}\linethickness{1.6pt}\line(0,1){44}}
\put(153,61){\color{teal}\linethickness{1.6pt}\line(0,1){44}}
\put(130,39){\color{umber}\linethickness{1.6pt}\line(1,0){46}}
\multiput(176,83)(46,0){2}{\color{umber}\linethickness{1.6pt}\line(1,0){46}}
\put(290,77){\color{teal}first in row}
\put(290,54){\color{umber}later in row}
\end{picture}
\endgroup
\caption{The five shaded rectangles form a chain. Read the lower
row first. The first rectangle in each row splits vertically.
The other cuts are horizontal and occur in distinct columns.
The two vertical cuts form one ordered set and the three horizontal
cuts form another.}\label{fig:rankcuts}
\end{figure}

A segment runs between the extreme integer ranks of the other
range. The middle of an even-length integer range is a half
integer. If just one side length exceeds one, split that side
in every selected rectangle and record the corresponding cut.
If both lengths are one, record the selected points as one
ordered set and retire their rectangles.

\emph{Step 3. Check that the recorded sets are ordered.}
For vertical segments there is one per selected row, and their
middle start coordinates are nondecreasing. End ranges in
successive rows are disjoint and ordered. Similarly, among the
horizontal segments no column occurs twice. Indeed the first
rectangle of any later row has column at least the last column
of the preceding row. The next rectangle in the later row
has strictly larger column. The horizontal segments therefore
also form one ordered set. If one side length is one, the
other cut always works. For instance, for start ranges of
length one, there is at most one nonempty rectangle per column
since start ranks are distinct, and we use horizontal cuts
only. The case of end ranges of length one is symmetric.

\emph{Step 4. Bound the number of records.}
An input point is selected at most $2m$ times for a split and
once for retirement. Thus the sum of all selected weights is
at most $(2m+1)N$. Since every weight is greater than $\lambda$,
the number of iterations is at most $(2m+1)(m+1)^2/\delta$.
Each iteration gives at most two queues, within the claimed
bound.

\emph{Step 5. Find the matching.}
Make a left copy of the $N$ points as suppliers and a right copy
as demands. Add an edge from $i$ to $j$ if $x_i\le x_j$,
$y_i\ge y_j$ and their rectangle in Step~1 meets any recorded
set. Include possible edges between the two copies of the
same point. Choose and store one witnessing intersection per
edge. A recorded segment needs only its two endpoints in the
computation, as one can intersect it directly with a rectangle.

For a set $A$ of left vertices let $\Gamma(A)$ be its right
neighbors and put $U=A\setminus\Gamma(A)$, identifying the two
copies by their original names. No directed edge in the construction
goes between two members of $U$, even from a member to itself.
No point of $U$ is retired. Consider the final rectangles of
a fixed shape containing points of $U$. They form a chain.
Otherwise two such rectangles would be strictly reversed in
their two coordinates. Choose a point of $U$ in each, with
$x_i<x_j$ and $y_i>y_j$. At the first split separating them,
the cut segment meets $[x_i,x_j]\times[y_j,y_i]$. This is an edge
from $i$ to $j$, a contradiction. At termination the weight
of each such chain is at most $\lambda$. Consequently
\[
       |A|-|\Gamma(A)|\le |U|\le (m+1)^2\lambda=\delta N .
\]
Thus a maximum matching misses at most $\delta N$ demands.
For completeness, start alternating paths at all unmatched
left vertices of a maximum matching. All reachable right
vertices are matched, since otherwise reversing a path would
increase the matching. If $A$ is the reachable left set, its
neighbors are exactly the reachable right set and their
partners are just the matched members of $A$. Hence
$|A|-|\Gamma(A)|$ equals the number of unmatched left vertices,
which is also the number of unmatched demands.

For each matched demand use the recorded point on its matching
edge to define its enlarged lifetime as in Step~1. Each recorded
ordered set contributes one queue. A heaviest chain can be
computed by dynamic programming in the coordinate order, using
the best weight of a preceding rectangle and adding the weight
of the current one. There are at most $(2m+1)N$ iterations even
without using $\lambda$. The matching can be found by repeated
augmentations. All steps have the asserted bit bound.
\end{proof}

For example, consider the three lifetimes $[1,8)$, $[2,7)$
and $[3,9)$. The first two points have ranks $(1,2)$ and
$(2,1)$. The point $(1.5,1)$ specifies $[1,7)$ after taking
floors. It can supply the second demand from the first request.
The third point $(3,3)$ can supply itself. These two resulting
intervals form one queue. The first demand still needs its own
supplier or must be charged as an omission.

\subsection{The reduction for an arbitrary input}

\begin{proof}[Proof of Theorem~\ref{queue}]
\emph{Step 1. Create a family of bounded local size.}
Apply Theorem~\ref{integer} with accuracy $\varepsilon/4$.
Let $K$ be the resulting integer peak and let $k$ count the
different integer heights. Divide heights by $K$ for the
analysis. In this proof only, take
\[
   p=64kd,\qquad f=2/p,\qquad a=1/(64pd).
\]
Use the time tree of Section~\ref{twice}, treating all
requests as flexible and using their normalized heights as
the envelope widths, with $T=1$. This computation needs
no addresses. The proof of Lemma~\ref{marks} uses only
the width sums and remains valid. Form the real and virtual
ranked family of Lemma~\ref{lem:virtualranks}, with no
long requests left in it. The family has integer peak at
most $K$ in the original integer units. Any packing before
the replacement gives one of the same height afterwards,
since copies of a request are confined to disjoint subintervals
of its lifetime.

\emph{Step 2. Partition the ranked requests into cohorts.}
For each real ranked request choose one slot certifying its
rank. Use a mark it contains or the slot immediately preceding
a cut that it crosses. For a virtual request use the first
slot of the child for which it was introduced. Group by node,
chosen slot and height. In one unit there are at most
$1+2(1+2/a)$ choices of slot, since the cuts separate children
in the gap. A cohort's hull is the union of its lifetimes, as
all contain the chosen slot. Whenever the hull meets a given
unit, the chosen slot is at most two units away by
Lemma~\ref{lem:virtualranks}. At a given slot at most one node
per depth is relevant. Thus for any one height the number of
simultaneous cohort hulls is at most
\[
                     C=5p(3+4/a).
\]
A cohort has at most $K$ members, by integrality before
normalization and the peak bound.

\emph{Step 3. Make the queues.}
Use Lemma~\ref{cover} within each cohort with
$\delta=1/(64dkC)$. The new instance consists of just the
matched demands with their enlarged lifetimes, with the
integer heights restored. A placement of the ranked family
places these at the addresses of their distinct suppliers.
Hence the optimum and the integer peak cannot increase.
The ranked family is nonempty. Otherwise, at an original
peak slot, every long request of an ancestor of its deepest
node would have to meet but not cover the child on the path.
Such requests have total height at most $(p-1)a$, and the
last node contributes at most $f$. This contradicts peak one.
A nonempty cohort cannot be entirely omitted since $\delta<1$.

Color the hulls separately for each height by interval coloring,
using at most $C$ colors. Within each color concatenate the
first queues of all its cohorts in time order, then form a
second queue from their respective second queues, and so on.
Every enlarged interval is contained in the corresponding
hull. This concatenation preserves both endpoint orders.
Thus the total number of queues is at most
\[
       6kC(1+\lceil\log_2(2K)\rceil)^3/\delta=d^{O(1)} .
\]

\emph{Step 4. Recover a packing.}
Given a packing for these queues, shorten each matched demand
to its earlier lifetime. In a cohort of size $N$ and normalized
height $h$, the omitted requests have total normalized height at
most $\delta Nh\le\delta$, because the original cohort shared
a slot. Per height their simultaneous load is at most $C\delta$.
Give each height a separate strip and use interval coloring for
the omitted requests of that height. This costs at most
$kC\delta$ in total.

Restore the long requests by the integral part of
Lemma~\ref{lem:seats}. Here a seat is an actual fixed address
interval. At a covered child the position of a virtual request
supplies a new seat, regardless of whether that virtual
request was initially matched or restored from the omissions.
No tiny reserve is needed since all heights are among the $k$
integer types. Thus the extra normalized height is at most
\[
       kC\delta+kf+(p-1)a\le 1/(16d).
\]
The optimum of the integer instance before these operations
is at least one in normalized units. A factor $\alpha\ge1$
therefore becomes at most $\alpha(1+\varepsilon/16)$ on that
instance. Restoring the original requests by Theorem~\ref{integer}
gives factor at most
$\alpha(1+\varepsilon/16)(1+\varepsilon/4)\le
\alpha(1+\varepsilon)$.

\emph{Step 5. Count the output and the work.}
A long request is processed at only one node. Its virtual
copies have nonempty disjoint lifetimes and there are at most
$2n$ slots. Thus there are $O(n^2)$ real and virtual requests.
At most $2n$ nodes occur per depth and all arithmetic in
marking and matching uses polynomial bit length.
For recovery we store only seats actually used. Equivalently
we may cap the number of seats per height at $n$, since
at most $n$ long requests of a height need a seat in a node.
The induction in Lemma~\ref{lem:seats} applies unchanged to
this smaller number. This gives the claimed complexity.
\end{proof}

\section{Searching with consecutive batches of a queue}\label{batches}

Here we give a second search for the integer instance of
Theorem~\ref{queue}. In fact this search works for any given
partition into queues, including queues of rational heights.
It never has to guess a position for each of the small requests
active at a cut. The price of this simplification is a condition
on the space available for them. We give both a geometric and
a purely temporal sufficient condition. All notation in this
section is local.

Normalize the peak to one. Write $Q\ge1$ for the number of
queues and fix a rational $0<a\le1/100$ and an integer $M\ge1$.
Set
\[
        W=1/M,\qquad B=\frac{aW}{64Q},\qquad u=aB,\qquad
        V=(1+a)B .
\]
Call a request small if its height is at most $u$. All others
will keep individual addresses.

\paragraph{A comparison with fixed intervals of availability.}
In height $H\ge1$ place the individual requests feasibly. We also
allow a finite collection of rectangles $R=A_R\times J_R$.
Here $A_R$ is an address interval of width $w_R\ge W$ and $J_R$
is a lifetime. These rectangles must be inside the strip, disjoint
from each other and disjoint from all individual placements in
address and time. Thus the same addresses can be used again in
disjoint time intervals. All intervals are half-open.

Divide the height of every small request among rectangles whose
lifetimes contain its entire lifetime, and a separate destination
called overflow. The portions are fixed for the duration of the
request. The total assigned load in $R$ at any time is at most
$w_R$. Let $Z$ be an upper bound on the peak assigned to overflow.
No placement inside a rectangle is required in this comparison.
Define
\[
        F(M,a)=\inf\{H+Z:\text{ such a comparison exists}\}.
\]
It is finite since we may send all small requests to overflow.
The definition depends on the specified queue partition through $Q$.
It is a benchmark, and need not be computed by the algorithm.

\begin{theorem}[A search independent of the comparison rectangles]
\label{batchmain}
Put $P=QM/a^2$. There is a deterministic algorithm returning
a packing of height $A$ satisfying
\[
          \OPT\le A\le(1+5a)F(M,a)
\]
in $2^{O(P\log(2P))}\LL^{O(1)}$ bit operations.
In particular the number of rectangles used over the whole
time horizon does not occur in the parameter factor.
\end{theorem}

\paragraph{The algorithm.}
Leave each individual request as it is. In a queue of small
requests of height $h$, take consecutive batches of
\[
                         b=\lceil B/h\rceil
\]
requests, allowing one shorter last batch. Make every batch one
request of height $V$, on the interval from the first start to
the last end. We call this interval the hull. Even a gap between
two lifetimes is included. Each batch can subsequently be replaced
by its members stacked in their queue order because
\[
                         B\le v=bh\le B+h\le V .
\]
Use grid unit $a u$ and replace each object height by its ceiling
in units of this grid. Solve the resulting instance exactly on
the integer grid by a time sweep. Finally undo the change of
units and expand the batches. There is no input describing a
rectangle, a fractional assignment or a partition of time.

\subsection{Two consequences of the endpoint orders}

\begin{lemma}[Counting the exceptional batches]\label{batchends}
For a single queue the following bounds hold.
\begin{enumerate}
\item At a slot $t$, at most two batches have a hull containing
$t$ and a real member absent at $t$.
\item Fix any interval $J$. Among the batches with some
member's lifetime contained in $J$, at most two have hulls
not contained in $J$.
\end{enumerate}
\end{lemma}
\begin{proof}
At $t$ the requests that have started form a prefix, as do
the requests that have ended. A hull containing $t$ has some
member that has started and some member that has not ended.
A missing member therefore forces a cut through the batch at
one of the two prefix ends. Each cut splits at most one batch.
This includes the case that no member is active at $t$.

For $J=[l,r)$, the requests with start at least $l$ form a
suffix and those with end at most $r$ form a prefix. Their
intersection is a consecutive list. Only a batch crossing
one of its two boundaries can have both a contained member
and a hull extending outside $J$.
\end{proof}

For example, consider the queue $[0,4),[1,5),[3,7),[6,9)$
and pairs as batches. In $J=[1,8)$ the middle two requests
fit. Both hulls $[0,5)$ and $[3,9)$ fail. The second assertion
therefore needs both boundary batches.

\begin{lemma}[Rounding by prefixes]\label{batchprefix}
Suppose each batch in a list sends fractions summing to one to
destinations. It is possible to send each batch in full to one
of its positive destinations so that at every destination and
on every prefix of the list the count differs from the original
fractional count by less than one.
\end{lemma}
\begin{proof}
Use a flow network. Send one unit from the source to each
batch $i$. For a destination $r$ make one vertex $(r,i)$ for
each position $i$ and connect consecutive vertices in increasing
order, with the last one connected to the sink. From batch
$i$ allow a unit-capacity arc to $(r,i)$ whenever its fraction
to $r$ is positive. Bound the outgoing chain arc at $(r,i)$
between the floor and the ceiling of the fractional prefix
count through $i$ at $r$. The given fractions yield a flow
meeting all bounds.

Here is a direct integrality argument. Close the network with
a fixed return arc from the sink to the source of value the
number of batches. At any vertex with a nonintegral incident
arc there must be a second one by conservation. The undirected
graph of such arcs therefore contains a cycle. Traverse it,
increasing flow along forward arcs and decreasing flow along
backward arcs by the smallest positive distance to the next
integer in the specified direction. The bounds are integral,
so this operation is feasible. It makes at least one further
arc integral and preserves conservation. Iteration gives an
integral flow. The chain arcs have the required counts.
\end{proof}

\subsection{Why the batches can be placed}

\begin{proof}[Proof of Theorem~\ref{batchmain}]
\emph{Step 1. Compare a batch with the assigned portions of its members.}
Fix any comparison of cost $H+Z$ and put $N=H/W$. At most $N$
rectangles are active at any time, by disjointness. Within
one small queue, combine the assigned portions of each batch.
For an incomplete final batch add the missing height up to $v$
to overflow. Whenever the hull is not contained in $J_R$,
redirect the whole portion of that batch assigned to $R$ to
overflow. Divide the resulting amounts by $v$ to obtain fractions
summing to one. Every positive rectangle is now available
throughout the hull.

At a slot $t$ count these fractions with weight $v$ per active
hull. First charge all portions belonging to absent members
and all padding. Their sum is at most $3v$ by
Lemma~\ref{batchends} and the single final batch. The remaining
portions belong to active members. For any one rectangle the
redirection can only reduce their contribution. For overflow
we must count the newly redirected active portions. Each comes
from a rectangle active at $t$, and at most two batches in this
queue can lose portions to any one such rectangle, by the
second assertion of Lemma~\ref{batchends}. The resulting increase
at overflow in this queue is at most $(3+2N)v$.
Only rectangles present at $t$ have entered this bound.

\emph{Step 2. Give each batch one destination.}
Apply Lemma~\ref{batchprefix} separately to the list of batches
in each small queue. The hulls themselves have nondecreasing
starts and ends. Hence the active batches are a difference of
two prefixes. For each destination the new active count differs
by less than two from its fractional value in a queue.
Using $v\le V$ and summing over queues, the loads measured with
the queue-specific weights $v$ are at most
\[
              w_R+5QV \quad\text{in }R,\qquad
              Z+(5+2N)QV \quad\text{in overflow}.
\]
No assignment is changed at a departure.

\emph{Step 3. Turn the bounds into addresses.}
The actual height $V$ of a batch is at most $(1+a)v$. All
batches now have equal heights. In one rectangle we give them
fixed rows by processing the starts and reusing a vacant row
whenever possible. Opening a row requires all earlier rows to
be occupied at that slot. Thus exactly the peak count of rows
suffices. The same procedure applies in overflow.

Since $QV\le aW/32$, we have
\[
             (1+a)(w_R+5QV)\le(1+2a)w_R.
\]
Dilate all comparison addresses and widths by $1+2a$, leaving
the individual jobs at their dilated bottoms with their original
heights. Every rectangle now has enough room and all simultaneous
separations are preserved. For overflow, use $H\ge1\ge W$ to get
\[
             (1+a)(Z+(5+2N)QV)\le(1+a)Z+aH.
\]
This gives a placement of the unrounded batch instance in
height at most $(1+3a)(H+Z)$.

\emph{Step 4. Count the states and recover the original jobs.}
Every object has height at least $u$. Rounding its height up in
units $au$ increases it by a factor at most $1+a$. Dilating
bottoms by $1+a$ preserves feasibility for the increased heights.
Taking floors of these dilated bottoms in grid units preserves
separations because all new heights are integral in these units.
Consequently the grid optimum, in original units, is at most
\[
           (1+a)(1+3a)(H+Z)\le(1+5a)(H+Z).
\]
This holds for every comparison, and we may take the infimum.

The peak of the unrounded batch instance is at most
$(1+a)(1+3QV)$, by the absent-member and padding estimate in
Step~1 applied without destinations. Thus at most $2/u=128P$
objects are simultaneous. After rounding, coloring these objects
as if each had the largest rounded height gives a feasible upper
bound of $O(P/(au))$ grid units. This bound is polynomial in $P$.
Test integer strip heights up to this bound by binary search.
At a given event the identities of the active objects are
determined by the input. Store only their integer bottoms.
A start tries every possible bottom and a departure erases one.
As in Section~\ref{alg}, conflicts with the future involve
only active objects. The number of states and the work per
event are bounded by $2^{O(P\log(2P))}$ times a polynomial in
the bit length. Batch lengths are computed by division. Even
when $b$ exceeds the input length there is no need to write
padding. Backtracking and stacking the real members of each
batch completes recovery.
\end{proof}

\paragraph{Using the search before the queue reduction.}
For a specified cutoff $u$, only the small requests need queues.
More precisely, one may guess an integer $Q$, compute $u$ from it,
and partition just the requests of height at most $u$ into at most
$Q$ queues. At each height, sort by start, breaking ties by
increasing end. Give a request the length of a longest strictly
decreasing subsequence of ends terminating there. Within each
length the ends are nondecreasing. A strictly decreasing subsequence
requires that many different queues, since its starts are strictly
increasing. The sum of the maximum lengths over the small heights
therefore gives the minimum number of queues for this cutoff.
If it is at most $Q$, the proof applies without restricting
the number of different heights above $u$.

\subsection{An input test using only the lifetimes and heights}

The last theorem allows any arrangement of the comparison
rectangles. The next test detects a sufficient condition for
the existence of such rectangles without knowing any addresses.
It charges a medium request for the two ends of its address
interval when these ends can obstruct small requests. A medium
request that is no longer active can still have this effect.

Use $\rho(a)$ from Appendix~\ref{sec:box} and assume
$2W\le a^2\rho(a)$. With the same $u$ as before, divide
the individual requests into medium requests $j$ of heights
$u<h_j<2W/a$ and large requests of heights $h_j\ge2W/a$.
For each slot $t$ let $S_t$ consist of the small requests
active there. Use variables $x_i$ for small and medium requests,
and $y_{tj}$ for each slot and medium request, all in $[0,1]$.
Minimize $\lambda\ge0$ subject to
\begin{equation}\label{eq:contact}
 x_i+x_j+y_{tj}\ge1
  \qquad(i\in S_t,\ j\text{ medium},\ I_i\cap I_j\ne\varnothing),
\end{equation}
\begin{equation}\label{eq:slotbudget}
 \sum_{i\in S_t} h_i x_i
 +\sum_{j\text{ medium active at }t} h_j x_j
 +2W\sum_{j\text{ medium}}y_{tj}\le\lambda
  \qquad(\text{every slot }t).
\end{equation}
The three choices are to remove the small request, to pack
the medium request separately, or to pay for its two boundary
cells at $t$. In \eqref{eq:contact} the intersection can occur
anywhere in $I_i$. Replacing this by a test at $t$ alone would
not guarantee a fixed assignment. There are polynomially many
variables and constraints. Standard polynomial-time rational
linear programming suffices.

\begin{theorem}[A sufficient test for the faster search]\label{contact}
Let $\lambda_*$ be the optimum of
\eqref{eq:contact}--\eqref{eq:slotbudget}. If
$\lambda_*\le a/3$, the algorithm of Theorem~\ref{batchmain}
returns a packing of height at most $(1+11a)\OPT$.
\end{theorem}

\begin{proof}
\emph{Step 1. Choose the exceptions.}
Mark the variables of value at least $1/3$ in an optimum
solution. Each constraint \eqref{eq:contact} has a marked
variable. At each slot the sum of the three costs in
\eqref{eq:slotbudget}, with the variables replaced by their
mark indicators, is at most $3\lambda_*\le a$.
Send marked small requests to overflow and remove marked
medium requests temporarily. Their respective peak loads
are at most $a$. The removed medium requests have height
at most $2W/a\le a\rho(a)$. The small-request algorithm of
Appendix~\ref{sec:box} places them all in a separate strip
of height $(1+a)a$. To apply its threshold with a possibly
smaller actual peak, add at a disjoint time equal simultaneous
requests of total height $a$, each of height at most
$a\rho(a)$, and discard them after packing.

\emph{Step 2. Make a grid for the comparison.}
Dilate all addresses of an optimum by $1+a$ and call the
resulting address intervals envelopes. Round the strip height
up to a multiple of $W$, adding at most $W$. Every large
request fits inside its envelope with both ends of a
reservation on the $W$-grid. Indeed, rounding the bottom
and height upwards costs less than $2W\le ah_i$.
Use its true height at this new bottom. Use the entire
envelope as a reservation for each unmarked medium request.
The separate strip of Step~1 lies above this grid. The
resulting comparison height is at most
\[
             H\le(1+a)\OPT+W+(1+a)a\le(1+4a)\OPT .
\]

Call a grid cell blocked in a slot when one of the reservations
meets it in positive width. For each grid cell take its maximal
runs of unblocked slots as the comparison rectangles.
For an unmarked small request use its original height at the
bottom of its envelope. Split that height by intersection
with the grid cells. A portion goes to the corresponding
rectangle if the cell is unblocked throughout the lifetime.
Otherwise send the portion to overflow throughout that lifetime.
The portions sent to any one rectangle at a slot are disjoint
in the comparison, so the load constraint holds.

\emph{Step 3. Count blocked portions at an arbitrary slot $t$.}
A large reservation cannot block a cell containing a positive
portion of a simultaneous small request. It would occupy the
whole cell, contradicting disjointness of the simultaneous envelopes.
If an unmarked small request $i\in S_t$ loses a portion,
choose an unmarked medium request $j$ blocking its cell
at some time in $I_i$. The cell must be one of at most two
partially covered by the envelope of $j$, again by disjointness
at the blocking time. Both $x_i$ and $x_j$ are unmarked,
so $y_{tj}$ is marked. All portions charged to this pair
$(t,j)$ lie in the same two cells and are disjoint at $t$.
Their total is at most $2W$, even when the blocking times
of the different requests are different. Adding the load of
the marked small requests gives $Z\le a$. Consequently
$F(M,a)\le(1+5a)\OPT$. Theorem~\ref{batchmain} gives the
result since $(1+5a)^2\le1+11a$.
\end{proof}

\paragraph{Two examples.}
First take disjoint time intervals alternating between a full
unit of medium requests and a full unit of small requests.
Add one small request of height at most $a/3$ spanning the
sequence, reducing the other loads accordingly. Use sufficiently
many equal copies in each family to obtain the indicated
size ranges. Marking just the spanning request satisfies the
test. A medium band may therefore have peak close to one in
the same connected component as the small requests.

For the converse example use two queues and one common
lifetime. Take $n_1=\lceil 1/(2u)\rceil$ small requests,
each of height $1/(2n_1)$, and
$n_2=\lfloor1/(4u)\rfloor$ medium requests, each of height
$1/(2n_2)$. These heights meet the stated bounds since
$2u\le1/(2n_2)\le4u<2W/a$. Stack the medium requests in
the bottom half and use the whole top half as one rectangle.
This gives $F(M,a)=1$. On the other hand, averaging
\eqref{eq:contact} over the two families gives
$\bar x_1+\bar x_2+\bar y\ge1$, with bars denoting the
respective means. The slot cost is
$(\bar x_1+\bar x_2)/2+2Wn_2\bar y\ge1/2$.
Thus the test can fail on a packing covered by
Theorem~\ref{batchmain}.

\subsection{Consequences for unrestricted instances}

Apply Theorem~\ref{queue} with accuracy $\varepsilon/4$.
Use the actual peak of the resulting queue instance to
normalize it. Denote its normalized optimum by $H_*$.
Take $a=\varepsilon/128$ and any positive integer $M$.
The construction and the queue search together take
\[
              2^{O(P\log(2P))}\LL^{O(1)},\qquad
              P=QM/a^2,\qquad Q=d^{O(1)} .
\]
The following implications distinguish what the search
proves from the remaining structural question.

\begin{corollary}\label{fastqueue}
If $F(M,a)\le(1+5a)H_*$, the recovered packing has height
at most $(1+\varepsilon)\OPT$ on the original instance.
In particular the test of Theorem~\ref{contact} suffices.
If $M$ is polynomial in $d$, the time is singly exponential
in a polynomial in $d$ times a fixed polynomial in the
input length.
\end{corollary}
\begin{proof}
Theorem~\ref{batchmain} gives a factor $(1+5a)^2$ on the queue instance.
Theorem~\ref{queue} then gives a total factor of at most
$(1+\varepsilon/4)(1+5\varepsilon/128)^2\le1+\varepsilon$
for $0<\varepsilon\le1$, by expansion.
\end{proof}

One may try all integers $M$ up to any specified bound
and retain the shortest feasible packing. The time bound
uses the largest $M$. A successful input test permits early
termination with a certified ratio. Without that test we
can still use the height $A$ returned on the normalized
queue instance. For every $M$ we have the rigorous bound
\[
                 F(M,a)\ge A/(1+5a).
\]
In particular a large value of $A$ rules out all comparisons
of smaller cost than this bound, even with arbitrarily many
changes of the available addresses. It does not by itself
give that lower bound on $H_*$.

For sufficiently large $M$ all requests are individual,
and then $F(M,a)=H_*$. The integer peak in
Theorem~\ref{queue} gives an exponential upper bound on
such an $M$. We have no proof that some $M$ polynomial
in $d$ always satisfies Corollary~\ref{fastqueue}. The remaining
question is whether the small requests can use sufficiently
wide rectangles for their whole lifetimes with small overflow,
with each larger request keeping one address interval throughout
its lifetime. The positions can differ from the original optimum.

\section{Reducing changes of class to two slots}\label{sec:sep}

We now derive the comparison rectangles without assuming a lower
bound on the widths of the gaps in a given packing. We will
change addresses. This section uses the normalization and
the queue partition of Section~\ref{batches}.

Fix positive integers $L_0,b$, and an integer $s$ satisfying
\[
  s\ge\max\left\{\left(\frac{256(b+1)}a\right)^2,
                     \frac{16}{a\rho(1)}\right\}.
\]
Here $\rho(1)$ is the constant from Appendix~\ref{sec:box} at accuracy
one. Choose the least such integer for the running-time bound, so
$s$ is polynomial in $b$ and $1/a$. Put
\[
  R=1/L_0,\quad v=R/s,\quad M=L_0s^4,\quad W=R/s^4.
\]
Use the cutoff $u=a^2W/(64Q)$ of Theorem~\ref{batchmain}.
In this section a small request has height at most $u$, a
medium request has height in $(u,v]$ and a large request
has height above $v$. Both medium and large requests are
individual. Use rows of width $R$ starting at zero. Place a
request in the row of its bottom even if it extends beyond
that row.

\paragraph{Paths in a given packing.}
For each pair of requests with intersecting lifetimes draw
an arc from the lower to the higher one. Along any directed
path the bottoms strictly increase, so the sum of its heights
is at most the height of the packing. Count a change on an arc
if exactly one of its endpoints is small. A path can have many
changes even when no three requests are simultaneous. For
example, give successive requests in address order lifetimes
$[i,i+2)$ and alternate the two classes.

Say that a packing satisfies the \emph{two-slot condition}
with bound $b$ if the following holds for every row and
every pair of slots $x,y$, allowing $x=y$. Keep just the
small and medium requests of the row that contain $x$ or $y$.
Every directed path on these requests must have at most
$b$ changes. For a given packing one can check this by
longest paths in increasing address order for each pair.

\begin{theorem}[Two slots suffice for bounding the changes]\label{twoslots}
If a packing of height $H$ satisfies the two-slot condition
with bound $b$, then
\[
                        F(M,a)\le(1+a)H .
\]
In particular, for $a=\varepsilon/128$ and the queue reduction
of Corollary~\ref{fastqueue}, polynomial values of $L_0$ and $b$
in $1/\varepsilon$ suffice for the singly exponential time
bound if an optimal queue packing has this property for
the resulting parameters.
The search never needs this packing or its path graph.
\end{theorem}

There is a useful sufficient condition involving just one
slot at a time. At each slot and in each row ignore large
requests, order the others by increasing bottom, and count
maximal consecutive lists of the same class. We call these
lists groups.

\begin{corollary}[Three groups at a time]\label{threegroups}
If the number of groups at every slot in every row is at most
three, Theorem~\ref{twoslots} applies with $b=19$.
Either class may appear in the middle group.
\end{corollary}

We will first show how to limit a path to few changes by
setting aside requests of small peak load. The corollary
will then follow from a separate argument about overlapping
lifetimes.

\subsection{How to use a bound on all paths}

\begin{lemma}[Paying for a change]\label{pathpay}
If every directed path has at most $D$ changes in a packing of
height $H$, its small requests have a fractional assignment to
rectangles of width $W$ with zero overflow in a comparison of
height at most $H+(D+1)W$.
\end{lemma}
\begin{proof}
For each request $i$, let $d_i$ be the maximum number of
changes on a path ending at $i$, allowing a path of one vertex.
Move its bottom from $y_i$ to $y_i+Wd_i$. On each arc $ij$,
$d_j\ge d_i$, with a difference of at least one for a change.
Thus the new addresses are feasible. Any two simultaneous
requests of different classes, small and individual, have
a gap of at least $W$ between them.

Round the strip height up to a multiple of $W$. In each grid
cell of width $W$ take every maximal time interval free of
individual requests. These are the required rectangles.
Split each small request by its intersections with the cells.
A cell receiving a positive portion cannot meet an individual
request during that lifetime, by the gap just proved. One free
interval therefore contains the whole lifetime. Disjointness
of the portions bounds their sum at a slot by $W$.
\end{proof}

\subsection{Choosing time intervals in different strips}

The next lemma coordinates choices on many unrelated time
partitions. A direct averaging argument could bound the
expected number of choices at one slot. We need a bound at
every slot, regardless of the length of the input.

\begin{lemma}[Simultaneous choices]\label{choice}
Let each of $s$ columns carry a binary function on the same
finite sequence of slots. Suppose the vector of the $s$ bits
at any slot belongs to a set $\mathcal C$. A run in one column
is a maximal interval of constant value. In each column
partition the runs into consecutive blocks of $p=16s$ runs,
possibly leaving a shorter last block.
One can select one whole run in each full block so that at
most $\log_2|\mathcal C|$ selected runs contain any slot.
The shorter last blocks make no selections.
\end{lemma}
\begin{proof}
\emph{Step 1. Find two alternatives with the same earlier choices.}
Process the full blocks of all columns by nonincreasing length
in slots. For the current block $U$, at most two earlier
blocks from any one column can intersect $U$. Indeed they
are disjoint intervals of length at least $|U|$, so each
one meeting $U$ contains one of its endpoints.
Pair the runs of $U$ consecutively. At most $4s$ pairs
can have a previously selected run begin or end strictly
inside the pair, since each earlier selection has two
boundaries. Among the $8s$ pairs take one without such a
boundary. All prior selections touching the pair cover both
runs. Their bits are therefore the same on the two runs.
The new column has opposite bits on the two runs.

\emph{Step 2. Reduce the number of possible vectors.}
In $\mathcal C$ retain just the vectors agreeing with the
bits specified by these prior selections. Divide them by
the bit in the current column. Select the run corresponding
to a smaller part. The set used before the division is
nonempty because it contains the actual vectors on the pair.
Both new bits occur on the pair, so the selected part is
also nonempty.

Fix a slot. Every selection covering this slot reduces by
at least half the number of vectors consistent with all
selections covering it so far. The actual vector is still
consistent. Hence there are at most $\log_2|\mathcal C|$
such selections. One can use the set of actual vectors
in the proof and compute all the choices in polynomial time.
\end{proof}

\subsection{From two slots to arbitrary paths}

\begin{proof}[Proof of Theorem~\ref{twoslots}]
\emph{Step 1. Make a binary function on each strip.}
Work in one row. Divide the row into $s$ strips of width
$v$, assigning by bottom as before. Ignore the large requests
for the moment. At a fixed slot, the active requests of the
row in increasing address order form a path. Thus there
are at most $b$ changes. At most $b$ strips are mixed,
meaning that both classes are present in them.

In a nonempty strip with just one class present write its
bit, zero for small and one for medium. For each slot separately
fill the other strips by extending the specified bits in
spatial order, using the preceding specified bit whenever
there is one and otherwise the first specified bit. Use zero
if there is none. This gives at most $b$ changes in the
spatial word. Next, in each strip, on every consecutive
interval of mixed slots, copy the bit from the preceding
nonmixed slot, or the next nonmixed slot if there is no
preceding one. Use zero if the strip is always mixed.
Only mixed strips change in this step, so every final spatial
word has at most $3b$ changes. Its first bit and the positions
of the changes determine it. For example, listing the positions
and padding the list with a special symbol gives
\[
               |\mathcal C|\le 2(2s)^{3b}.
\]

\emph{Step 2. Remove some requests in the row.}
Apply Lemma~\ref{choice} to these $s$ functions. First set
aside every request active only at mixed slots of its strip.
Every other request belongs to a single run in the following
sense. All its nonmixed slots have its own bit. Between any
two of these slots every intervening mixed interval is filled
by this same bit. Thus all its nonmixed slots belong to a
single run. Set aside the request if this run is selected.

At a slot charge all set-aside requests in mixed strips
to these strips, and all others to selected runs covering
that slot. In one strip the simultaneous height is at most
$2v$, since the bottoms lie in an interval of width $v$
and the heights are at most $v$. There are at most
$2H/R$ rows, using $H\ge1$. Consequently the total peak
set aside is at most $E$, where
\[
 E=\frac{4H}{s}\big(b+1+3b\log_2(2s)\big)
      \le \frac{16(b+1)H}{\sqrt{s}}
      \le aH/16 .
\]
Here $\log_2(2s)\le\sqrt{s}$ for $s\ge256$.

\emph{Step 3. Count the runs visited by a path in one strip.}
A strip with only mixed slots has no remaining requests.
In any other strip each run has a nonmixed slot by the
filling rule. A remaining request assigned to one run
cannot contain a nonmixed slot of another. At a nonmixed
slot of a selected run there is no remaining request in
the strip. The lifetimes on a path have a connected union.
Hence a path within this strip cannot pass such a slot.
All its assigned runs belong to one consecutive list of
at most $2p$ unselected runs. This also covers the two
ends of the time horizon, since each full block has a
selection and the incomplete block has fewer than $p$ runs.

An arc between requests assigned to distinct runs can only
join neighboring runs. Otherwise a nonmixed slot of an
intermediate run separates the two lifetimes. In particular
every change on the path is at an interface of two neighboring
runs.

\emph{Step 4. Use only two slots at each interface.}
Let $x$ be the last nonmixed slot of the earlier run and
$y$ the first nonmixed slot of the later one. All slots
strictly between are mixed. Every arc crossing this interface
has one endpoint active at $x$ and the other at $y$. Indeed
each lifetime has a nonmixed slot in its own run and neither
can reach the nonmixed slots of the other run. To intersect,
both must reach the intervening range.

Keep from the path just the vertices meeting $x$ or $y$.
They still form a directed path. To see this, take two
consecutive retained vertices separated by omitted ones.
The omitted lifetimes have a connected union avoiding $x,y$.
This union cannot lie strictly between $x$ and $y$, since
a remaining request needs a nonmixed slot. It therefore
lies to the left of $x$ or to the right of $y$. In the first
case the two retained lifetimes both contain $x$, and in
the second both contain $y$. Their bottoms increase along
the original path, so the required arc exists. Every original
change at this interface is still present in the shorter path.
The two-slot condition bounds their number by $b$.
Over all interfaces the path in the strip has at most $2pb$
changes.

\emph{Step 5. Restore the large vertices to the path count.}
A path through the remaining packing has increasing bottoms.
It meets at most $2Hs/R$ strips, never returning to one
it has left, and has at most $H/v=Hs/R$ large vertices.
Breaking the path at strip changes and deleting its large
vertices gives at most $3Hs/R$ consecutive pieces.
At most $2Hs/R$ arcs meet a large vertex and at most
$2Hs/R$ further arcs change strips. Thus the whole path
has at most
\[
             D=(3Hs/R)2pb+4Hs/R
                  \le100(b+1)Hs^2/R
\]
changes. Lemma~\ref{pathpay} costs at most
$(D+1)W\le101(b+1)H/s^2\le aH/4$.

\emph{Step 6. Complete the comparison.}
Send the small requests set aside to overflow, at cost
$Z\le E$. For the medium requests set aside, use the fixed
peak bound $E'=aH/16$. Step~2 gives $E\le E'$. The reason for
using $E'$ is that both $v$ and the expression for $E$ contain
a factor $1/s$. With the fixed bound we obtain, since $R\le1$ and
$H\ge1$,
\[
 v=\frac Rs\le\frac1s\le\frac{a\rho(1)}{16}
 \le \rho(1)E'.
\]
On a disjoint time interval add $\lceil1/\rho(1)\rceil$ simultaneous
dummy requests of equal height and total height $E'$. The augmented
medium family has peak exactly $E'$ and maximum height at most
$\rho(1)E'$. Appendix~\ref{sec:box} at accuracy one therefore packs
it in height $2E'$. Delete the dummies and retain the individual
addresses in a separate strip above the comparison rectangles.
Including the cost of Step~5 and the small overflow gives
\[
 F(M,a)\le H+\frac{aH}{4}+E+2E'
 \le H+\left(\frac14+\frac1{16}+\frac18\right)aH
 <(1+a)H .
\]
\end{proof}

\subsection{When the two-slot condition holds}

\begin{proof}[Proof of Corollary~\ref{threegroups}]
Fix a row and two slots $x<y$. Use just the two classes in
the statement. In address order each slot has at most two
changes, so one can separate the two ordered lists
simultaneously by at most four cuts of the address line.
Use cuts between the last and first bottoms at a change.
Within each resulting interval, the vertices containing $x$
have one class, if present, and likewise for $y$.
A path visits each interval in one consecutive piece.

If the two classes in such a piece are the same, there is
nothing to count. Otherwise the piece consists of two sets,
one containing $x$ and the other $y$, with no vertex containing
both. Suppose the path has five consecutive blocks of alternating
classes. Consecutive vertices within a block can be different,
so we first justify how the transitions are used.
Replace each block by the union of its lifetimes. This is
an interval because the block shares a slot. Consecutive
intervals intersect along the path arc, and intervals of
the same class intersect at their common slot. Four consecutive
block intervals cannot have a common slot. Choosing one active
vertex per block there would give at least four groups, in
the order of the increasing bottoms.

Name the five intervals $J_1,\ldots,J_5$. Among the first
four, the only pair that can be disjoint is $J_1,J_4$.
Since pairwise intersection of intervals implies a common
slot, these two must be disjoint. Likewise $J_2,J_5$ are
disjoint. If $J_1$ contains $x$, then $J_1$ precedes $J_4$
and $J_5$ precedes $J_2$. But $J_1$ meets $J_2$ and $J_5$
meets $J_4$. In terms of first and last slots $l_i,r_i$
this says
\[
                     r_1<l_4\le r_5<l_2\le r_1 ,
\]
a contradiction. If $J_1$ contains $y$, reverse time.
Hence there are at most three changes per piece. With at most
five pieces and four cutting arcs there are at most
$5\cdot3+4=19$ changes, which suffices. For $x=y$ the
one-slot hypothesis already gives the result.
\end{proof}

\subsection{Taking account of empty space and the order of the endpoints}
\label{weightedsec}

We give a more flexible version of the two-slot condition.
It allows many changes on a path when enough space already
separates the requests. It also distinguishes a large number
of simultaneous requests from many successive pairs that
intersect at different times.

For a directed arc $ij$ in the given packing let
$g_{ij}=y_j-y_i-h_i\ge0$ denote the gap and let $c_{ij}$
be one for a change and zero otherwise. Use the weights
\[
        q_{ij}=\max\{0,Wc_{ij}-g_{ij}\}.
\]
In particular a change with a gap of at least $W$ costs zero.
We continue to count groups without regard to gaps.

\begin{theorem}[Using space already available]\label{weighted}
Suppose each row at each slot has at most $b+1$ groups.
Suppose also that on each two-slot path of the row the sum
of the $q_{ij}$ is at most $bW$. Then
$F(M,a)\le(1+a)H$ with the parameters of
Theorem~\ref{twoslots}.
\end{theorem}
\begin{proof}
The group bound is exactly what is used to bound the number
of mixed strips and spatial words in Step~1. Make the same
deletions. In Step~4 the shortened path retains each original
arc crossing its interface, including its weight. The new
arcs used to shorten it have nonnegative weights. Hence
the sum of the weights at that interface is at most $bW$.
Arcs meeting a large request or crossing a strip boundary
each cost at most $W$. Thus the total weight of any path
is at most $DW$ with $D$ as in Step~5.

Let $z_i$ be the greatest weight of a path ending at $i$.
The new gap on arc $ij$ after moving each bottom to $y_i+z_i$
is $g_{ij}+z_j-z_i\ge g_{ij}+q_{ij}\ge Wc_{ij}$. This
is the clearance used in Lemma~\ref{pathpay}, with the same
height bound. Step~6 finishes the proof.
\end{proof}

There is also an exact calculation if all orders of
simultaneous pairs are to be preserved. In that case the
least possible height with clearance $W$ is
\[
 \max_{\text{directed paths }P}
       \left(\sum_{i\in P}h_i+W\sum_{ij\in P}c_{ij}\right).
\]
Indeed each path requires the displayed height. Conversely
start each request as low as the inequalities
$y'_j\ge y'_i+h_i+Wc_{ij}$ and $y'_j\ge0$ permit, in path
order. Induction gives exactly the displayed maximum for
the highest top. This computation permits downward as well
as upward moves. The nonnegative weights in Theorem~\ref{weighted}
are useful because they allow us to shorten paths without
losing the costs that we want to bound.

\paragraph{A parameter using just the input intervals.}
For two slots $x\le y$ take all intersections $I_i\cap I_j$
of a small and a medium request that are nonempty and for
which both requests meet $\{x,y\}$. Let $r(x,y)$ be the
maximum number of pairwise disjoint intervals on this list,
and let $r$ be the maximum over $x,y$. The value does not
use any packing. Each list has a set of $r(x,y)$ slots
meeting all its members. Choose the smallest last slot of
any remaining interval, remove every interval containing it
and repeat. Each interval witnessing such a choice ends
before all remaining intervals begin. These witnesses are
disjoint and every disjoint family needs at least one
chosen slot per member. This proves equality and gives a
polynomial-time computation.

\begin{corollary}[Disjoint intersections]\label{disjointint}
Suppose there are at most $k+1$ groups per row and slot.
Then the two-slot condition holds with bound $kr$. In
particular, the estimate applies with any preselected
$b\ge\max\{1,kr\}$ for the resulting classes.
\end{corollary}
\begin{proof}
Assign every change of the two-slot path to a chosen slot
of its intersection. At a fixed chosen slot keep the active
vertices of the path. They occur in order of increasing
bottom and every change assigned to this slot is still an
adjacent pair. Taking a subsequence of the row at this slot
cannot increase its number of changes, so there are at most
$k$ such pairs. Summing gives $kr$.
\end{proof}

For $x<y$ the portion of this parameter strictly between
the two slots has a simple description. Consider pairwise
disjoint intersections avoiding $x,y$, with the small
request covering $x$ and the medium request covering $y$.
In order of the intersections, write the requests as
$A_i,B_i$ and their last and first slots as $e_i,l_i$,
respectively. Then
\[
                l_1\le e_1<l_2\le e_2<\cdots<l_m\le e_m .
\]
Thus $A_i$ intersects $B_j$ exactly for $j\le i$.
The reverse choice of classes has the same description.
At most two other disjoint intersections can contain $x$
or $y$. This identifies the ordered sequences which may
make the bound of Corollary~\ref{disjointint} large.

\subsection{Why two close-looking strengthenings fail}\label{obst}

The first example concerns paths in a fixed packing. The second
allows arbitrary rectangular windows but fixes the individual
addresses. Both examples admit inexpensive rearrangements when
the respective restrictions are lifted.

\begin{lemma}[Four groups and the cost of retaining the order]\label{four}
Use $L_0=1$, $Q=2$ and the parameters of this section.
For $n=\lfloor 3/(4u)\rfloor$ there is a packing of height
less than two and peak one, with at most four groups at
any slot in the entire strip. After deleting requests of
peak at most $\delta\le1/8$, its path graph on the retained
requests still has a path with at least
$2n(1-4\delta)-1$ changes. A different packing of the same
height has at most two groups at every slot.
\end{lemma}

\begin{proof}
Put $h=1/(n+1/2)$. Give the $n$ small requests $A_i$
height $h/2$ and lifetimes $[0,2i+1)$.
Give the $n$ medium requests $B_i$ height $h$ and lifetimes
$[2i,2n+2)$. The bounds $h/2\le u<h\le v$ follow from
$n=\lfloor3/(4u)\rfloor$ and $u\le1/8$. The peak occurs
just after the last arrival, with all $B_i$ and $A_n$
present. The two families are queues. Stack the pairs in
order of increasing $i$, putting $A_i$ below $B_i$ in each
pair. The height is $3nh/2<2$.

During $[2i,2i+1)$ the bottom-to-top order consists of
the earlier $B$ requests, then $A_i,B_i$, then the
later $A$ requests. Elsewhere there are at most two groups.
Removing the requests of peak at most $\delta$ deletes
at most $2\delta/h$ members of the first family and at
most $\delta/h$ of the second, by their common slots.
This gives at most $3\delta(n+1/2)\le4\delta n$ deleted
members. The intact pairs give
a path in their original order because each $B_i$ meets
every $A_j$ with $j>i$, and $A_i$ meets $B_i$.
If $m$ pairs are intact this gives $2m-1$ changes.

Reverse the two addresses within each pair, placing $B_i$
below $A_i$. All earlier $B$ requests now precede $B_i$
and $A_i$ precedes all later $A$ requests. There are at most
two groups at every slot. The example distinguishes a bound
obtained by removing vertices from a fixed order from one
obtained by changing that order.
\end{proof}

\begin{lemma}[Fixing the individual addresses can cost a constant]
\label{twofronts}
Use $L_0=1$, $Q=2$ and the parameters of this section.
There is an instance with optimum one and a specified optimal
packing having at most two groups at every slot. Keeping the
individual addresses in that packing fixed, every comparison
of height $H$ and overflow $Z$ as in Section~\ref{batches}
satisfies
\[
                        H+Z\ge 3/2-a/2.
\]
If individual positions are free to change, then
$F(M,a)\le 1+2W$.
\end{lemma}
\begin{proof}
\emph{Step 1. Use opposite ends of the same lane.}
Put $c=\lceil1/a\rceil$, $m=Mc$ and $h=1/m=W/c$.
Then $u<h\le v$ for the specified parameters.
Divide the unit strip into $m$ address lanes of width $h$,
numbered in increasing order. Write
\[
     l_i=i,\qquad t_i=m+i,\qquad r_i=2m+i,\qquad T=3m+1.
\]
Place an individual request on lane $i$ from $0$ to $l_i$
and another from $r_i$ to $T$. Fill $[l_i,t_i)$ with
a family $A_i$ of small requests of total height $h$, and
$[t_i,r_i)$ with a family $B_i$ of the same total height.
Use $\lceil h/u\rceil$ equal copies for each family.
This is a packing of height one, equal to the peak.
The individual requests form one queue and the small ones
another. At any slot there are at most two groups. All $A_i$
contain the slot just before $t_1$, and all $B_i$ contain
the slot just after $t_m$.

\emph{Step 2. Bound the addresses used twice.}
In any proposed comparison a rectangle serving a portion of
$A_i$ can only meet lanes of index at most $i$ inside the unit
strip. It is free at $l_i$, when all larger indices are blocked
by the initial individual requests. A rectangle serving a
portion of $B_j$ can only meet lanes of index at least $j$,
by looking just before $r_j$. Here and below meeting a lane
requires an intersection of positive length.

For counting purposes represent the $A$ portions in each
rectangle by disjoint address intervals of their respective
lengths inside it. This is possible by the common $A$ slot.
Do likewise for the $B$ portions. If a rectangle meets
at least two lanes, with first and last indices $k<l$,
every $A_i$ served there has $i\ge l$ and every $B_j$
has $j\le k$. Thus all these requests share a slot,
since $t_j\le t_k<t_l\le t_i$. Choose disjoint intervals
even between the two families inside such a rectangle.

An address of lane $k$ used in both assignments by $A_i$
and $B_j$ satisfies $j\le k\le i$. If the rectangles are
different, their time ranges must be disjoint, which forces
$i\le j$ and hence $i=j=k$. In this case the $A$ rectangle
can meet lane $k$ but no higher lane, so the double use is
confined to its last lane. In the case of the same rectangle
the choice just made permits double use only if it meets at
most one lane. In either case at most $h$ of each $A$
rectangle inside the unit strip can be counted twice.
There are at most $1/W$ such rectangles lying wholly inside,
and at most one straddling address one. More precisely, the
number meeting the unit strip is at most $\lceil1/W\rceil=M$,
since the first $M$ disjoint intervals of width at least
$W$ would already reach address one.

Each family has total height one and sends at most $Z$ to
overflow. Counting the unit strip, double use inside it
and at most two uses of the added strip, we obtain
\[
                2-2Z\le1+Mh+2(H-1).
\]
Since $Mh=1/c\le a$, this proves the lower bound.

\emph{Step 3. Change only the terminal positions.}
Group consecutive lanes into $M$ blocks of $c$ lanes,
each of width $W$. Keep the initial positions. Move the
terminal jobs down by two whole blocks cyclically (Figure~\ref{fig:shift}).
For $1\le p\le M-2$ the addresses of block $p$ are free
from the last initial departure of block $p$ to the first
terminal arrival of block $p+2$. Assign this one rectangle
all $A_i,B_i$ of block $p+1$. The release and deadline
inequalities hold by the order of the three blocks, and
at most $W$ is assigned at a time since $A_i,B_i$ are
disjoint in time for each index. Send the families of
the first and last blocks to overflow, at cost at most
$2W$. The individual jobs remain disjoint, giving the
claimed comparison.
\end{proof}

\begin{figure}[htbp]
\centering
\begingroup\setlength{\unitlength}{1pt}\small
\begin{picture}(408,98)
\put(10,73){\makebox(95,16)[l]{original blocks}}
\put(10,13){\makebox(95,16)[l]{new positions}}
\multiput(110,72)(0,-60){2}{\color{blueink}\framebox(84,20){initial $p$}}
\put(194,72){\color{teal}\framebox(108,20){small $p+1$}}
\put(302,72){\color{umber}\framebox(100,20){terminal $p+2$}}
\put(194,12){\color{teal}\framebox(108,20){$A_i$, $B_i$}}
\put(302,12){\color{umber}\framebox(100,20){terminal $p+2$}}
\multiput(152,69)(100,0){3}{\vector(0,-1){34}}
\put(10,43){address block $p$}
\end{picture}
\endgroup
\caption{Sources of the three successive uses of address block $p$
for $1\le p\le M-2$. Time runs left to right in the bottom row.
The initial jobs stay in place. The small families come from block
$p+1$, and the terminal jobs move down two blocks. The middle
rectangle is available between the two fronts.}\label{fig:shift}
\end{figure}

\paragraph{How many addresses must change?}
The example has a stronger quantitative property. Keep the
same requests but now place both families of individuals
arbitrarily in height $H$. For a point $z$ covered by an
initial request let $i_0(z)$ be its index. Define $i_1(z)$
for the terminal requests in the same way. These indices
are unique where defined because each family is a clique.
For an integer $t\ge0$ write
\[
 D_t=\big|\{z:\ i_0(z),i_1(z)\text{ both exist and }
                         i_1(z)-i_0(z)>t\}\big| .
\]

\begin{lemma}[Necessary change of indices]\label{drift}
Every comparison in this example satisfies
\[
                 D_t\ge 1-3(H-1)-2Z-H(t+1)/c .
\]
Thus when $H+Z\le1+\gamma$, at least
$1-3\gamma-(1+\gamma)(t+1)/c$ units of addresses have
an increase in index exceeding $t$. This permits changes
in the order of both families.
\end{lemma}
\begin{proof}
Represent the portions of the two small families as in
Lemma~\ref{twofronts}. If all the portions served by one
rectangle have a common slot, use disjoint addresses for
both families there. Each family separately uses at least
$1-Z$ units, so at least $2-2Z-H$ units are used twice.

Consider an address $z$ used twice at which both indices
exist. Let $R$ be its $A$ rectangle and let $k$ be the
largest initial index meeting $R$ in positive width.
Ignore the finite set of endpoints. Every $A_i$ served
by $R$ has $i\ge k$, since any initial request with
larger index than $i$ is still present at $l_i$.
If the two rectangles at $z$ are different, disjointness
in time gives $i\le j$ for the portions $A_i,B_j$ there.
Hence $i_1(z)\ge j\ge k$. If they are the same, there
must exist some $A_{i'},B_{j'}$ there with $i'\le j'$.
Otherwise all families served there have a common slot,
contradicting the disjoint representation. Again
$i_1(z)\ge j'\ge k$.

Outside $D_t$ it follows that $k-t\le i_0(z)\le k$.
For this rectangle the corresponding length is at most
$(t+1)h$. All $A$ rectangles share a slot and each has
width at least $W$, so the total is at most
$H(t+1)h/W=H(t+1)/c$. In addition at most $2(H-1)$
units lack one of the indices. Thus
\[
          2-2Z-H\le D_t+H(t+1)/c+2(H-1).
\]
Rearrangement proves the bound.
\end{proof}

For instance, take $t=0$. At an address where neither
individual has moved the two indices agree. Thus the
sum of the heights of the individuals moved from their
original addresses must be at least $D_0$. With
$t=\lfloor c/2\rfloor$ the estimate also requires a change
of order $c$ in index on a positive fraction of addresses
for small $\gamma$. The cyclic shift of two blocks in
Lemma~\ref{twofronts} has this order of magnitude.

\section{Cutting the address line at selected endpoints}\label{sec:proj}

In this section we give a different search. It applies directly
to the original input, without constructing queues. We need
a bound on how many different positions of intermediate
heights use one address. Large requests may come and go
arbitrarily often, even during one tiny request. We will
also allow the bound to start afresh at certain time cuts.

Normalize the peak to one. In a packing, the \emph{address
depth} of a family is the maximum over addresses of the
number of \emph{distinct} address intervals of this family
containing that address. We ignore time in this count.
Identical address intervals count only once, even if they are
used many times. Requests containing the same address have
pairwise disjoint lifetimes. In particular, if $q$ slots
meet all lifetimes of the family, the address depth is at
most $q$ in every packing.

Fix an integer $q\ge1$. Use the following local parameters.
The function $\rho$ is the one in Appendix~\ref{sec:box}.
\begin{align*}
 b&=\varepsilon/(128(q+1)), & r&=\lceil q/b\rceil,
      & \eta&=b\rho(b)/4,\\
 U_*&=2+\lceil 1/\eta\rceil,
      & G&=\lceil 4U_* /(b\eta)\rceil,
      & C&=4q(2r+1),\\
 J&=\lceil 4q C^2/\eta\rceil, &
 N&=(2G+2qG C^q)(4J)^q, &
 \tau&=b^2\eta/(1000N^2).
\end{align*}
Use $h_0=\tau^{40}$ and $B=\tau^{18}$. A tiny request
has height at most $h_0$, a medium request has height in
$(h_0,\eta]$, and a large request has height above $\eta$.
Thus $q$ is specified before the classification.

\begin{theorem}[Bounded reuse in one range of heights]\label{projthm}
There is a deterministic algorithm with bit complexity
\[
              2^{(2qd)^{O(q)}}\LL^{O(1)}
\]
whose output has height at most $(1+\varepsilon)H$ whenever
a packing of height $H$ has the following property.
It is possible to set aside nonlarge requests of peak at
most $3b$ and partition the time horizon into consecutive
parts so that
\begin{enumerate}
\item every remaining nonlarge request lies in one part,
\item within each part the remaining medium requests have
address depth at most $q$ in the given packing.
\end{enumerate}
One part and no exceptions are allowed. The algorithm needs
neither this packing, the exceptions nor the partition.
For each fixed $q$ the bound is singly exponential in a
polynomial in $d$.
\end{theorem}

\begin{corollary}[A test on the original input]\label{projpivots}
The algorithm gives a $(1+\varepsilon)$-approximation if
$q$ slots meet all medium requests. More generally the
following polynomial test suffices, after computing the
parameters.
\begin{enumerate}
\item Cut at every boundary of consecutive slots where the
total height of nonlarge requests crossing that boundary
is at most $b$. Ignore all such crossing requests.
\item In each part, choose at most $q$ slots so that the
medium requests missed by them have peak at most $b$.
Accept if this is possible in every part.
\end{enumerate}
\end{corollary}
\begin{proof}
A request crosses a boundary if present on both sides.
At a slot in a part, any ignored request that is active
there crosses its left or right boundary. Their total
height is at most $2b$. The medium requests missed within
the parts add at most $b$. The chosen slots bound the
depth of the others in every optimum.

For the second test, add fictitious slots just before and
after a part. Put an arc from a slot $x$ to any later
slot $y$ when the remaining medium requests lying strictly
between $x$ and $y$ have peak at most $b$. Test for a path
from the first fictitious slot to the last with at most
$q$ internal vertices. Those vertices are the chosen slots.
Indeed every missed lifetime is wholly inside one of the
open gaps, which are disjoint. All tests are polynomial.
If $q$ slots meet all medium requests on the entire horizon,
restricting them to each part suffices after Step~1.
\end{proof}

For example, one set of medium requests may all contain
a slot near the beginning and another set a slot near the
end. The orders of departure from the first set and arrival
in the second, the heights and the two sets of addresses
can all differ. Taking $q=2$ permits any number of large
and tiny requests between, during or across these two sets.

\subsection{The algorithm}

Use Section~\ref{boxalgo} at the value of $\tau$ above to replace
all tiny requests by boxes of nominal height $B$. For this
step insert one intermediate slot between every two consecutive
original slots, extending a lifetime through it exactly when
it contains both adjacent slots. This does not change any
intersection or the peak and does not require the partition. Keep every
medium and large request individually. Round all these object
heights up to multiples of $b h_0$ and use the exact integer
sweep of Theorem~\ref{batchmain}. Restore the true object heights
and dilate the packing by $1+\tau$ to insert the internal packings
of the boxes.

Also pack all large requests by interval coloring with unit
rows and the nonlarge requests separately by the small-request
algorithm of Appendix~\ref{sec:box}. At most $\lceil1/\eta\rceil$
rows and height $1+b$ suffice, by the peak bound and
$\eta\le\rho(b)$. Retain the better packing and restore units.
This second option settles all comparisons with $H>U_*$.
\subsection{How far can a cut propagate?}

A vertical cut at the end of one address interval may cut
another interval in its interior. To protect that interval
we would then introduce both of its ends as further cuts.
We show that this process, stopped after $r$ rounds, reaches
few intervals even if one of the starting intervals contains
a very large number of shorter ones.

For a finite family of positive-length half-open intervals on
the address line draw an arc from $I$ to $J$ if an endpoint of
$I$ lies strictly inside $J$. A directed distance counts arcs.
We use one interval per distinct position. When we set
aside or fix an interval we do so for every request at
that position within the part. At any slot at most one
such request is active.

\begin{lemma}[Counting pieces by their depth]\label{propag}
In a family of depth at most $q$ choose $m\le q/\eta$
starting intervals. Suppose every interval is reachable
from one of them by at most $r$ arcs. Cut the line at all
endpoints, ignoring pieces of zero width. For each
$1\le j\le q$ at most $J^j$ pieces have positive depth
at most $j$.
\end{lemma}
\begin{proof}
\emph{Step 1. Cover the union by short paths.}
For a given start take the intervals it reaches within $r$
arcs. Choose from them an interval with smallest left endpoint
and one with largest right endpoint. Choose paths of length
at most $r$ from this start to these two intervals. Together
they use at most $2r+1$ vertices. Their union on the address
line is an interval because consecutive intervals overlap and
the paths have a common start. It covers the whole set
reached from this start. Doing this for all starts gives a
cover of the union by at most $m(2r+1)$ intervals.

\emph{Step 2. Repeat on the remaining intervals.}
Remove the covering intervals. Every remaining interval
was reached by a path of length at most $r$ from a removed
start. Consider the last exit of this path from the removed
set. The first interval after this exit can serve as a new
start. Since at most $q$ intervals can contain an endpoint
in their interiors, each removed interval has outdegree at
most $2q$. We therefore have at most $2qm(2r+1)$ new starts
and the rest of each path is still present. We can repeat
Step~1 with these starts.

After $i$ rounds at most $m C^i$ intervals have been removed.
Indeed round $t$ uses at most
$m(2r+1)(2q(2r+1))^{t-1}$ intervals, and the sum through
$i$ is at most $m C^i$. Every point still covered after
$i$ rounds has lost at least $i$ covering intervals.

\emph{Step 3. Count only the endpoints needed for shallow pieces.}
After $j+1$ rounds consider the partition by the endpoints
removed so far. If a surviving interval meets the interior
of a piece in positive length, at some point in it at least
$j+1$ removed intervals were present. Their coverage is
constant on this piece. Thus no further subdivision there
can yield depth at most $j$. All positive pieces of depth
at most $j$ in the final partition are already present.
Their number is at most
\[
             1+2m C^{j+1}\le J^j ,
\]
using $m\le q/\eta$ and $j\ge1$.
\end{proof}

\subsection{Dividing the given packing}

\begin{proof}[Proof of Theorem~\ref{projthm}]
\emph{Step 1. Protect all large requests on a common grid.}
Assume $1\le H\le U_*$. Remove the exceptions in the
hypothesis for the moment. Stretch the packing by $1+b$ in
address to height $H'=(1+b)H$. Divide it into $G$ cells
of width $H'/G\le b\eta/2$. For a large request reserve
the interval obtained by rounding its stretched bottom
up to a cell boundary and its original height up to a
multiple of the cell width. These two roundings together
cost at most $b\eta$, so the reservation fits in the
stretched interval. Keep the medium and tiny requests at
their stretched bottoms with their original heights.
The depth bound remains valid since the new intervals
are contained in the dilated ones, with identical positions
still identical. Use the same large reservations for every
part, including those crossed by a large request.

\emph{Step 2. Make the first cuts within a time part.}
In the graph of medium positions of this part start with all
positions containing an internal grid boundary strictly
inside. Their number is at most $qG$. The sum of widths of
all distinct medium positions is at most $qH'$ by integrating
the depth. Among distances $1,\ldots,r$ from the set of starts
choose a layer whose sum of widths is at most $qH'/r\le bH'$.
If there are no starts use an empty layer. Set this layer
aside and fix all positions at smaller distance. A path
of shortest length to a fixed position uses only fixed
positions. By the covering argument of Lemma~\ref{propag}
with $m\le qG$, there are at most $qG C^q$ fixed positions.
Indeed after $q$ removals no point can still be covered.
The count $m C^q$ in that argument holds for any $m$.

Cut at the grid boundaries and the ends of the fixed
positions. There are at most $G+2qG C^q$ pieces.
Each remaining medium position lies in a single piece.
Otherwise it contains either a grid boundary or an endpoint
of a fixed interval strictly inside, so would be a start
or would have distance at most that of the set-aside layer.
Make one recursive call on each piece, dividing the tiny
requests by intersection with the pieces. Charge only the
peak of the set-aside requests, bounded by the sum of widths
of their distinct positions.

\emph{Step 3. Describe the data of a call.}
A call has one address interval of width $w$. It receives
medium requests contained in that interval, together
with the portions of the original tiny requests there.
A portion is simply the intersection of an address interval
with the range passed to the call. It retains the full
lifetime. The first calls are those of Step~2.
A fixed position or a large reservation either covers
the whole interval of a descendant of the call where it was fixed or misses
its interior.
We exclude from the descendant all times occupied by such
covering requests. Every request or positive portion passed
to a call avoids these excluded times, by the feasibility
of the original placement.

If $w<b/N$, keep the medium requests as they are relative
to the interval and send all the tiny portions to overflow.
Otherwise proceed as follows, even if there are no medium
requests left.

\emph{Step 4. Choose the fixed intervals and the exceptions.}
Use the graph of Lemma~\ref{propag} on the medium requests
of this call. Start at all those of height at least $\eta w$.
The sum of widths of distinct medium positions is at most $qw$, by integrating
the depth. Thus there are at most $q/\eta$ starting vertices.

Use shortest distances from the set of starts. Among distances
$1,\ldots,r$ there is a distance $l$ at which the sum of
widths of distinct positions is at most $qw/r\le bw$. Indeed the layers are
disjoint. An empty layer is allowed. Set aside the requests
at distance $l$. Fix the medium requests at distances
less than $l$, including all starts. All other medium
requests have height less than $\eta w$. None of them has
an endpoint of a fixed interval strictly inside its own
address interval. Otherwise a single further arc would
give distance at most $l$.

\emph{Step 5. Divide the interval and decrease the depth.}
Cut at the ends of the fixed intervals. In each positive-width piece
every fixed interval either covers the whole piece or is
disjoint from it. Every remaining medium request lies
entirely in one piece by Step~4. Divide the tiny portions
at these cuts.

For each piece covered by at least one fixed interval make
a child call with the remaining requests and portions in
it. At every address in that child at least one medium
interval has been fixed. The depth of the remaining family
has thus dropped by at least one. The other pieces, of
total width $U$, are collected together in one destination
for this call. At every slot the total height sent there
is at most $U$. Its medium requests all have height
less than $\eta w$. The destination is allowed at all times
except those excluded on entry to the call. When there
are no starts we have $U=w$ and no children.

There are at most $q+1$ levels of calls. To count the calls,
notice that shortest paths to the fixed intervals stay within
the fixed set, as all preceding distances are smaller.
Apply Lemma~\ref{propag} to this set. There are at most
$J^j$ children covered by exactly $j$ fixed intervals. In
each the depth bound drops by at least $j$. Thus if the
incoming depth bound is $k$, the total number of calls
including this call is at most $(4J)^k$. The base case
$k=0$ has no children, and for $k\ge1$ the induction uses
\[
       1+\sum_{j=1}^k J^j (4J)^{k-j}
       \le 1+(4J)^k/3\le (4J)^k .
\]
Summing over the first pieces of Step~2 gives fewer than
$N$ calls per time part. At a fixed level in one part
the widths sum to at most $H'$. Hence the peak set aside
by Steps~2 and~4 is at most $(q+2)bH'$. Here again each
distinct position contributes at most once at a slot. The tiny portions sent to overflow
in the stopping calls have peak at most $N(b/N)=b$.

\emph{Step 6. Reuse the destinations in different time parts.}
In each part number its destinations of Step~5 injectively
from $1$ to $N$. The same number may represent different
pieces in different parts. For each number take the union
of its allowed slots, restricted to the respective parts.
Add one overflow destination available everywhere, including
for all tiny exceptions from the theorem. To prevent a box
from changing its position at a boundary, use the intermediate slots
already inserted by the algorithm. Forbid ordinary destinations in the
inserted slots between parts. Inside a part a destination
is allowed in an inserted slot only if allowed at both
adjacent original slots.

All assigned portions respect these restrictions. Every
ordinary portion belongs to one part, and any excluded
ancestor slot would already have precluded that portion.
At an intermediate slot each contributing request is active
on both sides, so all previous peak bounds still hold.
The numbered destinations and overflow give at most $2N$
destinations with allowed sets. The portions give a fractional
assignment of the tiny requests, constant throughout each
lifetime. Lemma~\ref{compress} gives a fractional assignment
of the nominal boxes with the same restrictions. Round it
by the denominator halving of Section~\ref{round}. At every
slot the increase in load per destination is at most
\[
       20N\tau+(1+2N)B\le 24N\tau\le b^2/N.
\]
No box assigned outside overflow can cross between parts. Thus a destination of Step~5 has load at most $U+bw$,
including its medium requests, because $w\ge b/N$.
All the boxes and medium requests there have height
at most $\eta w$, since $B\le\eta b/N$.
Put $A=U+bw$. Then $\eta w\le\rho(b)A$. The small-request
algorithm of Appendix~\ref{sec:box} packs the entire
destination in height $(1+b)A$. As usual we may pad the
peak to $A$ at a separate time. Its placements are used
only at allowed slots.

Combine the medium exceptions of the theorem, the requests
set aside in Steps~2 and~4 and all overflow boxes. The original
tiny exceptions contributed to the fractional overflow
bound before boxing. We add the increase for this destination
only once. The peak is
bounded by
\[
  3b+(q+2)bH'+b+b^2/N\le(q+7)bH'.
\]
The maximum height is at most $\eta$, so the same algorithm
packs them in a separate strip of height $(1+b)(q+7)bH'$.

\emph{Step 7. Keep every fixed request contiguous.}
We must justify that collecting the uncovered pieces does
not split any fixed request. At a call arrange the covered
pieces next to one another in their original order, followed
by the one destination of Step~5. No fixed interval crosses
an uncovered piece. The pieces covered by each fixed interval
are consequently still consecutive.

More precisely, if the depth bound on entry is $j$, the call
can be placed in width $(1+3b)^{j+1}w$. A stopping call needs
only $w$. For a nonstopping call give each covered piece of
width $w'$ an interval of width $(1+3b)^j w'$. The induction
hypothesis suffices for its child, and if $j=0$ there is no
covered piece. Each fixed request uses its original height
at the bottom of the enlarged interval formed by its pieces.
During its lifetime none of these pieces is used by a child,
by the excluded times. Concurrent fixed requests use disjoint
sets of pieces. Adding the one destination gives total width
at most
\[
 (1+3b)^j(w-U)+(1+b)(U+bw)
 \le (1+3b)^j\big(w+bU+(1+b)bw\big)
 \le (1+3b)^{j+1} w .
\]
The induction preserves all inherited exclusions because
every placement respects its allowed times. The exception
strip is separate and needs no exclusions.

In every time part give each initial piece of Step~2 its
width multiplied by $(1+3b)^{q+1}$, in the original order.
This contains the recursive packing of the piece. Fixed
medium positions from Step~2 use their enlarged consecutive
pieces in the same manner as in a call. The grid boundaries
have identical enlarged coordinates in all parts, even
when the additional cuts differ. Thus the enlarged large
reservations have identical positions in every part. Each
large request uses one fixed bottom throughout its lifetime.
Only boxes in overflow can cross a separator. At an intermediate slot
between parts only large reservations and the separate strip
can be needed.

\emph{Step 8. Bound the ratio and the time.}
The nominal instance has a packing in height at most
\[
         H'\big((1+3b)^{q+1}+(1+b)(q+7)b\big).
\]
Rounding to the grid costs a factor at most $1+b$, as all
objects have height at least $h_0$. Dilation and flooring
the bottoms in grid units preserve every separation.
Inserting the original requests costs at most $1+\tau$.
For $x=(q+1)b=\varepsilon/128$, use
$(1+3b)^{q+1}\le e^{3x}\le1+6x$,
$(1+b)(q+7)b\le8x$ and $(1+b)^2(1+\tau)\le1+5x$.
Thus the total factor is at most
$(1+14x)(1+5x)\le1+\varepsilon$.

Finally $1/b,1/\eta,r$ are polynomial in $2qd$, and
$N,1/h_0\le (2qd)^{O(q)}$. At a slot at most $2/h_0$
objects are active, by the pointwise nominal bound of
Lemma~\ref{compress} including the unchanged requests.
Coloring their lifetimes and reserving the largest rounded
height on each color gives a grid bound polynomial in
$1/(b h_0)$. Trying integer heights and storing the active
bottoms therefore takes the stated time. Boxing, expansion
and all grid arithmetic fit the same bit bound. The choices
of cuts and destinations serve only to prove the existence
of a placement for the nominal instance.
\end{proof}

\section{Joining equal pairs in one queue}\label{sec:pair}

We give a second way to approach the unrestricted question.
It does not require the address depth or the two-slot condition.
It also gives a computable lower bound for use with the
faster search. This section distinguishes an unconditional
reduction from the estimate that would complete it.

Consider a packing problem with positive rational heights.
Fix $R\ge1$ and suppose every height is at least $1/R$.
A designated list consists of pairs of requests of height
one. Both members of a pair have the same lifetime. Taking
one lifetime from each pair in the given order, the starts
are nondecreasing and the ends are nondecreasing. The other requests need only satisfy the stated lower
bound on height. Write $K$ for the peak, $P_0$ for the optimum and
$P_1$ for the optimum after replacing each designated pair
by one request of height two. The peak is unchanged. We have
$P_0\le P_1$ by splitting contiguous placements.

\paragraph{The question about pairs.}
Do there exist absolute constants $c>0$, $m\ge0$ and $0<\delta\le1$
such that for every such instance
\begin{equation}\label{pairtarget}
                        P_1-P_0\le c R^m K^{1-\delta}\,?
\end{equation}
All addresses may change. It would be enough to prove the
inequality for all sufficiently large $K$, since the increase
is at most $K+1$ by placing the joined requests separately
using interval coloring. The question concerns the value of
an optimum. No algorithm finding the rearrangement is needed.

\begin{theorem}[Reduction to one queue of equal pairs]\label{pairthm}
An affirmative answer to \eqref{pairtarget} implies a
deterministic $(1+\varepsilon)$-approximation for unrestricted
offline dynamic storage allocation in
$2^{\operatorname{poly}(d)}\LL^{O(1)}$ bit operations.
It is enough to allow an
additional polynomial factor in the number of queues when
the other requests are also partitioned into queues.
\end{theorem}

We first prove a comparison that works for every input.
It produces an upper bound and a lower bound using two exact
integer sweeps. We will then pass between the two instances
by joining equal pairs in one queue at a time.

\subsection{Two integer instances of the same peak}

Use Theorem~\ref{queue} at accuracy $\varepsilon/4$, normalize
its output to peak one and put $a=\varepsilon/128$.
Let $H_*$ denote the normalized optimum, and let $Q$ denote
the number of queues. Choose any integer $M\ge4/a$ and use
$W,B,u,V$ of Section~\ref{batches}. Set
\[
  g=au,\qquad T=2W/a,\qquad
  \lambda=u/2,\qquad
  l=\left\lceil\log_2\frac{4W}{a\lambda}\right\rceil .
\]

In particular $\lambda<u$, $T\le1/2$ and
$l=O(\log(2Q/a))$ is independent of $M$.

\paragraph{The upper instance.}
Use the objects of Theorem~\ref{batchmain}. The objects of
a small queue are its consecutive batches of nominal height
$V$ with their hulls. The other objects are the individual
requests with heights above $u$. Mark all batches and all
individual requests with original height at most $T$.
Round each nominal object height up to the nearest multiple
of $g$. Here the nominal height of an individual request
is its original normalized height. Let $U$ be the exact
optimum of this instance in normalized units. A solution
of value $U$ gives a packing of the queue instance by
expansion, so $H_*\le U$.

\paragraph{The lower instance.}
For each marked queue of rounded height $h$, take the least
integer $k\ge0$ such that $h/2^k\le\lambda$.
Replace each of its objects by $2^k$ copies of height
$h/2^k$, with the same lifetime, consecutive in queue
order. We have $k\le l$ since $h\le(1+a)T\le 4W/a$.
Leave every unmarked queue unchanged. Write $D_0$ for
the exact optimum of this instance. Its peak $P$ is
the same as in the upper instance and satisfies
$1\le P\le2$. The lower inequality follows by expanding
the upper objects, which cover the original load at each
slot. The upper inequality was proved in the count of
states in Theorem~\ref{batchmain}, before an extra rounding
factor of at most $1+a$ applied to the bound
$(1+a)(1+3QV)$.

\begin{lemma}[Bounds computed without the optimum]\label{pairlower}
For every $M\ge4/a$ we have
\[
                \frac{D_0}{1+10a}\le H_*\le U.
\]
Both optima and placements can be found in
$2^{\operatorname{poly}(M,Q,1/a)}\LL^{O(1)}$ bit operations.
\end{lemma}
\begin{proof}
\emph{Step 1. Place the unmarked queues.}
Dilate an optimum of the queue instance by $1+a$ in
address, giving each request its dilated interval as an
envelope. Round the height of the strip upwards to a
multiple of $W$. Write $H'$ for this height, so
$H'\le(1+a)H_*+W$. Use cells of width $W$.
For each unmarked request round its dilated bottom up to
a cell boundary. Reserve a whole number of cells by
rounding its original height up to a multiple of $W$.
These two roundings together cost at most $2W\le ah_i$.
The reservation therefore lies in the envelope. We will
dilate the reservation further in Step~4 to accommodate
the rounding to $g$.

\emph{Step 2. Split the marked load fractionally.}
In each cell take the maximal intervals of slots free of
the reservations of Step~1. Each such interval in that
cell gives a rectangle. Take each original request of
height at most $T$ at the bottom of its envelope with
its true height. Split it by the cells it meets. Each
positive portion lies in one rectangle throughout its
lifetime because the reservations use whole cells.
Their simultaneous load in any one rectangle is at most
$W$. There are at most $N=H'/W$ rectangles active at a slot.

Only the queues of height at most $u$ were batched.
Combine their portions and redirect to overflow whenever
the hull is too long, exactly as in Step~1 of the proof
of Theorem~\ref{batchmain}. Include any padding of the
last batch. In each such queue, writing $v$ for its full
batch height before replacing it by $V$, absent members
and padding add at most $3v$ at a slot. At most two
batches with contained members can lose their use of
one active rectangle. Thus the increase per rectangle
is at most $3v$ and the overflow is at most $(3+2N)v$.
The individual marked requests keep their original
assignments. Changing $v$ to $V$ costs a factor at most
$1+a$. The rounding to $g$ costs at most another $1+a$.
Applying these factors also to the unchanged portions
as an upper bound, the loads are at most
\[
        (1+a)^2(W+3QV),\qquad (1+a)^2(3+2N)QV
\]
per rectangle and in overflow, respectively.

\emph{Step 3. Give each copy one destination.}
Each copy uses the same fractions as its parent. Apply
Lemma~\ref{batchprefix} separately to the list of copies
of each marked queue. The list still has nondecreasing
starts and ends. The load increase per destination is
at most $2Q\lambda$, since active copies form a difference
of two prefixes and each copy has height at most $\lambda$.
Using $QV\le aW/32$, $2Q\lambda\le aW/32$,
$H'\le(1+2a)H_*$ and $W\le H_*$ gives
\begin{align*}
 (1+a)^2(W+3QV)+2Q\lambda &\le (1+4a)W,\\
 (1+a)^2(3+2N)QV+2Q\lambda &\le aH_* .
\end{align*}

\emph{Step 4. Pack the copies and round the coordinates.}
Within a rectangle the copies from each queue are still
a queue, now of height at most $\lambda=u/2$. Group them
again in their order, with the same parameters $B$ and $V$.
Their hulls stay inside the rectangle. As in the original
batching step, at most two batches per queue can have
absent members at a slot, and at most one has padding.
The new peak in the rectangle is therefore at most
\[
             (1+a)\big((1+4a)W+3QV\big)\le(1+6a)W .
\]
In overflow the same argument gives at most
$(1+a)(aH_*+3QV)\le2aH_*$. Within each destination use
interval coloring for these equal-height batches and then
stack their copies. To color, process starts in order,
reusing a row as soon as its last batch ends. A new row
is necessary only when all earlier rows are occupied, so
the height equals the peak of the equal batches. These auxiliary batches are needed
only to prove the bound on $D_0$. A further dilation of
the cells by $1+6a$ suffices. This also accommodates each
unmarked height rounded up to grid $g$, since that height
is at most $1+a$ times its original height. We obtain
\[
 D_0\le (1+6a)((1+a)H_*+W)+2aH_*
       \le(1+10a)H_* ,
\]
using $W\le aH_*/4$.

All heights of both instances are multiples of
$g/2^l$. Taking floors of the bottoms in these units
preserves feasibility. The inverse unit is polynomial
in $M,Q,1/a$. Since the peak is at most two, the exact
sweeps and reconstruction have the claimed bit complexity.
\end{proof}

\subsection{The successive pairs and an explicit alternative}

Starting from the lower instance, repeatedly take a marked
queue whose copies currently have the smallest height $x$
among all queues still needing joins. For every object
of that queue pair successive copies of the object and
join each pair. The operation doubles the common height
and halves the multiplicity. There are at most $Ql$ steps. The new
queue after a step still has both endpoint orders.

\begin{proof}[Proof of Theorem~\ref{pairthm}]
At a step rescale by dividing heights by $x$. The selected
queue now consists of the designated unit pairs, and the
peak is $K=P/x$. Before rescaling the heights of unmarked
queues and completed queues are at least $u$, and unfinished
queues have height at least $x$. Since $x\le(1+a)T/2\le T$,
we may use
\[
                  R=T/u=128Q/a^3,\qquad K\ge1/T=aM/2 .
\]
The factor $R$ matters. A completed queue can be shorter
than the pair members of a later step.

Multiplying \eqref{pairtarget} back by $x$ bounds the increase
in the normalized optimum at one step by
\[
          cx R^m K^{1-\delta}
        = cP R^m K^{-\delta}
        \le 2cR^m(2/(aM))^\delta .
\]
Choose an integer $M\ge4/a$ large enough that
\[
                 2cQlR^m(2/(aM))^\delta\le a .
\]
This is possible with $M$ polynomial in $d$, since $Q$ is
polynomial in $d$ and $l,R$ do not depend on $M$. The same
holds if a further polynomial factor in $Q$ is present.
Adding the increases gives
\[
               U\le D_0+a\le(1+11a)H_* ,
\]
where $H_*\ge1$ and Lemma~\ref{pairlower} were used.
The approximation transfer is at most
$(1+\varepsilon/4)(1+11a)\le1+\varepsilon$. The time bound
follows from Lemma~\ref{pairlower} and the queue reduction.
\end{proof}

\begin{corollary}[An instance certificate or a single costly join]
\label{paircert}
For any $M\ge4/a$, the factor certified on the original input
is at most
\[
                 (1+\varepsilon/4)(1+10a) U/D_0 .
\]
If $U\le(1+a)D_0$ this is at most $1+\varepsilon$.
Otherwise one can exhibit a single queue of pairs satisfying
\[
       \frac{P_1-P_0}{K}>\frac{a}{Ql},\qquad
       aM/2\le K\le4/\lambda,\qquad R=128Q/a^3 ,
\]
with both optimum values obtained by exact sweeps in the
time bound of Lemma~\ref{pairlower}.
\end{corollary}
\begin{proof}
The first claim follows from the two bounds and the queue
transfer. For the other claim, $U-D_0>aD_0\ge aP$.
One step increases the normalized optimum by more than
$aP/(Ql)$. Divide by $P$ and rescale to get the stated
ratio. All copy heights are above $\lambda/2$, so
$K=P/x\le4/\lambda$. All intermediate instances use the
same integer grid as the two sweeps. One can try every
step. Alternatively bisect the list of steps, retaining
a half whose average increase per step is at least the
current average, using the exact optimum at the midpoint.
This requires at most $\lceil\log_2(Ql)\rceil$ further
sweeps.
\end{proof}

\subsection{An alternative using only integer heights}

One may use a different local question in place of
\eqref{pairtarget}. All heights are positive integers.
For one integer $r\ge2$ the designated pairs consist of
requests of heights one and $r-1$ with identical lifetime,
and the lifetimes of the pairs form a queue. Join each
pair to make a request of height $r$. Write $K$ for the
integer peak before and after the operation.

\begin{corollary}[Adding one unit at a time]\label{unitjoin}
The conclusion of Theorem~\ref{pairthm} also follows if
the increase of the optimum in this integer operation is at
most $c r^m K^{1-\delta}$ for some absolute constants
$c>0$, $m\ge0$, $0<\delta\le1$.
\end{corollary}
\begin{proof}
Use common unit $z=g/2^l$. Split every marked object of
the upper instance entirely into units of size $z$.
This refines the lower instance, so its optimum in the
normalized units is at most $D_0$. An object of a marked
queue has at most
\[
            S=\left\lceil (1+a)T/z\right\rceil
\]
units. This is polynomial in $Q$ and $1/a$, independently
of $M$, since $T/g=128Q/a^4$ and $2^l$ is polynomial in
these parameters.

Restore the objects of each marked queue, increasing the
length of one block for each object by one unit per step
and using one of its remaining units. This takes at most
$QS$ steps. In integer units the peak is $K=P/z$.
Each step costs at most $c z S^m K^{1-\delta}$ in normalized
units, so the total increase is at most
\[
              2c Q S^{m+1} z^\delta.
\]
Here $P\le2$ and $K\ge1/z$. Since $z\le1/M$, a polynomial
choice of $M$ again makes this at most $a$. The remainder
of the proof of Theorem~\ref{pairthm} applies.
\end{proof}

For $r=2$ the integer operation is joining two unit requests.
A proof for $r=2$ alone would not justify the successive
steps with $r>2$. In contrast, \eqref{pairtarget} joins
equal requests at every step but allows other requests to
be shorter.

\subsection{An unconditional estimate for joining requests}\label{joinlog}

The grid construction in the first part of the paper gives
a quantitative bound for the same operation. In this direction
we do not need either endpoint order. We retain the notation
$P_0,P_1,K$ of the joining question.

\begin{theorem}[Joining requests with identical lifetimes]\label{joinupper}
In any given instance of peak $K$ take disjoint groups of
requests, with the same lifetime within each group. Replace
each group by one request of height equal to its total height.
Let $s$ be an upper bound on each group height, $0<s\le K$.
Then
\[
 0\le P_1-P_0\le
 O\!\left(K\,\frac{\log\log(4+K/s)}{\log(2+K/s)}\right).
\]
The constant is absolute. The groups need not have the same
size or height.
\end{theorem}
\begin{proof}
\emph{Step 1. Compare at a fixed accuracy.}
Use accuracy $1/m$ with integer $m\ge1$ in the general
scheme of Section~\ref{alg}. Let $h_0(m)$ be its tiny
threshold, not that of the address-cut construction.
There is an absolute $A\ge1$ with
$h_0(m)\ge2^{-Am\log(2m)}$, by the parameter bounds
in Section~\ref{alg}.

Suppose $s/K\le h_0(m)$. Consider the comparison for the
unjoined instance at the first trial with $H\ge P_0$.
Its normalizing factor $T_0$ is at least $K$, so each
group, even after joining, has total trial height at most
$h_0(m)$. In particular every member is tiny. Use the
comparison through the restoration of the long requests in
Lemma~\ref{lem:seats}. At this point every tiny request has
fractions to cells and overflow fixed for its lifetime.
No explicit placement of a tiny request is needed.

Within a group add the amounts at each destination. This
gives a fractional assignment of the joined request with
exactly the old loads. Every destination receiving a positive
amount is allowed for the entire common lifetime. All other
placements remain unchanged. Now apply Lemma~\ref{compress}
\emph{after} joining and round as in Section~\ref{round}.
The nominal boxes may differ from the unjoined ones, but
the proof uses only their load estimate and eligibility.
The joined family has the same peak as before. Thus the
height calculation at this trial gives
$P_1\le (1+1/m)P_0$. The tiny threshold and the trial
height here refer to the unjoined comparison. No assumption
about an optimal joined packing was used.

\emph{Step 2. Choose the accuracy.}
For $X=K/s$ sufficiently large take
\[
        m=\left\lfloor\frac{\log X}
                    {4A\log\log X}\right\rfloor.
\]
Then $\log(2m)\le2\log\log X$ and
$Am\log(2m)\le\log X$, so Step~1 applies.
There is an absolute upper bound on $P_0/K$ and $P_1/K$.
Indeed, for either instance pack heights at most $\rho(1)K$
within $2K$ by the appendix with padding if necessary.
At most $1/\rho(1)$ larger requests are simultaneous, so
interval coloring with rows of height $K$ suffices for them.
Consequently $P_1-P_0\le O(K/m)$, proving the displayed
estimate for large $X$. The same absolute bound on $P_1/K$
handles bounded $X$ by increasing the constant. Splitting
a joined placement gives $P_0\le P_1$.
\end{proof}

For equal unit pairs this gives an additive bound of order
$K\log\log(4+K)/\log(2+K)$. The proof loses the logarithm
because a group must be tiny on the finest grid. The
power saving in \eqref{pairtarget} is not proved here.

\paragraph{A join can increase the optimum.}
The following instance uses integer heights one and two.
The two units of $A$ have the same lifetime. The table
gives an unjoined placement of height four.
\begin{center}
\begin{tabular}{c|ccccccccc}
Request & $A$ & $B$ & $C$ & $D$ & $E$ & $F$ & $G$ & $H$ & $I$\\
\hline
First time &0&0&1&1&2&3&5&6&8\\
End time &1&2&5&6&6&8&7&9&10\\
Height & $1+1$&2&1&1&1&1&1&2&2\\
Bottom & $0,3$&1&3&0&1&2&3&0&2
\end{tabular}
\end{center}
The peak is four. Suppose $A$ is joined and height four
still suffices. By integrality we can take integral bottoms.
At time zero $A,B$ must occupy the two halves. At time one
$C,D$ take the half of $A$. At time three $E,F$ occupy the
half of $B$. At time five $G$ must take the place of $C$.
At time six $H$ needs the places of $D,E$, one from each
half, so it must occupy the middle two units. At time eight
$I$ would need the two nonconsecutive outside units, which
is impossible. Height five suffices by keeping every other
request in the table and placing the joined $A$ at bottom
three. Thus one join increases the optimum by exactly one.

\subsection{Joining by selecting alternating rows}\label{altrows}

We give a different estimate for integral heights. It uses
the number of independent conditions imposed by the lifetime
groups. Its dependence on this number is additive and it can
give a power saving even when there are many pairs. We allow
the requests outside the pairs to have different heights.

Fix an integral placement of height $H$ before joining.
Include all requests in the orientation from lower to
higher on simultaneous pairs. Let $p$ be the greatest
number of nondesignated odd-height requests on a path,
counting no designated unit. Make the other heights even
by Step~1 below, without moving a request further than
specified there. In this resulting placement number the
unit rows from zero in increasing order.
For each distinct lifetime $I$ in the list of designated
pairs form a vector $v_I$ of length $H+p$, padding the
height to $H+p$ if necessary. Its coordinate at $j$ is one if a
designated unit request of lifetime $I$ uses row $j$ and
zero otherwise. The positive coordinates count the units
with this lifetime exactly, since they are simultaneous.
Let $m$ be the real rank of these vectors. In particular
$m$ is at most the number of distinct designated lifetimes.
The order of these lifetimes need not be a queue.

\begin{theorem}[Alternating rows]\label{altjoin}
The joined instance admits a placement of height at most
\[
                             H+p+m+1 .
\]
When every other height is even the term $p$ vanishes.
If every odd height outside the pairs is at least $u$,
we can use $p\le H/u$.
\end{theorem}

For example, for even remaining heights and at most
$\sqrt K$ distinct designated lifetimes, joining all the
pairs increases the optimum by at most $\sqrt K+1$.
This conclusion uses an integral optimum, which exists by
flooring. The bound also applies when the number of lifetimes
is larger and their row vectors have small rank.

\begin{proof}
\emph{Step 1. First make the other heights even.}
For this step include all requests in the orientation by
address. Increase each odd height outside the designated
pairs by one. Move each bottom upwards by the largest
number of such increases strictly before its vertex on
a path ending there. Appending an arc shows that all
separations are preserved. This is why the paths defining $p$ can also pass
through designated units, which contribute zero. The highest top is at most $H+p$.
The sum of heights on a path was at most $H$, so the bound
$H/u$ follows when it applies. For the next steps we use
the row vectors of this new placement.

\emph{Step 2. Balance the locations of each lifetime.}
Write $h=H+p$ for the current integral strip height. Take a
basis of the row vectors and form one function $f$ for
each basis vector $v$, with value $(-1)^j v(j)$ on
$[j,j+1)$. By the sign division theorem of Hobby and
Rice~\cite{hr} there is a function $s$ taking values
$+1,-1$, constant between at most $m$ cuts of $[0,h)$,
for which $\int_0^h f s=0$ for every basis function.

For completeness, the short argument of Pinkus~\cite{pinkus}
uses the standard Borsuk--Ulam theorem in the form that a
continuous odd map from the unit sphere in $\mathbb R^{m+1}$
to $\mathbb R^m$ has a zero. For a point $x$ on this sphere
make consecutive intervals of lengths $h x_i^2$ and give
them the signs of $x_i$, ignoring zero lengths. The vector
of signed integrals is odd and continuous. Indeed, interval
endpoints vary continuously and a term whose sign can
change has length tending to zero. At a zero of the map
the required equations hold. For $m=0$ take a constant sign.

By linearity, for every designated lifetime $I$,
\[
  \sum_{j=0}^{h-1}v_I(j)\,
       \frac{1+(-1)^j\int_j^{j+1}s(y)\,dy}{2}
     =\frac12\sum_{j=0}^{h-1}v_I(j).
\]
Select row $j$ if its coefficient on the left is positive.
Thus at least half the designated units of every lifetime
lie in selected rows.

\emph{Step 3. Count departures from alternation.}
For each row there exists a point of its interior, away
from cuts, where $(-1)^j s$ is $+1$ for a selected row
and $-1$ otherwise. Read these points in their address
order. Whenever the selection bits of two successive
rows are equal, the signs at their points must differ.
Consequently the number of adjacent equal bits is at most
$m$.

Let $n_{11}$ and $n_{00}$ count adjacent pairs of ones
and of zeros, respectively, and write $b_j$ for the
selection bits. Change the second zero of every original
$00$ pair into a one, including for overlapping pairs.
Every two consecutive rows now include a selected row.
If $N$ rows were originally selected the new count is
$N+n_{00}$. Summing $b_j+b_{j+1}-1$ over consecutive
indices yields
\[
     2N-h=n_{11}-n_{00}+b_0+b_{h-1}-1 .
\]
It follows that
\[
        2(N+n_{00})\le h+n_{11}+n_{00}+1\le h+m+1 .
\]

\emph{Step 4. Use the selected rows.}
Replace each selected row by two consecutive unit rows
and erase the other rows, preserving order. Every interval
of even integral length retains at least its length, by
partitioning it into consecutive pairs of rows. Place each
nondesignated request at the bottom of its image using its
original height. For each designated lifetime choose as
many selected occurrences as there are pairs and put
one joined request in each doubled row. There are enough
by Step~2. Images of disjoint intervals are disjoint, up to
empty images, and all chosen images have sufficient length.
This proves the assertion.
\end{proof}
\subsection{How much one queue can cost}\label{joinlower}

We first give an explicit family using only heights one, two
and three. Its load is constant. The important feature is that
the filling requests persist across several slots. Thus an
adjacency forced at an extreme slot still constrains the
placement at intermediate slots.

\begin{theorem}[Persistent pairs and triples]\label{gridpairs}
Let $b$ be a positive even integer and $a$ a positive multiple
of three. There is an instance with $K=ab$ and $a+b+1$ slots
such that joining one queue of shortest unit pairs gives
\[
             P_0=K,\qquad
             P_1-P_0\ge \frac{ab}{3(a+b)} .
\]
The only other heights are one and three. The central units
can be partitioned into $\min\{a,b\}$ queues, and all triples
form one more queue. In particular $a=b=q$ with $6\mid q$
gives $P_1-P_0\ge\sqrt K/6$.
\end{theorem}
\begin{proof}
\emph{Step 1. Exchange pairs for rows and columns for triples.}
Number the unit time slots from $0$ to $a+b$. Introduce
one central unit request $C_{ij}$ for each cell of an
$a$ by $b$ array, with lifetime
\[
                   [i,a+j),\qquad
              1\le i\le a,\quad 1\le j\le b .
\]
Each row arrives together. Each column departs together.
All cells are present in slot $a$. A row is a queue by
increasing column and a column is a queue by increasing row.

For every row $i$ introduce $b/2$ designated pairs of units
with lifetime $[0,i)$. When that row arrives, these pairs
depart. For every column $j$ introduce $a/3$ requests of
height three with lifetime $[a+j,a+b+1)$. When the column
departs these requests arrive. Call them triples. Thus
each slot has load $K$ both before and after the joins.
All designated pairs have the same start, and all triples
have the same end, giving the asserted queues.

\emph{Step 2. Attain the peak before joining.}
Place the central units in consecutive columns on the
address line, with the $a$ cells of each column consecutive.
Initially put the $b$ unjoined units departing at $i$ into
the $b$ positions of row $i$. They need not be adjacent.
At the departure of column $j$ its whole interval becomes
available for the $a/3$ triples. This gives height $K$.

\emph{Step 3. Extract a matching that fits into both partitions.}
Consider an integral joined placement of height $K+D$.
Such an optimum exists by rounding bottoms down.
Inspect the fixed address intervals occupied at three slots.
At slot zero there are $K/2$ blocks of length two, at slot
$a$ there are $K$ central units, and at slot $a+b$ there
are $K/3$ triples. Each of these three arrangements leaves
exactly $D$ unit positions unused.

Discard every final triple containing a position unused at
slot zero or at slot $a$. At most $2D$ triples are discarded
since the final triples are disjoint. In each remaining
triple all three positions were covered by initial blocks
of length two. The initial block covering the middle
position lies entirely inside the triple. Its two positions
also belonged to two central units at slot $a$. Match the
corresponding two array cells. Different triples give
disjoint matches, so the resulting matching $F$ has
\[
                         |F|\ge K/3-2D .
\]
Each edge now has two properties. Both its addresses lie in
one initial block, and both lie in one final triple.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(360,105)
\put(0,86){\makebox(94,13)[r]{\small Initial blocks}}
\put(0,50){\makebox(94,13)[r]{\small Central units}}
\put(0,14){\makebox(94,13)[r]{\small Final triples}}
\put(101,83){\framebox(80,19){$A$}}
\put(181,83){\color{teal}\linethickness{1.3pt}\framebox(80,19){$B$}}
\put(261,83){\framebox(80,19){$C$}}
\put(101,47){\framebox(40,19){$u$}}
\put(141,47){\framebox(40,19){$v$}}
\put(181,47){\color{teal}\linethickness{1.3pt}\framebox(40,19){$x$}}
\put(221,47){\color{teal}\linethickness{1.3pt}\framebox(40,19){$y$}}
\put(261,47){\framebox(40,19){$z$}}
\put(301,47){\framebox(40,19){$w$}}
\put(141,11){\color{teal}\linethickness{1.3pt}\framebox(120,19){$T$}}
\put(181,67){\color{teal}\line(0,1){15}}
\put(261,67){\color{teal}\line(0,1){15}}
\put(181,31){\color{teal}\line(0,1){15}}
\put(261,31){\color{teal}\line(0,1){15}}
\end{picture}
\caption{Six address positions at three times. The middle
position of $T$ belongs to the initial block $B$. The edge
$xy$ joins two central units whose positions are together
in both $B$ and $T$. Only the triple under consideration
is drawn in the last line.}
\label{fig:middlepair}
\end{figure}

\emph{Step 4. Count matches separated by a cut.}
At slot $i$ with $1\le i<a$, exactly the first $i$ rows
are present among the central requests. If a match crosses
this row cut, one of its addresses contains an active central
unit. Its initial block has therefore departed. No other
initial block can occupy the second address, since the
initial blocks all coexisted. The second central unit is
absent and no triple has arrived. Hence that second address
is idle. The matching gives different idle addresses for
different crossing edges, so at most $D$ edges cross.

At slot $a+j$ with $1\le j<b$ the first $j$ columns have
departed. For an edge crossing the column cut, the final
triple containing both positions cannot yet have arrived
because one central unit is still present. No other triple
can occupy the vacated position, since all triples coexist
in the last slot. There are again at most $D$ crossing edges.

Distinct cells differ in row or in column. Each match is
therefore counted by at least one of the $a-1$ row cuts
and $b-1$ column cuts. Consequently
\[
             K/3-2D\le |F|\le (a+b-2)D ,
\]
which gives the claimed inequality.
\end{proof}

\begin{corollary}[Limitation on the power saving]\label{powerlimit}
Neither \eqref{pairtarget} nor the estimate in
Corollary~\ref{unitjoin} can hold with $\delta>1/2$.
This already holds with $R=1$ and $r=2$, respectively,
when no dependence on the number of other queues is allowed.
\end{corollary}
\begin{proof}
Use the square instances for arbitrarily large multiples
$q$ of six. The proposed upper bound would be
$O(q^{2-2\delta})=o(q)$, contradicting $q/6$.
\end{proof}

In particular the optimum itself can exceed the peak by
at least $\sqrt K/6$ with maximum height three. Multiplying
all heights by a common factor $c>0$ preserves both optima
up to that factor. Writing $L=cK$ and $h=3c$, the resulting
lower bound on the excess is $\sqrt{Lh}/(6\sqrt 3)$.
The example does not give a computational lower bound.
It is compatible with a power saving of exponent at most
$1/2$, and the queue reduction also allows a polynomial
factor in the number of queues.

\paragraph{If each pair lasts only one slot.}
We give a second family to separate the effect of persistence
from the effect of contiguity. All filling requests on both
sides of the central slot now last just one slot. A lower
bound still holds. The proof counts orders instead of using
a fixed matching.

\begin{theorem}[One queue of shortest pairs]\label{shortlower}
For every sufficiently large integer $n$ there is an
integer instance of peak $K=n$ in which joining a single
queue of unit pairs increases the optimum by
$\Omega(n^{1/3})$. All designated lifetimes have length
one. The other heights are one and $\lceil\log n\rceil$.
The unjoined optimum is exactly $n$.
\end{theorem}

\begin{proof}
\emph{Step 1. Use two orders of the same unit requests.}
Take $n$ labeled central requests of height one, and two
permutations $\pi,\sigma$ of their labels. The active central
requests in the first $n+1$ slots are the successive prefixes
of $\pi$ of lengths $0,1,\ldots,n$. Use the following $n$
slots for the prefixes of $\sigma$ of lengths $n-1,\ldots,0$.
This defines an interval for each central request because
it arrives once and departs once. All are present in the
middle slot.

For the counting argument let $r,s\ge2$ be integers.
At each first-side slot of prefix length $i$ put
$\lfloor(n-i)/r\rfloor$ additional requests of height $r$
lasting only this slot. At each second-side slot use
$\lfloor(n-i)/s\rfloor$ requests of height $s$ instead.
The maximum load is $n$. We first estimate the necessary
height for this instance, before specifying the joins.

\emph{Step 2. Bound the total remainders in the gaps.}
Suppose the height is at most $n+D$ with $D$ a nonnegative
integer. By flooring take integral bottoms. The central
requests occupy $n$ distinct rows at the middle slot, and
each keeps that row throughout its lifetime. Fix their
left-to-right order on the address line and the $D$ row
positions not used by them in that slot, padding the height
to $n+D$ if necessary.
At a first-side prefix of length $i$ the unused rows between
central requests, including the two outside gaps, have
lengths $g_0,\ldots,g_i$, allowing zero. The height-$r$
requests fit only if
\[
  \sum_j\lfloor g_j/r\rfloor\ge\lfloor(n-i)/r\rfloor .
\]
Since $\sum_j g_j=n+D-i$, the sum of remainders
$R_i=\sum_j(g_j\bmod r)$ satisfies
\[
                    R_i\le D+((n-i)\bmod r)<D+r .
\]
In particular at most $D+r$ gaps have nonzero remainder.
The same reasoning applies to $s$ on the other side,
reading that side backwards.

\emph{Step 3. Count orders for fixed central rows.}
Temporarily ignore the labels and just fix the $n$ available
central row positions. Consider a permutation inserting
these positions one at a time. When the next unit is
inserted, one gap of length $g$ becomes two of lengths
$g',g''$ with $g'+g''=g-1$. The sum of remainders changes
by either $-1$ or $r-1$. Call an insertion of the second
kind an increase. Since $R_n\le D$ and $R_0\ge0$, the
number $b$ of increases satisfies
\[
                   R_n=R_0-n+rb,\qquad b\le(n+D)/r .
\]
Every insertion in a gap of length divisible by $r$ must
be an increase.

To specify the row of insertion within a chosen gap,
record once the ordered binary tree of insertions. Its root
is the first inserted position, with the recursive trees
on positions below and above it as left and right subtrees.
There are at most $4^n$ shapes. For example, in preorder
write one bit per vertex and one per empty subtree, omitting
the last empty subtree. The inorder order of the tree fixes
the actual positions since the central rows are already
given. At any stage a gap containing unused central rows
corresponds to one remaining subtree, whose root is the
next possible insertion in that gap. Thus after choosing
a gap there is no further factor for the location inside it.

There are at most $2^n$ ways to specify the increase steps.
For each increase there are at most $n$ choices of a
nonempty remaining subtree. At all other steps there are
at most $D+r$ choices by Step~2. Provided $D+r\le n$,
the number of orders for the first side is therefore at
most
\[
          8^n n^{(n+D)/r}(D+r)^{n-(n+D)/r}.
\]
This estimate counts permutations of positions. For a
fixed assignment of labels to the positions it also counts
permutations of labels.

\emph{Step 4. Count both sides.}
Put $A=D+\max\{r,s\}\le n$ and $\theta=1/r+1/s$.
There are at most $2^{n+D}$ choices of the central rows
and $n!$ assignments of their labels. Multiplying the
bounds for the two sides gives at most
\[
      n!\,2^{n+D}64^n n^{(n+D)\theta}
                              A^{2n-(n+D)\theta}
\]
pairs of permutations admitting the height. Divide by
$(n!)^2$ and use $n!\ge(n/e)^n$. The fraction is at most
\begin{equation}\label{countfrac}
   \left(256e\,n^{\theta-1} A^{2-\theta}
                      (n/A)^{D\theta/n}\right)^n .
\end{equation}
This holds for $D\le n$.

Take $r=2$, $s=\lceil\log n\rceil$ and
$D=\lfloor\gamma n^{1/3}\rfloor$ for a sufficiently
small absolute constant $\gamma>0$. For large $n$ we
have $A\le 2\gamma n^{1/3}$,
$n^{1/s}\le2$ and $(n/A)^{D\theta/n}\le2$.
In particular
\[
 n^{\theta-1}A^{2-\theta}
  =n^{-1/2} A^{3/2}(n/A)^{1/s}
  \le 2(2\gamma)^{3/2}.
\]
Choose $\gamma$ such that
$1024e(2\gamma)^{3/2}<1$. Then \eqref{countfrac} is less
than one. Some choice of the two orders requires height
strictly greater than $n+D$.

\emph{Step 5. Undo just the first-side joins.}
Split each height-two request on the first side into a
pair of units of its own lifetime. These pairs form one
queue since the slots are ordered, with ties allowed.
Assign the central rows in order $\sigma$. Every second-side
prefix occupies consecutive rows from the bottom. Its
complement is one interval housing all the height-$s$
requests of the slot. On the first side use any vacant
rows for the unit copies. Their number is at most $n-i$.
This packing in height $n$ attains the peak. Joining the
designated pairs recovers the instance of Step~4 and proves
the theorem.
\end{proof}

\subsection{A power saving with one common slot for the tall requests}
\label{pivotpeak}

The next result isolates a case in which the large heights
can be arbitrary and the dependence on the other heights
is the same as in Theorem~\ref{sharpsmall}. The benchmark
here is the peak itself. We first give an elementary
construction for one common height outside the chosen slot.

\begin{lemma}[One slot and equal outside heights]\label{onepivot}
Suppose every request avoiding a slot $t$ has the same
height $B$. The requests containing $t$ may have arbitrary
positive heights. For peak $L$ one can construct a packing
of height
\[
                      L+O(\sqrt{LB}+B)
\]
in polynomial time.
\end{lemma}
\begin{proof}
If all requests contain $t$, stack them. Otherwise $B\le L$.
Choose $w$ between $\sqrt{LB}$ and $2\sqrt{LB}$. Call the
requests containing $t$ the central requests. They have
total height at most $L$.

\emph{Step 1. Order the central requests.}
List them by nondecreasing start. Make every request
taller than $w$ a singleton group. In each remaining
consecutive list form groups by closing a group as soon
as its total height reaches $w$, allowing a shorter last
group. Each nonsingleton group has height at most $2w$.
There are at most $L/w$ groups of height at least $w$,
and at most $1+L/w$ shorter groups since only tall
singletons interrupt a list. Keep the order of the groups,
but within each group order the requests by nondecreasing
end. Stack all central requests in this order.

\emph{Step 2. Bound the covered rows.}
Start rows of width $B$ at address zero. At a slot $x$,
forbid every row meeting an active central request in
positive length. If $x<t$, the active requests are a
prefix of whole groups and at most one partially present
group. A partial group has height at most $2w$. Thus
the forbidden width is at most the active central height
plus $2w+2B$, by counting the entire partial group and
rounding the ends of the resulting interval. If $x>t$,
the active central requests in each group form a suffix.
Their intervals form at most $1+2L/w$ runs in address.
Thus the forbidden width exceeds their total height by
at most $2B(1+2L/w)$. At $t$ there is just one stack.

\emph{Step 3. Assign the other requests to rows.}
Use strip height
\[
        B\left\lceil
           \frac{L+2w+2B(1+2L/w)}{B}
          \right\rceil .
\]
To the right of $t$ process starts in increasing order.
The forbidden set only decreases, since all central
requests have already started. Any free row chosen at a
start remains free of central requests for that whole
lifetime. There is a row, since the total forbidden width
and the load of all other active requests including the new
one fit by Step~2. On the left of $t$ use the same argument
in reverse time. The two sides have disjoint slot sets.
The choice of $w$ gives the height bound.

For bit complexity one can choose a power of two for $w$
by comparing squares. Even if $L/B$ is large, keep the
forbidden rows as ranges of indices and the occupied rows
by their indices. The first free index can be found by
sorting these ranges and singleton indices. No iteration
through all the rows is needed.
\end{proof}

\begin{corollary}[Endpoint orders at the central slot]\label{centralqueues}
If the central requests in Lemma~\ref{onepivot} form
$k$ lists ordered by both endpoints, the bound improves
to $L+(2k+1)B$. Heights within one list may be arbitrary.
\end{corollary}
\begin{proof}
Stack the lists consecutively in their given orders.
Before $t$ each list has an active prefix. After $t$
it has an active suffix. Forbidding the touched rows of
width $B$ costs at most $2B$ beyond the occupied width
per list, on either side. Use the same two greedy passes
and allow $B$ for rounding the strip height itself.
\end{proof}

\paragraph{Different heights on the two sides.}
If the requests strictly before $t$ all have height $B_-$
and those strictly after $t$ all have height $B_+$, both
constructions work with $B=\max\{B_-,B_+\}$ in their
bounds. Use separate row grids for the two sides, each
starting at zero, with widths $B_-$ and $B_+$.
The grids are used at disjoint times and the central
addresses stay fixed. Rounding the available strip down
to whole rows loses less than $B$ on either side.
In the first construction use height
$L+2w+2B(1+2L/w)+B$.

\begin{corollary}[Sharp order for the array]\label{rectsharp}
The increase in Theorem~\ref{gridpairs} is
$\Theta(\min\{a,b\})$. More generally, suppose all requests
outside a central slot have height two on the left and
three on the right, and the central requests are ordered
by both endpoints in $k\ge 1$ lists. Then for peak $L$
there is a polynomial-time packing of height
\[
                         L+O(\min\{k,\sqrt L\}+1).
\]
\end{corollary}
\begin{proof}
Use the better of the two constructions with $B=3$.
For the array take $k=\min\{a,b\}$ and use
$ab/(3(a+b))\ge \min\{a,b\}/6$.
\end{proof}

\begin{lemma}[One side with nested or disjoint lifetimes]\label{laminarside}
The bound $L+O(\sqrt{LB}+B)$ still holds if the requests
before $t$ have arbitrary heights and laminar lifetimes,
and those after $t$ have height $B$. Here laminar means
that any two lifetimes are disjoint or one contains the
other. The sides can be exchanged by reversing time.
\end{lemma}
\begin{proof}
Use the same central order as in Lemma~\ref{onepivot}.
Before $t$ the active central jobs lie in a bottom prefix
of length at most their active height plus $2w$. Pack the
laminar requests downwards from the top. Each lies just
below all its proper ancestors under inclusion, ordering
equal lifetimes by index. The active requests of this
family at any slot form one chain containing every
ancestor of every active member. Hence they occupy a
top interval of exactly their load. Height $L+2w$
suffices on this side. After $t$ the original row
construction still applies. If the second side is empty,
sort the central requests just by start, giving height $L$.
\end{proof}

\subsubsection*{When both outside heights are two}

The different outside heights in the array play a role.
With integral central heights and height two on both
sides we can make the additive error constant.

\begin{theorem}[Two orders of the odd central requests]\label{oddcycles}
Suppose every request avoiding a slot $t$ has height two.
If the central requests have arbitrary positive integer
heights, there is a polynomial-time packing of height
at most $L+3$.
\end{theorem}
\begin{proof}
\emph{Step 1. Form two matchings.}
Separate the central requests of even height and stack
them at the bottom, using total height $E$. Order the
odd central requests once by increasing start and once
by decreasing end. Break ties arbitrarily. If their
number is odd append one dummy of height one, last in
both lists and always absent. The active odd requests
before $t$ form a prefix of the first list, and after
$t$ a prefix of the second.

Pair consecutive entries in each list, beginning with
the first two. The two perfect matchings together are
a disjoint union of alternating cycles, allowing a cycle
of two parallel edges. In each cycle remove the earliest
pair of the second list belonging to that cycle. Traverse
the resulting path starting at the earlier member of
the removed pair. Concatenate the paths by increasing
index of their removed pairs in the second list.
Let $v_1,\ldots,v_{2m}$ be the resulting sequence.
Stack it starting at $E+1$, leaving the dummy space empty.
The top is at most $L+2$, since all real central requests
are simultaneous and the dummy adds at most one.

\emph{Step 2. Use two grids on this one stack.}
Take strip height $H=2\lfloor (L+3)/2\rfloor$.
On both sides use rows of width two in $[0,E)$.
On the left use additional rows starting at $E+1$,
discarding the last unit if necessary. On the right
start the additional rows at $E$. Forbid any row
touched by an active central request.

To check the left stack, let $O$ be the sum of the real odd
central heights and let $\delta$ be one if a dummy was added
and zero otherwise. We have $E+O\le L$. If $\delta=1$, then $O$
is odd, so for even $L$ we have $E+O\le L-1$. Thus in both
parities of $L$,
\[
 O+\delta\le 2\lfloor(L+1)/2\rfloor-E=H-2-E,
\]
exactly the capacity of the additional left rows.

On the left, the rows across boundaries of odd requests
join $v_1$ to $v_2$, $v_3$ to $v_4$, and so on. Indeed
the first matching gives exactly these pairs and each
odd request changes the parity of the next bottom.
Inside each request all other rows are complete.
A prefix in the first list splits at most one matching
edge. Thus the forbidden width is at most the active
central height plus one. The rows have total width
$H-2=2\lfloor(L+1)/2\rfloor$. This suffices since the
forbidden width plus the other active load is even and
at most $L+1$.

On the right the shifted rows join $v_2$ to $v_3$,
$v_4$ to $v_5$, and so on, with one outside unit at
each end of the odd stack if it is nonempty. These
units fit because $E+1$ is odd and $H$ is even.
Within paths the shared rows correspond to surviving
edges of the second matching, of which at most one is
split. In the subsequence of path endpoints we see the
removed pairs in the order of the second list, each
earlier member first. Thus the active endpoints form
a prefix of this subsequence. Rows between paths and
the two exterior rows have at most two partly occupied
rows in total. Indeed pair the last endpoint of each
path to the first of the next, with absent neighbors
at both ends. A prefix has at most two transitions
against these absent neighbors. The forbidden width
plus the other load is therefore even and at most
$L+3$, hence at most $H$.

\emph{Step 3. Assign the remaining requests.}
On each side process the requests away from $t$, as
in Lemma~\ref{onepivot}. Rows forbidden by the central
stack only disappear in that direction of time. The
counts just proved guarantee a free row for every
new request. The argument includes the empty odd
stack, when none of the shared rows is needed. Ranges
of row indices suffice for a polynomial implementation.
\end{proof}

For a square array of side divisible by six, replacing
the triples by pairs on the second side would thus destroy
the square-root lower bound. The proof of Theorem~\ref{gridpairs} uses that
three consecutive occupied positions contain a whole
initial pair. Two positions need not contain one.

For the construction of Theorem~\ref{shortlower} the
filling heights can differ between the two sides. There
the argument of Corollary~\ref{centralqueues} uses rows
of width two on the first
side and rows of width $s$ on the second, since no
filling request spans the central slot. Thus if the
central requests admit $k$ lists in the two endpoint
orders, height $n+(2k+1)\max\{2,s\}$ suffices. For the
orders giving the lower bound this implies
$k=\Omega(n^{1/3}/\log n)$. The distinction is relevant
when one seeks a bound that may have a polynomial
dependence on the number of queues.

\begin{theorem}[Using the maximum height away from one slot]
\label{outside}
Fix a slot $t$. Write $h$ for the largest height among
requests avoiding $t$, with $h=0$ if none exist. There is
a polynomial-time construction using height $L$ if $h=0$,
and otherwise, for $x=h/L$, at most
\[
            L\left(1+O\big((x\log^4(2/x))^{3/11}\big)\right).
\]
\end{theorem}
\begin{proof}
If $h=0$, all requests contain $t$ and stacking attains $L$.
Otherwise apply the pointwise box construction in the proof
of Theorem~\ref{sharpsmall} to the requests avoiding $t$.
For any integer $q\ge2$ its boxes have common height
$B=2q^4h$. By Step~4 of that proof, adding back the unchanged
central requests gives peak at most
\[
           L'=L+O(L/q^3+h q^8\log^4(2q)).
\]
Indeed, if the original central and outside loads at slot $z$ are
$C(z)$ and $V(z)$, respectively, the new load there is at most
\[
 C(z)+V(z)+O(V(z)/q^3+h q^8\log^4(2q))\le L'.
\]
Here $C(z)+V(z)\le L$. A box whose hull contains $t$ becomes
a central request. Every object still avoiding $t$ is a box of
the same height $B$. If there are no such boxes, stack the central
objects. Otherwise apply Lemma~\ref{onepivot}. In both cases
expand the boxes. The added height is
$O(\sqrt{L'B}+B)$.

Take $q$ within a factor two of
$\max\{2,(x\log^4(2/x))^{-1/11}\}$, as in the appendix.
For small $x$ this gives $L'=O(L)$ and
$B/L=2q^4x=O(x^{7/11})$. The new relative error is
$O(x^{7/22})$, which is absorbed by the stated bound
since $7/22>3/11$. For $x$ bounded away from zero the
same estimate follows by increasing the constant.

There is one computational detail. The ratio $L/h$ can
now be much larger than the number of requests. If
$h/L<n^{-2}$, stack the central requests and put all
the others above them in separate rows. This costs
at most $nh\le L\sqrt{x}$ extra, within the claimed
error. Otherwise $q$ is polynomial in $n$. As in the
appendix, rounding logarithms by integer comparisons
suffices.
\end{proof}

The best slot in Theorem~\ref{outside} can be found by
trying the elementary slots. In particular, if after joining
all requests taller than $K^{1-\xi}$ meet one slot, for
a constant $0<\xi\le1$, then
\[
 P_1-P_0\le O\!\left(K^{1-3\xi/11}\log^{12/11}(2K)\right).
\]
Indeed $P_0\ge K$, and the displayed error of
Theorem~\ref{outside} at $x\le K^{-\xi}$ is bounded by
its value at $K^{-\xi}$ for sufficiently large $K$, since
$x\log^4(2/x)$ is then increasing in $x$.
This conclusion imposes no condition on the number of
distinct lifetimes of the pairs.
\section{Two limitations of approaches to the search}\label{limitations}

The next examples isolate two possible sources of savings. They
are bounds on specified procedures. Neither is a lower bound
on the running time of approximation schemes for storage allocation.

\subsection{The cost of keeping every bottom}

\begin{lemma}\label{brutelimit}
For arbitrarily large integral $d$ the sweep of Section~\ref{alg}
that retains every different reachable state can have at least
$2^{2^{\Omega(d\log(2d))}}$ states at one event, on instances
of encoding length $2^{O(d\log(2d))}$.
\end{lemma}
\begin{proof}
Set $\varepsilon=1/d$, write $c=c_{D+2}$, $w=w_{D+2}$ and
use $N=m\lfloor 1/(4mc)\rfloor$ requests of height one, with
lifetimes $[i,2N+i)$ for $1\le i\le N$. They have a common
slot, different ends and peak $N$. The optimum is $N$ by
stacking. At the first trial the normalized height before
rounding is $1/((1+4a)(1+\theta)N)$. This is at least
$2c$ and at most $5c$ since $mc\le1/20$. Every request is
therefore individual, flexible and eligible for an explicit
reservation on grid $D+2$.

Let $b'$ be the common reserved height. The geometric rounding
and the grid ceiling give
\[
 b'\le\frac{1}{(1+4a)N}+w\le\frac{1}{N},
\]
using $Nw\le a/8$ and $1/(1+4a)\le1-3a$.
Since $N/m$ is integral and $b'$ is a grid multiple, we
can fit $N/m$ such reservations in each row.
Every permutation assigns distinct positions to all requests.
All these assignments survive up to the last arrival, and
two different permutations are different states.
Finally $\log N=\Theta(D\log S)=\Theta(d\log(2d))$, so
$N!\ge(N/2)^{\lfloor N/2\rfloor}$ proves the assertion.
The instance itself uses $O(N\log N)$ bits.
\end{proof}
A special rule for equal heights would solve this example
immediately. The lemma identifies the cost of the general
state representation even after the structural reduction.

\subsection{A limitation of removing whole lifetime groups in rows}
\label{subsec:rowlimit}

The next example concerns a fixed feasible packing. It allows
a different set of removed groups in every row, chosen with
full knowledge of the packing. A group consists of all requests
having one common lifetime. The crossing graph has one
vertex per distinct lifetime. Two vertices are adjacent
when their lifetimes intersect and neither contains the other.
Its connected components are called crossing components.
Inside a row we use only the lifetimes having a request in
that row. The conclusion applies to methods that reduce the
size of crossing components by omissions in these rows.
It gives no lower bound for algorithms that change the
packing or replace removed requests by other reservations.

\begin{lemma}\label{lem:rowlimit}
Let $B,m,h$ be positive integers, let
$s=\lceil\log_2(4B)\rceil$ and suppose $h\ge2s$.
There is an instance with a feasible packing of height one
in $m$ equal rows. Its crossing graph on distinct lifetimes
is a tree of maximum degree three. At most $2h+1$ distinct
lifetimes are simultaneous. In each row remove an arbitrary
set of requests such that every remaining crossing component
in the row has at most $B$ distinct lifetimes. Then at some
slot the combined removed height is at least
\[
                            \frac{1}{12s}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1. Represent a binary tree by lifetimes.}
Use the full binary tree of depth $h$, with the root at
depth zero. Start with one interval for the root and
designate its right endpoint. For every vertex $v$ we use
an open neighborhood of its designated endpoint, missing
its other endpoint. At the root we may take the interval
$[0,1)$ and the neighborhood $(1/2,3/2)$.

Inside the neighborhood of each internal vertex draw two
child intervals. Both contain the designated endpoint of
their parent in their interiors. One lies strictly inside
the other and all four endpoints are distinct. Designate
for each child the endpoint that lies strictly inside the
parent interval. Choose a small open neighborhood of each
designated child endpoint. These two neighborhoods are
disjoint and contained both in the parent interval and in
its designated neighborhood. Each contains no endpoint
already drawn except its center. Concretely, in a neighborhood
of radius $w$ about $x$, take the half-open child intervals
with endpoints $x\pm w/4$ and $x\pm w/2$, respectively.
Use radius $w/16$ for both new neighborhoods. These choices
are rational and satisfy the stated conditions.

The children cross their parent and do not cross each other.
Every descendant at distance at least two below a vertex
has its interval inside that vertex's interval, since it
lies in the designated neighborhood of the intervening
child. For two siblings, all proper descendants of the
smaller sibling lie inside the larger sibling and all
proper descendants of the larger one are disjoint from the
smaller sibling. Indeed the designated endpoint of the
larger sibling lies outside the smaller interval. Proper
descendants of different siblings lie in disjoint
neighborhoods. These facts show that the crossing graph is
exactly the tree. At each positive depth, only the two
children of one common parent can be active at a slot.
Together with the root this gives the bound $2h+1$.

\emph{Step 2. Give the lifetimes equal weights in every row.}
For each vertex create one request per row of height
$1/(m(2h+1))$ on its lifetime. In a row use one fixed
position for the root and two positions for each positive
depth, according to child index. This is feasible by Step~1.
For each vertex $v$ write $p(v)$ for the fraction of rows
where its request was removed.

\emph{Step 3. Count removals on a random path.}
Choose a leaf uniformly and write $v_0,\ldots,v_h$ for
its path from the root. Split the vertices
$v_0,\ldots,v_{h-2}$ into consecutive blocks of $s$ vertices,
ignoring any final incomplete block.
Fix one row and condition on the first vertex of a block.
The last vertex is uniform over its $2^{s-1}$ descendants
at distance $s-1$. If all vertices of the block survive,
the last is in the remaining component of the first vertex.
This component contains at most $B$ vertices. If the first
vertex was removed, survival of the block is impossible.
Thus the probability of no removal in the block is at most
$B/2^{s-1}\le1/2$. Every block has at least $1/2$ expected
removals in each row. Summing and averaging over rows gives
\[
     \mathbb E\left[\sum_{i=0}^{h-2}p(v_i)\right]
                  \ge\frac12\left\lfloor\frac{h-1}{s}\right\rfloor .
\]

\emph{Step 4. Accumulate all the charges at one slot.}
Choose a path attaining at least this expectation. Every
interval on the path through depth $h-2$ contains the leaf
interval by Step~1. At any slot of the leaf interval the
combined removed height is therefore at least
\[
 \frac{\lfloor(h-1)/s\rfloor}{2(2h+1)}
   \ge \frac{h}{4s(2h+1)}\ge\frac{1}{12s}.
\]
For the first inequality we used
$\lfloor(h-1)/s\rfloor=\lceil h/s\rceil-1
\ge h/s-1\ge h/(2s)$, since $h\ge2s$.
\end{proof}

For example, take $h=d=\lceil1/\varepsilon\rceil$ and let
$B$ be polynomial in $d$. For sufficiently large $d$ the
example forces a loss of order at least $1/\log d$ on the
given packing. Since the packing has height one, this also
exceeds $\varepsilon$ times its optimum. To guarantee a loss
of at most $\varepsilon$ by this method for all depths, one
would need $s\ge1/(12\varepsilon)$ and hence
$B\ge2^{1/(12\varepsilon)-3}$. The assertion holds regardless
of the number of rows. The example uses requests of equal
height, for which interval coloring itself is exact.

\begin{lemma}[Matching order on the example]
Let $b=\lfloor\log_2(B+1)\rfloor$. On the packing of
Lemma~\ref{lem:rowlimit} one can ensure that every remaining
crossing component in a row has at most $B$ vertices while
the removed height at each slot is at most $1/b+1/m$.
\end{lemma}
\begin{proof}
Distribute the $m$ rows as evenly as possible among the $b$
residues modulo $b$. In a row remove the vertices whose depth
is its assigned residue. The remaining components have at most
$b-1$ levels each, so have at most $2^{b-1}-1\le B$ vertices.
Each lifetime loses at most $\lceil m/b\rceil$ of its copies.
Summing at any slot proves the bound, since the total original
height there is at most one.
\end{proof}
Thus for many rows the order $1/\log(2B)$ is attained on this
example. Uniformly changing the row count cannot reduce it further.

\section{Conclusion}
The number of time stages can be polynomial in $d$ while the
number of grid widths stays linear in $d$. Two features make
this possible. A replacement for a long request has to last
only for the child in which it is used. At the same time,
the total weight of the last $l$ admissible grid indices
is quadratic in $l$. Both arguments apply without any restriction
on lifetime crossings.

For small requests, keeping separate lists at alternate depths
allows us to reuse the vacant rows of partially filled boxes.
A choice of denominators with suitable factors then allows
different height classes to be combined in several steps.
Theorem~\ref{outside} gives the same error bound when $h$
is only the largest height among requests avoiding a chosen
slot. The heights at that slot can be arbitrary. The examples in Section~\ref{limitations} explain
why two direct ways of making the general search faster encounter
obstacles.

Theorem~\ref{projthm} restricts only the intermediate range
of heights. It allows arbitrary large requests to cross
time cuts. The intermediate placements may change between
parts because no retained medium request crosses a cut.
Can one preserve their addresses across cuts at which the
total crossing load is large?

The unresolved question is whether one can use
$2^{\operatorname{poly}(d)}\LL^{O(1)}$ time. By
Theorem~\ref{integer}, an approximation scheme for integer
instances with running time
$2^{\operatorname{poly}(d,k',\log(2K))}\LL^{O(1)}$
would suffice, by using accuracy $\varepsilon/3$ twice.
By Theorem~\ref{queue} we can even allow an additional polynomial
dependence inside this exponent on the number of queues.
Consecutive batches solve the search problem under the
width condition of Corollary~\ref{fastqueue}. The estimate uses
only the rectangles active at the slot under consideration.
Theorem~\ref{twoslots} reduces one sufficient condition to
paths through two slots. The example of Lemma~\ref{four}
shows that deleting a small load from the given order need
not suffice even with four groups. Can one rearrange these
orders at small cost? More generally, the missing step is an
unrestricted bound on the width needed to guarantee a
comparison of sufficiently small cost.

A different sufficient step would be a power saving in
\eqref{pairtarget}. This only concerns one distinguished
queue, and the other requests may change their positions.
Even a small fixed power would suffice. Corollary~\ref{powerlimit} limits the
possible exponent to $1/2$ for the general estimate.
Theorem~\ref{joinupper}
allows arbitrary groups but its logarithmic saving leaves
this question open.

\appendix
\section{A pointwise bound for small requests}
\label{sec:box}

We give the small-request algorithm used in Section~\ref{alg}.
All parameters in this appendix are local. In particular $p$
will be chosen from the accuracy required within one cell.
It is enough to use the elementary estimate below. For an
instance $X$ let $L_X(t)$ denote its load at a slot $t$, put $L=\max_t L_X(t)$, and let
$h$ be its maximum height. A box is a new request with an internal
packing of some original requests, all contained in its lifetime.
Replacing a box in a packing by that internal packing keeps every
original address fixed over its whole lifetime.

\begin{theorem}[Equal-height boxes for small requests]\label{thm:box}
For every integer $p\ge 2$ there is a deterministic algorithm
polynomial in the bit length and in $p$ producing boxes of common
height $2ph$ whose load satisfies
\[
    L_{\rm boxes}(t)\le (1+O(1/p)) L_X(t)
                   +O\big(hp^4\log(2p)\big)
                 \quad\text{at every slot }t .
\]
Consequently, writing $x=h/L$ for a nonempty instance, we can
construct a packing of height
\[
                 L\left(1+O\big((x\log(2/x))^{1/5}\big)\right).
\]
\end{theorem}

We prove this bound first since its construction also gives
the stated explicit threshold and a simple implementation for
Theorem~\ref{near}. In Section~\ref{subsec:splitboxes} we improve the
dependence on the maximum height by a different last step.

The elementary estimate of Theorem~\ref{thm:box} improves the
$O(x^{1/7})$ bound of Buchsbaum et al.~\cite{bk}, but is weaker
than Jansen's $O(x^{1/4}\sqrt{\log(2/x)})$ bound~\cite{jds}.
We use the elementary construction for its explicit constants.
The sharper comparison in Section~\ref{related} uses the final
three grouping steps of this appendix.
The unit-height boxing step below follows the strip grouping and
free-space recursion of Buchsbaum et al.~\cite{bk}. We include its
proof, with a slack logarithmic factor, to make the quantitative
dependence and the algorithm for rational heights explicit. The
reduction to equal heights rounds in each dyadic
band to reciprocals of the same consecutive integers and carries
pairs up the bands. Only the final step needs groups of more than
two units.

\begin{lemma}[Grouping unit requests into boxes, cf.~\cite{bk}]\label{lem:unit}
Let $L_{\rm in}(t)$ be the number of unit requests active at slot $t$.
For integers $b,s\ge2$, one can construct boxes
of height $b$ with
\[
    L_{\rm boxes}(t)\le(1+4/s)L_{\rm in}(t)
                +O(bs^2\log(2bs))
\]
in time polynomial in the input length, $b$ and $s$.
\end{lemma}
\begin{proof}
\emph{Step 1. Group requests that share a slot.}
First consider a family $Y$ through a common slot. Set aside the
first $bs^2$ jobs by increasing start and then the first $bs^2$
remaining jobs by decreasing last slot, or as many as are available.
On the rest alternate two operations. Take the next $bs$ remaining
jobs with earliest starts and group them by decreasing last slot
in batches of $b$. Then take $bs$ remaining jobs with latest last
slots and group them by increasing start in batches of $b$.
A final strip or batch can be short. Give each batch one box on its
temporal hull, with one row per job.

\emph{Step 2. Estimate unused space in these groups.}
At a slot before the common slot let $z$ be the number of active
jobs of $Y$. If no box is active there is no waste. Otherwise
$z\ge bs^2$. Among strips taken by earliest start at most one
has both started and unstarted members, with the possibility of
one short final strip in place of that strip. Its waste is at
most $bs$. Each intervening strip taken by latest end wastes at
most $b$ because it is grouped by start. The number of such strips
contributing is at most $z/(bs)+1$, since before a later strip
can contribute all earlier earliest-start strips must have started,
apart from possibly the last preceding one. Total waste is thus at
most $bs+b(z/(bs)+1)\le 4z/s$. After the common slot interchange
starts and ends. In that order a strip selected by earliest start
can precede the first latest-end strip, giving at most $z/(bs)+2$
strips grouped by the relevant endpoint, still within $4z/s$.
The pivot itself satisfies the same estimate. Waste here means
box load minus the number of active jobs actually put in these
boxes. The two sets taken aside are called residual jobs.

\emph{Step 3. Pack the requests set aside.}
We next explain how to accommodate residual jobs without paying
the additive cost at each recursion depth. In a range of consecutive
slots keep the unit rows of previously opened auxiliary boxes
spanning that range. Some row portions are already occupied.
Call a row free throughout the range a spanning free row.
At the root there are none. Stop a call if no remaining request
lies in its range. Mark every slot where the occupation
indicator of any inherited row differs from the previous slot in the
range. Also mark a slot of a remaining job if the range contains
any jobs. Let $q$ be the number of distinct marks. Assign jobs
hitting marks to cohorts by a balanced binary recursion on the
ordered marks. Take all jobs covering the middle mark, then
continue separately on the two sides. Unassigned jobs lie in
the gaps between marks, including the two end gaps. At a fixed
slot at most $1+\lceil\log_2(q+1)\rceil$ cohorts can contribute.
Apply the common-slot procedure to each cohort. The union of
residual jobs at this node has peak $r$ at most
\[
            2bs^2(1+\lceil\log_2(q+1)\rceil).
\]
Color these jobs into $r$ unit rows by interval coloring.
Process jobs in order of start, assigning a free row each time.
If none were free, the new job and the $r$ occupants would
contradict the peak bound. The same procedure works for equal
heights after scaling. Reuse
spanning free rows first. If there are too few, open just enough
new auxiliary boxes of height $b$ on this entire range. Recurse
independently on the gaps containing remaining requests.

\emph{Step 4. Bound the number of changing rows.}
Here are the bounds that justify this construction. Inside a child
gap, every row inherited before the current node has constant
occupation before the new coloring, by the choice of marks.
Only the $r$ rows used now can have nonconstant occupation there.
In each of them the new jobs meet marks outside the gap, so their
union in the gap is a prefix and a suffix. Hence the child has
at most $2r+1$ marks, counting the extra progress mark. Starting
with one mark, the recurrence gives
$r\le R_0=64bs^2\lceil\log_2(2bs^2)\rceil$ throughout. Indeed
$2bs^2(1+\lceil\log_2(2R_0+2)\rceil)\le R_0$.
At any node where boxes open, previously nonconstant rows account
for at most $R_0$ vacant units at a slot. The spanning free rows
and newly opened rows together number at most $r+b$.
Previously fully occupied rows have no waste. At a node with no
opening the auxiliary waste cannot increase. It is therefore at
most $2R_0+b$ at each slot, by considering the last opening on
its path. Indeed the only inherited rows with nonconstant
occupation are among the at most $R_0$ rows colored in the
parent. Opening a new box means that the old spanning free
count was less than $r$ and rounding the deficit to whole
boxes adds fewer than $b$ rows. Common-slot waste sums to at most $4L_{\rm in}(t)/s$
since cohorts are disjoint as job sets. Each nonempty call removes
a job, so the construction is polynomial. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:box}]
\emph{Step 1. Round each input height once.}
Let $B_*=2ph$. For height $v$, choose the unique integer $j\ge0$
with $h/2^{j+1}<v\le h/2^j$ and put
\[
    k=\left\lfloor\frac{B_*}{2^jv}\right\rfloor,
    \qquad v'=\frac{B_*}{2^j k}.
\]
Then $2p\le k<4p$ and $v\le v'\le(1+1/(2p))v$.
\emph{Step 2. Combine equal heights across successive bands.}
Process bands in decreasing order of $j$. In band $j\ge1$,
for each $k$ combine all objects of that type, including boxes
from the preceding operation, by Lemma~\ref{lem:unit} in units
$B_*/(2^jk)$ with
\[
                    b=2,\qquad s=p(j+1)^2.
\]
The outputs are exactly of type $(j-1,k)$, with no further
rounding. At band zero use $b=k$ and $s=p$ for each $k$ in
units $B_*/k$. The final boxes have height $B_*$.

\emph{Step 3. Sum multiplicative and additive errors.}
A simultaneous transformation of disjoint classes multiplies
the total profile by at most the largest class multiplier, with
the additive errors summed. Thus the total multiplier, including
initial rounding, is bounded by
\[
 (1+1/(2p))\prod_{j\ge0}\left(1+\frac{4}{p(j+1)^2}\right)
 \le \exp(8/p)=1+O(1/p).
\]
Here $1+x\le\exp(x)$ and
$\sum_{l\ge1}l^{-2}\le1+1/4+\int_2^\infty x^{-2}\,dx=7/4$.
Likewise every additive error is amplified by at most this
constant. Since $\sum_{k=2p}^{4p-1}1/k\le1$, all positive
bands together add at most
\[
 O\left(B_*p^2\sum_{j\ge1}
       2^{-j}(j+1)^4\log(2p(j+1))\right)
     =O(B_*p^2\log(2p)).
\]
At band zero the error per $k$ is $O(B_*p^2\log(2p))$,
so this last step costs $O(hp^4\log(2p))$ over all $k$.
\emph{Step 4. Verify the running time and expand the boxes.}
The number of bands is polynomial in the binary input length.
Every nonempty box contains a job or a previous box, so the
object count does not increase in a pass. Empty boxes can be
removed. The procedure is polynomial in the claimed parameters.
Equal-height interval coloring realizes the final peak exactly,
and expanding the boxes gives the placement. Take
$p$ within a factor two of
$\max\{2,(1/(x\log_2(2/x)))^{1/5}\}$, using an integer estimate
of the logarithm. Since $1/x\le n$, this choice is polynomially
bounded. Substitution proves the second assertion.
\end{proof}

\subsection*{Choosing the small-request threshold}
To specify $\rho(a)$ for $0<a\le1$ without hidden constants take
$p=\lceil 32/a\rceil$. Then $\exp(8/p)\le1+a/2$.
The unit proof bounds the additive cost in units of the output
height by $128s^2\lceil\log_2(2bs^2)\rceil+1\le 257bs^4$.
For simplicity we use a loose bound. At band zero $b<4p$ and
there are $2p$ classes. In positive bands $b=2$ and
$\sum_k1/k\le1$. Using $B_*=2ph$ and amplification at most two,
the total additive term is at most
\[
  10^5 hp^7\left(1+\sum_{j\ge1}2^{-j}(j+1)^8\right)
  \le 10^{13}hp^7 .
\]
For the last inequality use $(j+1)^8\le8!\binom{j+8}{8}$ and
$\sum_{j\ge0}2^{-j}\binom{j+8}{8}=2^9$.
Thus $\rho(a)=a/(2\cdot10^{13}p^7)$ suffices. Indeed for $h\le\rho(a)L$ the additive cost is at most $aL/2$,
and the multiplicative part is at most $(1+a/2)L$. The resulting
algorithm is polynomial in $1/a$ and the binary instance size.

\subsection{Reusing the rows of partially filled boxes}
\label{subsec:splitboxes}

We first sharpen the estimate for unit requests. Two changes
are useful. We keep track of the vacant rows in partially
occupied auxiliary boxes. After all requests have been assigned,
we split each auxiliary box at every interval where it is
completely empty. Thus we need to pay only for vacancies of
the first kind.

\begin{lemma}[Unit requests with a smaller additive term]\label{lem:shortunit}
Let $b,s\ge2$ be integers. For unit requests with load
$V(t)$ there is a deterministic algorithm producing boxes of
height $b$ with internal packings and with
\[
 V_{\rm boxes}(t)
      \le(1+4/s)V(t)+O(bs\log(2bs))
                  \qquad\text{for all }t .
\]
It runs in time polynomial in the input length, $b$ and $s$.
\end{lemma}

\begin{proof}
\emph{Step 1. Make ordinary boxes.}
For a family of requests having a common slot, called a
cohort, use the first two steps of Lemma~\ref{lem:unit}.
In particular we set aside at most $2bs^2$ residual requests
of the cohort. At any slot the difference between the load
of the ordinary boxes and the number of their active members
is at most $4/s$ times the load of the whole cohort.

\emph{Step 2. Organize the residual requests.}
Use recursive calls on intervals of slots, starting at depth
zero with all requests. Stop a call with no remaining requests.
At depth $i$, mark every slot in the call where an earlier
residual request changes activity from the preceding slot
within the call. Mark also the first slot of one remaining
request. If there are $q$ distinct marks, take the middle
mark and form a cohort of all remaining requests containing
it. Do the same on the two sides until all marks have been
considered. This balanced binary recursion has at most
$1+\lceil\log_2(q+1)\rceil$ levels. Use index $l$ for such
a level, starting at one. The spans of cohorts at the same
level are disjoint, since no remaining request crosses a
previously processed mark. Use Step~1 on each cohort.
Recurse at depth $i+1$ on each gap between marks, including
the two end gaps, with the remaining requests there.

Use separate lists of auxiliary boxes for each pair
\[
                          (i\bmod 2,l).
\]
Each box has $b$ rows. A new auxiliary box is initially
available throughout the call in which it is opened.
Its list is inherited by every descendant. Choices inside
disjoint calls are independent. In one call process the
cohorts of a level in time order. Assignments from earlier
cohorts of that level in the same call do not meet the
current cohort's span.

Two properties will be useful. First, all residual requests
from depths at most $i-2$ are either active throughout the
call at depth $i$ or absent. Indeed their changes were
marked by the parent. Thus every inherited row in the lists
being used has constant occupation. This explains the two
parities. Second, the number of levels at every call is at
most $J=\lceil64\log_2(2bs)\rceil$. At the root there is one
mark. At a child only the parent's residual assignments can
change. At most one cohort of each level in the parent meets
the child, since the child lies in a gap of all marks, and
the regions used at that level in the balanced recursion are
separated by marks. A cohort contributes at most $4bs^2$
changes. Thus $q\le1+4bs^2J$ and
$1+\lceil\log_2(q+1)\rceil\le J$. This proves the claimed
bound by induction.

\emph{Step 3. Use rows in partly occupied boxes first.}
Consider the list of one cohort. Let $A$ be the number of
vacant rows in its nonempty inherited boxes. By Step~2 the
same rows are vacant throughout the call before we process
its cohorts. We maintain the invariant
\[
                                A\le 20bs .
\]
It holds for the initially empty lists. If the cohort has
at most $A$ residual requests, put each in a different
vacant row. Otherwise put $\lfloor A/2\rfloor$ of them
with earliest starts in such rows, followed by
$\lceil A/2\rceil$ of the remaining ones with latest last
slots. Each assignment lasts just for its request's lifetime.

For the other residual requests of this cohort use empty
boxes, opening new ones when needed. Make alternating strips
of $bs$ requests as in Lemma~\ref{lem:unit}. Take a strip
with earliest starts and batch it by decreasing last slot,
then a strip with latest last slots and batch it by increasing
start. Repeat until all requests have been taken. A last
strip may be short. Divide each strip in its processing
order into batches of $b$, allowing a short last batch.
Give each batch one auxiliary box, with one row per member.
Keep each member in its row for its whole lifetime.

\emph{Step 4. Verify the invariant.}
At any slot where a new batch has an active member, at least
$\lfloor A/2\rfloor$ of the formerly vacant rows are occupied
by this cohort. Before the common slot the requests chosen
by earliest starts have all started. After it the ones
chosen by latest last slots are still present.

Count vacant rows in boxes of the new batches only when
these boxes are nonempty at the slot. There are at most
$2s$ strips because there are at most $2bs^2$ residual
requests. At a slot before the common slot at most one
strip chosen by earliest starts has both active and inactive
members. A full strip uses exactly $bs$ rows, and a short
strip uses at most this many since $b$ divides $bs$.
In all other strips at most one batch is mixed and one can
be short. Indeed an active strip chosen by earliest starts
that is not mixed has all its members active, and in a strip
chosen by latest last slots the active members form a prefix
in processing order. After the common slot the two kinds
of strips exchange roles. At the common slot all members
are active. Thus the new nonempty boxes contribute at most
\[
                         bs+2b\cdot 2s=5bs
\]
vacant rows. With an active batch the combined count is
therefore at most $\lceil A/2\rceil+5bs\le20bs$.
Without an active batch it is at most $A$.

This proves the bound at every slot after this cohort
and hence after the call, since the cohorts at this level
have disjoint spans. It holds unchanged during the next
depth, which uses the opposite parity. At the next use in
a descendant, occupation from this call is constant there.
This proves the invariant.

\emph{Step 5. Shorten the auxiliary lifetimes.}
After all calls, replace each auxiliary box by one box for
each maximal run of consecutive slots on which at least one
of its rows is occupied. Every member belongs to just one
run since its lifetime is an interval. Keep the assigned
rows. This operation preserves every internal packing.
At a slot at most one run of each former box is present.
Thus the auxiliary waste in a list is the number of vacant
rows in its nonempty boxes, at most $20bs$. There are at
most $2J$ lists, giving a total additive error at most
$40Jbs$. Ordinary errors sum to at most $4V(t)/s$ because
cohorts are disjoint as request sets.
Each call removes a request. The rule uses only sorting,
lists of boxes and their rows, and tests at input endpoints.
Each final box contains at least one request. The claimed
running time follows.
\end{proof}

\begin{corollary}[Heights one, two and three]\label{threeheights}
For arbitrary lifetimes and heights in $\{1,2,3\}$ a packing
of height
\[
                    L+O\!\left(\sqrt{L\log(2L)}\right)
\]
can be constructed in polynomial time. This also holds if
requests containing one specified slot have arbitrary
positive rational heights, provided $L\ge1$.
\end{corollary}
\begin{proof}
Set aside the central requests if a slot was specified.
For $u=1,2,3$ apply Lemma~\ref{lem:shortunit} to all remaining
requests of height $u$ in units of $u$, with $b=6/u$.
The resulting boxes have common height six. Taking the same
integer $s\ge2$ in each of the three calls and adding back
the central requests, the peak is at most
\[
                L'=L+4L/s+O(s\log(2s)).
\]
Indeed the error at a slot is charged only on the active
load of the three classes there. This is why adding the
central requests afterwards is allowed.

Write $n$ for the number of requests. If $L>9n^2$ simply
stack the central requests and give all others their own
rows above the stack, using at most $3n<\sqrt L$ extra. Otherwise take an integer
$s$ within a factor two of $\max\{2,\sqrt{L/\log(2L)}\}$,
rounding by comparisons with powers of two. This gives
$L'=L+O(\sqrt{L\log(2L)})$ and $s$ is polynomial in $n$.
Without a specified slot use interval coloring on the boxes.
With a specified slot apply Lemma~\ref{onepivot} at this slot,
including any boxes containing it in the central family.
This adds only $O(\sqrt{L'}+1)$. Expanding all boxes finishes
the construction.
\end{proof}

For the entire class of heights one, two and three this
leaves a factor of order $\sqrt{\log(2L)}$ between the
upper bound on the excess and the lower bound of
Theorem~\ref{gridpairs} along the square sequence.
The latter already occurs when the extra height is caused
solely by the contiguity of a single queue of pairs.

\subsection{The cost of using a common box height}\label{sub:boxlower}

A natural way to try to close this gap is to improve the
pointwise estimate in Lemma~\ref{lem:shortunit}. We show
that this route has a limit. The construction has requests
at many different time scales. Within each scale, distinct
requests have well separated pairs of endpoints. Boxes
can reuse their rows arbitrarily often.

\begin{theorem}[Sharp order for pointwise boxing]\label{boxlow}
Fix an integer $b\ge2$. For arbitrarily large peaks $K$
there are families of unit requests such that every packing
into boxes of height $b$ satisfies
\[
      \max_t\{V_{\rm boxes}(t)-V(t)\}
                    =\Omega_b\!\left(\sqrt{K\log(2K)}\right).
\]
Here each request must stay in one box throughout its lifetime.
The box load counts the full height of every active box.
The subscript allows constants depending on $b$.
For fixed $b$ this order is attained as an upper bound
by Lemma~\ref{lem:shortunit}.
\end{theorem}
\begin{proof}
\emph{Step 1. Place an array of requests at each distance.}
Let $m\ge4$ be a power of two. Use $m$ consecutive periods.
In period $i$ there is first a phase for departures, then
a phase for arrivals. Give each phase $m$ event positions,
numbered from zero to $m-1$. There is an elementary slot
after each position, including the last position in each
phase. An arrival is present in the slot following its event,
a departure absent.

For every $1\le i<j\le m$ with $d=j-i\le m/2$ put
$u_d=\lfloor m/d\rfloor$. For each
$0\le x,y<u_d$ include one unit request with
\[
    \text{arrival at position } dx\text{ of period }i,
    \qquad
    \text{departure at position }dy\text{ of period }j .
\]
These positions are valid since $d u_d\le m$.
The $u_d^2$ requests for fixed $(i,j)$ will be called a
group. For distinct members of a group the sum of the absolute
differences between their arrival positions and between
their departure positions is at least $d$.

For distance $d$ at most $d$ groups are present at any
slot. Indeed the largest loads occur just after an arrival
phase, when a group is present exactly for $i\le t<j$
in period indices $t$. Just after the arrivals of period
$m/2$, all $d$ possible groups are present for every $d$.
Thus
\[
       K=\sum_{d=1}^{m/2}d u_d^2=\Theta(m^2\log m),
\]
using $m/(2d)\le u_d\le m/d$.

\emph{Step 2. Most requests share a box with members of
their own group.}
Write $D$ for the maximum excess in the theorem.
At every slot the total number of vacant unit places in
nonempty boxes is at most $D$, since each such box
contributes its entire height. We use only this inequality,
so allowing a box to close and reopen when empty cannot
invalidate the proof.

In any arrival phase at most $D$ arriving requests enter
boxes already nonempty just before the phase. There are
only $D$ vacant places there and no departures intervene.
At the end of the phase there are at most $D$ nonempty
boxes with fewer than $b$ active members. Discard from the
count all arrivals to previously nonempty boxes, and those
in newly used boxes that are not full at the end of the
phase. This discards at most $bD$ requests per period.
The remaining requests come in sets of $b$ in one box with
one common arrival phase. All are simultaneous at the end
of that phase.

If the $b$ requests have different departure phases, consider
the end of the earliest of these phases. Their box had been
full up to the first departure. It is now nonempty and has a
vacancy, since no arrivals occur during that phase. At most
$D$ such sets can be charged to each phase. Indeed different
sets charged there occupy different boxes, as each still
has a member present. Discard these sets as well. In total
at most $2bmD$ requests have been discarded. Each remaining
set of $b$ is contained in one group. Discarding here is
only for the count. It makes no change to the packing.

\emph{Step 3. Count the cost of the surviving sets.}
In each surviving set choose $\lfloor b/2\rfloor$ disjoint
pairs. They cover at least two thirds of the set. Assign
weight $d$ to each request of a group at distance $d$.
The total weight of all requests is
\[
           S=\sum_{d=1}^{m/2}(m-d)d u_d^2\ge mK/2 .
\]
As $d\le m/2$, the discarded weight is at most $bm^2D$.
The sum of the distances $d$ over the chosen pairs, counting
each pair once, is therefore at least
$(S-bm^2D)/3$.

Within a chosen pair the absolute difference of arrival
positions counts slots in which just one member has arrived.
Each such slot has a vacancy in the box for the later member.
The same reasoning applies to the difference of departure
positions, since no arrival intervenes. Charges from distinct
pairs of one set at the same slot use different missing
members. Different sets using one box cannot charge it in
the same slot. A set fills the box at the end of its arrival
phase and still fills it just before its departure phase,
and no earlier occupation was present when that set began.
Thus the total charge is at most $2m^2D$, the number of
slots times the maximum excess.

For each pair the two differences sum to at least $d$ by
Step~1. Combining the estimates gives
\[
       \frac{mK/2-bm^2D}{3}\le 2m^2D,
       \qquad
       D\ge \frac{K}{2(b+6)m}.
\]
This proves the claimed order by the formula for $K$.
For the upper bound use Lemma~\ref{lem:shortunit} with
$s$ within a constant factor of
$\max\{2,\sqrt{K/\log(2K)}\}$.
\end{proof}

This is a lower bound for a pointwise comparison of loads.
The original unit requests by themselves admit a placement
of height exactly $K$ by interval coloring. Moreover a large
excess at a slot of low load need not increase the peak.
Thus Theorem~\ref{boxlow} does not strengthen the lower
bound on the optimum in Theorem~\ref{gridpairs}.

\begin{corollary}[The cost of a fixed grid for pairs]\label{evengrid}
For arbitrarily large peaks $K$ there are instances with only
unit requests before joining, and one designated queue of
pairs lasting one slot each, with the following property.
Among placements requiring each joined pair to have even
integer bottom, the minimum height is
\[
                  K+\Theta\!\left(\sqrt{K\log(2K)}\right).
\]
The optimum before joining is $K$.
\end{corollary}
\begin{proof}
Use the family of Theorem~\ref{boxlow} for $b=2$. In each slot
$t$ add $f(t)=\lfloor(K-V(t))/2\rfloor$ pairs of unit requests
present only in that slot. They form one queue. The original
peak remains $K$ and interval coloring attains it before joining.

Consider a joined placement of height $H$ with even integer
bottoms for the pairs. Round unit bottoms down and extend to
the next even height $H'\le H+2$. Regard the two-unit rows
starting at even bottoms as boxes for the original units,
giving each occupied row one box for every maximal run of
slots when it contains such a unit. Each unit stays in one
box. The joined pairs occupy $f(t)$ whole rows in slot $t$.
The resulting box load therefore satisfies
\[
             V_{\rm boxes}(t)-V(t)
       \le H'-2f(t)-V(t)\le H-K+3 .
\]
Theorem~\ref{boxlow} proves the lower bound. Conversely use its
upper bound to construct boxes of height two. Add the joined
pairs as further boxes. Since $2f(t)+V(t)\le K$, the peak of
these boxes is at most $K+O(\sqrt{K\log(2K)})$. Interval
coloring with rows of height two and expansion proves the
upper bound.
\end{proof}

The lower bound in Corollary~\ref{evengrid} uses the common
grid only for the joined pairs. Without this requirement a
pair can use part of each of two neighboring rows, and the
deduction from a placement to a boxing no longer follows.

\subsection{A supply of denominators with two prescribed factors}
\label{subsec:factorbox}

We wish to combine requests in three steps. If a rounded height
is $B_*/(acd)$, then grouping first by $a$, next by $c$ and
finally by $d$ produces boxes of height $B_*$. After the first
step all classes with the same product $cd$ can be combined.
After the second step only $d$ matters. We show that most of
the required denominators can be chosen with $c,d$ of the
desired order of magnitude.

\begin{lemma}\label{lem:denominators}
Let $q\ge2$ be an integer. In each block
\[
 [mq,(m+1)q),\qquad 2q^3-1\le m\le 4q^3-2,
\]
we can choose an integer $k_m=a_m c_m d_m$ with positive
integer factors. In all but $O(q^2\log^3(2q))$ blocks we can
take $q\le c_m,d_m<2q$. For any exceptional block we take
$k_m=mq$ with $(a_m,c_m,d_m)=(m,q,1)$.
The choices can be found in time polynomial in $q$.
\end{lemma}
\begin{proof}
\emph{Step 1. Count the available products.}
Write $\mathcal B$ for the distinct products $cd$ with
$q\le c,d<2q$ integral. Let $r_b$ count ordered representations
of $b$. We have $\sum_b r_b=q^2$ and
\[
                \sum_b r_b^2=O(q^2\log(2q)).
\]
Indeed, for $cd=c'd'$ put $c=gu,c'=gv$ with $u,v$ coprime.
Then $d=vw,d'=uw$ for some integer $w$. If $\max(u,v)=i$,
there are at most $2i$ choices of $u,v$, and at most $2q/i$
choices each for $g$ and $w$. Summing $2i(2q/i)^2$ over
$i\le2q$ proves the estimate. Cauchy--Schwarz gives
\[
             |\mathcal B|\ge q^4/\sum_b r_b^2
                         =\Omega(q^2/\log(2q)).
\]

\emph{Step 2. Bound the mean square over a common period.}
Set $u_0=\lfloor q/2\rfloor$. For integral $t$ let $X_b(t)$
be one if $(t-u_0,t]$ contains an integer multiple of $b$
and zero otherwise. Put
\[
       X(t)=\sum_{b\in\mathcal B}X_b(t),\qquad
       \mu=\sum_{b\in\mathcal B} u_0/b
                           =\Omega(q/\log(2q)).
\]
For the analysis only, average over a period of length equal
to the least common multiple of the $b$. Denote this average
by $\mathbb E$. We have $\mathbb E X_b=u_0/b$ since
$X_b(t)=1$ precisely when the residue of $t$ modulo $b$
is one of $0,\ldots,u_0-1$.

For $b,b'\in\mathcal B$ let $g=\gcd(b,b')$. Each residue
pair agreeing modulo $g$ occurs once per $bb'/g$ consecutive
integers. This follows by fixing the residue modulo $b$ and
adding $b$ successively, which visits all residues modulo
$b'$ agreeing with it modulo $g$. Among the $u_0$ choices
of the first residue, each permits at most $u_0/g+1$
choices of the second. Hence
\[
 \mathbb E(X_bX_{b'})\le \frac{u_0^2+u_0g}{bb'} .
\]
This also holds for equal indices. Subtracting the product
of the means and summing gives
\[
 \mathbb E|X-\mu|^2
   \le \frac{u_0}{q^4}\sum_{b,b'\le4q^2}\gcd(b,b')
   \le \frac{u_0}{q^4}\sum_{i\le4q^2}i
                  \left\lfloor\frac{4q^2}{i}\right\rfloor^2
   =O(q\log(2q)).
\]
The second inequality counts all common divisors instead
of just the greatest one.

\emph{Step 3. Pass to the short range of interest.}
We give the elementary mean-square argument because the
common period in Step~2 could be very large. Put
$e(y)=\exp(2\pi\mathrm i y)$, with $\mathrm i^2=-1$.
A periodic function of period $b$ is a linear combination
of the functions $e(jt/b)$, $0\le j<b$. Indeed the indicator
of residue $a$ is $b^{-1}\sum_{j=0}^{b-1}e(j(t-a)/b)$,
by the formula for a geometric sum. Thus, collecting equal
frequencies, write
\[
 X(t)-\mu=\sum_{\lambda} z_\lambda e(\lambda t),\qquad
 \sum_\lambda |z_\lambda|^2=\mathbb E|X-\mu|^2 .
\]
The second identity follows by expanding the square. For
distinct frequencies in $[0,1)$ the cross term averages
to zero over the common period by the same geometric sum.
Every frequency has a denominator at most $4q^2$. Therefore
distinct frequencies have distance at least $1/N$ modulo
one, where $N=16q^4$.

Use weights $w_t=\max\{0,1-|t|/N\}$. For a real $y$ with
distance $\|y\|>0$ to the nearest integer we have
\[
 \left|\sum_t w_t e(yt)\right|
    =\frac1N\left|\sum_{j=0}^{N-1}e(yj)\right|^2
    \le \frac{1}{4N\|y\|^2}.
\]
The identity counts ordered pairs with each possible
difference. The inequality follows from the geometric
sum and $|\sin(\pi y)|\ge2\|y\|$. At $y=0$ the sum is $N$.
For any frequency $\lambda$, at most two other frequencies
have distance modulo one in $[j/N,(j+1)/N)$ from $\lambda$
for each $j\ge1$, one on either side. Hence
\[
 \sum_{\lambda'}\left|\sum_t w_t
            e((\lambda-\lambda')t)\right|
      \le N+\sum_{j\ge1}\frac{2N}{4j^2}\le 2N .
\]
Expand the weighted square and use
$|z_\lambda z_{\lambda'}|\le
  (|z_\lambda|^2+|z_{\lambda'}|^2)/2$ on the cross terms.
By symmetry the last bound gives
\[
 \sum_t w_t|X(t)-\mu|^2
    \le 2N\sum_{\lambda}|z_\lambda|^2
    =O(q^5\log(2q)).
\]
The weights are at least $3/4$ on $0\le t\le4q^4$, so the
same order of magnitude bounds the unweighted sum there.

\emph{Step 4. Count exceptional blocks.}
Call a block exceptional if none of its integers is divisible
by a member of $\mathcal B$. For each of its last $u_0$
integers $t$, the integers in $(t-u_0,t]$ lie in the same
block. Thus $X(t)=0$. These integers each contribute $\mu^2$
to the unweighted sum of Step~3. Blocks are disjoint, hence
their exceptional count is at most
\[
 O\left(\frac{q^5\log(2q)}{u_0\mu^2}\right)
              =O(q^2\log^3(2q)).
\]
In each other block use a multiple of a product $cd$ from
Step~1. Enumeration of the blocks and the possible factors
is polynomial in $q$. The common period and the complex
exponentials are needed only in the proof.
\end{proof}

\subsection{Three grouping steps in the last band}

\begin{proof}[Proof of Theorem~\ref{sharpsmall}]
\emph{Step 1. Round the heights.}
Let $q\ge2$ be an integer, $p=q^3$ and $B_*=2q^4h$.
For a request of height $v$ choose $j\ge0$ with
$h/2^{j+1}<v\le h/2^j$. Then $y=B_*/(2^jv)$ is in
$[2q^4,4q^4)$. Take $m=\lfloor y/q\rfloor-1$.
Round $v$ upwards to $B_*/(2^j k_m)$ using the preceding
block of Lemma~\ref{lem:denominators}. Indeed $0<y-k_m<2q$
and $k_m\ge(2q^3-1)q$, so the factor is at most
$1+2/(2q^3-1)\le1+2/p$. Use the same selected denominator
for every request with the same $m$, in all bands.

\emph{Step 2. Combine the positive bands.}
Process $j\ge1$ in decreasing order, treating every box already
made as one request. For each denominator $k_m$ group the
objects of height $B_*/(2^j k_m)$ using
Lemma~\ref{lem:shortunit} with $b=2$ and $s=p(j+1)^2$
in units of this height. The results have precisely the
height of the next band with the same denominator. Since
$\sum_m 1/k_m=O(1/q)$, the additive error summed over $m$
in this band is
\[
 O\left(\frac{B_*}{2^j q}\,p(j+1)^2
                  \log(2p(j+1))\right).
\]
The sum over $j\ge1$ is $O(B_*p\log(2p)/q)$, because the
geometric terms dominate the polynomial and logarithmic
factors in $j$. The product of all multipliers is at most
$\exp(\sum_{j\ge1}4/(p(j+1)^2))=1+O(1/p)$.

\emph{Step 3. Combine band zero.}
For each $m$ the height now equals $B_*/(a_m c_m d_m)$.
Use Lemma~\ref{lem:shortunit} three times, always with
$s=p$ in units of the common input height of the group.
A grouping factor of one always means the identity operation.

First group by $a_m$ separately for each $m$. In the ordinary
blocks $a_m\le4q^2$ since $c_m d_m\ge q^2$. In the
exceptional blocks $a_m\le4q^3$. Thus
\[
 \sum_m a_m
   \le 2q^3\cdot4q^2 + O(q^2\log^3(2q))\cdot4q^3
   =O(q^5\log^3(2q)).
\]
Each input height is at most $2h$, so this step adds
$O(hp\log(2q)\sum_m a_m)=O(hq^8\log^4(2q))$.

Next combine all objects with the same ordered pair
$(c,d)=(c_m,d_m)$, using grouping factor $c$. They have
height $B_*/(cd)$. Each pair adds
$O(B_*p\log(2q)/d)$, and
\[
     \sum_{(c,d)}\frac1d
       \le 1+\sum_{c=q}^{2q-1}\sum_{d=q}^{2q-1}\frac1d
       \le 1+q .
\]
The one allows for the exceptional pair $(q,1)$.
Finally combine objects of height $B_*/d$ by factor $d$.
There are at most $q+1$ possible values of $d$, so this
step also adds at most $O(B_*p q\log(2q))=O(hq^8\log(2q))$.

\emph{Step 4. Sum the errors and recover the packing.}
Each step in band zero multiplies the preceding load by at
most $1+4/p$. These multipliers and the ones of Step~2 amplify
the additive errors by a bounded factor. The final boxes of
height $B_*$ therefore satisfy
\[
 L_{\rm boxes}(t)
      \le (1+O(q^{-3}))L_X(t)+O(hq^8\log^4(2q)).
\]
Color these equal-height boxes by interval coloring and
insert all their internal packings. With $x=h/L$ take $q$
within a factor two of
\[
          \max\{2,(x\log^4(2/x))^{-1/11}\}.
\]
For small $x$ we have $\log(2q)=O(\log(2/x))$. Substitution
gives relative excess
$O(q^{-3}+xq^8\log^4(2q))=O((x\log^4(2/x))^{3/11})$.
For $x$ bounded away from zero the implicit constant suffices.
Using a binary logarithm rounded up and integer comparisons
to choose $q$ gives the same order of magnitude. Since
$1/x\le n$, $q$ is polynomial in $n$. As in
Theorem~\ref{thm:box}, each grouping has at most as many
outputs as inputs, and the number of bands is polynomial
in the input length. All the operations take polynomial time.
\end{proof}

\section*{AI Use}
The results presented in this paper were obtained using ChatGPT Astra 6.3.


\begin{thebibliography}{99}
\bibitem{bbr} R. Bar-Yehuda, M. Beder and D. Rawitz.
A constant factor approximation algorithm for the storage allocation
problem. \emph{Algorithmica} 77(4), 1105--1127 (2017).
\href{https://doi.org/10.1007/s00453-016-0137-8}{doi:10.1007/s00453-016-0137-8}.
\bibitem{bk} A. L. Buchsbaum, H. Karloff, C. Kenyon, N. Reingold and M. Thorup.
OPT versus LOAD in dynamic storage allocation. \emph{SIAM Journal on
Computing} 33(3), 632--646 (2004).
\href{https://doi.org/10.1137/S0097539703423941}{doi:10.1137/S0097539703423941}.
\bibitem{gj} M. R. Garey and D. S. Johnson.
\emph{Computers and Intractability: A Guide to the Theory of
NP-Completeness}. W. H. Freeman (1979), Appendix A, problem SR2.
\bibitem{gergov96} J. Gergov.
Approximation algorithms for dynamic storage allocation.
\emph{ESA}, LNCS 1136, 52--61 (1996).
\href{https://doi.org/10.1007/3-540-61680-2_46}{doi:10.1007/3-540-61680-2\_46}.
\bibitem{gergov} J. Gergov.
Algorithms for compile-time memory optimization.
\emph{Proceedings of the Tenth Annual ACM--SIAM Symposium on
Discrete Algorithms}, 907--908 (1999).
\bibitem{harvey} D. Harvey and J. van der Hoeven.
Integer multiplication in time $O(n\log n)$.
\emph{Annals of Mathematics} 193(2), 563--617 (2021).
\href{https://annals.math.princeton.edu/2021/193-2/p04}{Journal article}.
\bibitem{hr} C. R. Hobby and J. R. Rice.
A moment problem in $L_1$ approximation.
\emph{Proceedings of the American Mathematical Society}
16(4), 665--670 (1965).
\href{https://doi.org/10.2307/2033900}{doi:10.2307/2033900}.
\bibitem{jds} K. Jansen.
A quasipolynomial-time approximation scheme for offline dynamic storage allocation.
Preprint, 17 December 2026.
\href{https://hexagonmath.org/2612.03535v1}{Hexagon 2612.03535v1}.
\bibitem{jsap} K. Jansen.
Approximation algorithms for the storage allocation problem on a path.
Preprint, 17 December 2026.
\href{https://hexagonmath.org/2612.03485v1}{Hexagon 2612.03485v1}.
\bibitem{kierstead} H. A. Kierstead.
A polynomial time approximation algorithm for dynamic storage allocation.
\emph{Discrete Mathematics} 88(2--3), 231--237 (1991).
\href{https://doi.org/10.1016/0012-365X(91)90011-P}{doi:10.1016/0012-365X(91)90011-P}.
\bibitem{llq} S. Li, H. W. Leong and S. K. Quek.
New approximation algorithms for some dynamic storage allocation problems.
\emph{COCOON}, LNCS 3106, 339--348 (2004).
\href{https://doi.org/10.1007/978-3-540-27798-9_37}{doi:10.1007/978-3-540-27798-9\_37}.
\bibitem{mw15} T. M\"omke and A. Wiese.
A $(2+\epsilon)$-approximation algorithm for the storage allocation problem.
\emph{ICALP}, LNCS 9134, 973--984 (2015).
\href{https://doi.org/10.1007/978-3-662-47672-7_79}{doi:10.1007/978-3-662-47672-7\_79}.
\bibitem{mw} T. M\"omke and A. Wiese.
Breaking the barrier of 2 for the storage allocation problem.
\emph{ICALP}, LIPIcs 168, 86:1--86:19 (2020).
\href{https://doi.org/10.4230/LIPIcs.ICALP.2020.86}{doi:10.4230/LIPIcs.ICALP.2020.86}.
\bibitem{pinkus} A. Pinkus.
A simple proof of the Hobby--Rice theorem.
\emph{Proceedings of the American Mathematical Society}
60, 82--84 (1976).
\href{https://doi.org/10.2307/2041117}{doi:10.2307/2041117}.
\bibitem{raman} R. Raman.
An EPTAS for dynamic storage allocation.
Preprint, 26 December 2026.
\href{https://hexagonmath.org/2612.08190v1}{Hexagon 2612.08190v1}.
\end{thebibliography}
\end{document}